\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={The Weyl problem for convex domains in quasi-Fuchsian manifolds with particles},pdfauthor={Tejasvi Singh Tomar}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\T}{\mathcal{T}}

\newcommand{\QF}{\mathcal{QF}}

\newcommand{\cR}{\mathcal{R}}

\newcommand{\Ow}{O_{\mathrm w}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\I}{\mathrm{I}}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Hess}{Hess}

\DeclareMathOperator{\dvg}{div}

\DeclareMathOperator{\area}{area}
\DeclareMathOperator{\re}{Re}

\newcommand{\Met}{\mathcal{M}_\theta}
\newcommand{\Vs}{\mathcal{V}}
\newcommand{\Zs}{\mathcal{Z}}
\newcommand{\Ps}{\mathcal{P}}
\newcommand{\Sc}{\mathcal{S}}
\newcommand{\so}{\mathfrak{so}}
\newcommand{\II}{\mathrm{I\!I}}
\newcommand{\III}{\mathrm{I\!I\!I}}
\newcommand{\nn}{\mathsf n}
\title[The Weyl problem with particles]{The Weyl problem for convex domains in quasi-Fuchsian manifolds with particles}
\author{Tejasvi Singh Tomar}
\date{}
\subjclass[2020]{Primary 57K32; Secondary 53C42, 53C45, 35J60, 30F60}
\keywords{hyperbolic cone-manifolds, particles, Weyl problem, third fundamental form, convex surfaces, Alexandrov surfaces}
\numberwithin{equation}{section}
\begin{document}
\begin{abstract}
A quasi-Fuchsian manifold with particles is a hyperbolic cone-manifold homeomorphic to $S\times\mathbb R$, where $S$ is a closed surface, whose singular lines join the two ends and have fixed cone angles in $(0,\pi)$, with at least four lines if $S$ is a sphere. We study convex domains whose boundary is smooth and strictly convex outside these lines and orthogonal to them. We prove that every pair of metrics on $S$ of curvature greater than $-1$, with the given cone angles, is induced on the boundary of exactly one such domain in exactly one such manifold, and we prove the analogous statement for the third fundamental form, for curvature less than $1$ and with a condition on closed geodesics. This answers a question of Lecuire and Schlenker. We also show that the boundary metrics of non-empty compact convex sets are exactly the pairs of metrics of curvature at least $-1$ in the sense of Alexandrov whose angles at the marked points are at most those of the lines.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

\subsection{The question}\label{sec:question}
Let $S$ be a closed oriented surface, let $x=(x_1,\dots,x_n)$ be distinct points of $S$ with $n\ge1$, and let $\theta=(\theta_1,\dots,\theta_n)\in(0,\pi)^n$. A \emph{quasi-Fuchsian manifold with particles} is a complete hyperbolic cone-manifold $(M,g)$ with $M=S\times\R$, whose singular locus is the union $\Sigma$ of the lines $\Sigma_i=\{x_i\}\times\R$ with cone angles $\theta_i$, and which contains a non-empty compact convex subset. We assume $n\ge4$ if $S$ is a sphere. We denote by $\QF$ the space of these metrics up to isotopies that preserve every line $\Sigma_i$. These manifolds were studied by Moroianu and Schlenker~\cite{MS09} and by Lecuire and Schlenker~\cite{LS14}.

Every $(M,g)$ has a smallest non-empty compact convex subset, the convex core. Lecuire and Schlenker proved that every pair of hyperbolic metrics on $S$ with cone angles $\theta_i$ is induced on the boundary of the convex core of such a manifold~\cite[Thm.~1.14]{LS14}, and the author proved that the manifold is unique~\cite[Thm.~1.1]{TomU}. In~\cite[Sec.~7.1]{LS14} the authors ask the same questions for convex subsets with smooth boundary, orthogonal to the singular lines: is every suitable metric on the boundary, or every suitable third fundamental form, realized, and is the manifold unique? A question of this kind is also mentioned in the introduction of~\cite{MS09}. We give a positive answer to these questions.

For manifolds without singularities the answer is known. For a compact manifold with boundary that admits a convex co-compact hyperbolic metric, every smooth metric of curvature $K>-1$ on the boundary is induced by a hyperbolic metric with strictly convex boundary; this is due to Alexandrov and Pogorelov for the ball (see the introduction of~\cite{Sch06}), to Schlenker~\cite{Sch06} for solid tori, and to Labourie~\cite{Lab92} in all other cases. Schlenker proved that this hyperbolic metric is unique, and that the third fundamental forms are exactly the metrics of curvature smaller than $1$ whose closed geodesics that are contractible in the manifold are longer than $2\pi$, again with uniqueness~\cite[Thms.~0.1 and~0.2]{Sch06}. For Fuchsian manifolds the result on the third fundamental form was proved before by Labourie and Schlenker~\cite{LS00}. We had no access to the text of~\cite{LS00} and rely on its abstract, on the review Zbl~0968.53047 and on the descriptions in~\cite{Sch06,Sch26}. These sources describe results on closed surfaces with smooth metrics and do not mention cone points. For $K=-1$ one is led to the convex core and to the theorem of Dular and Schlenker~\cite{DS26}.

\subsection{Results}\label{sec:results}
Let $N\subset M$ be a compact domain that is homeomorphic to $S\times[-1,1]$ and whose boundary consists of two surfaces that meet every line $\Sigma_i$ once. We call $N$ \emph{regular} if $\partial N$ is smooth outside $\Sigma$ and orthogonal to $\Sigma$, and if the shape operator $B$ with respect to the exterior unit normal vector is non-negative and has the form $s\id+\Ow(r^\alpha)$ with a number $s>0$ near every point of $\Sigma\cap\partial N$. Here $r$ is the distance to $\Sigma$, the number $\alpha>0$ is small, and the notation $\Ow$, which includes estimates of the derivatives, is explained in Section~\ref{sec:weighted}. We call $N$ \emph{strictly convex} if in addition $B>0$ outside $\Sigma$. A strictly convex regular domain is convex in the sense that it contains every geodesic segment with endpoints in it.

Let $\Met$ be the set of metrics $h$ on $S$ that are smooth on $S\setminus x$ and for which every point $x_i$ has a neighbourhood with coordinates $r>0$ and $\phi\in\R/\theta_i\Z$ such that
\begin{equation}\label{eq:met}
h=dr^2+r^2d\phi^2+\Ow(r^\alpha),\qquad K_h=\kappa_i+\Ow(r^\alpha)
\end{equation}
with a constant $\kappa_i$, where $K_h$ is the curvature. So $h$ has the cone angle $\theta_i$ at $x_i$, and its curvature has the limit $\kappa_i$ there. The first and the third fundamental form of the boundary of a strictly convex regular domain belong to $\Met$ (Lemma~\ref{lem:induced}). Metrics on the two components of $\partial N$ are compared with metrics on $S$ by isometries that are compatible with the markings, as defined in Section~\ref{sec:markings}; in particular they map $x_i$ to $\Sigma_i$, and their homotopy classes are controlled in the complement of $x$.

\begin{theorem}\label{thm:A}
Let $h_-,h_+\in\Met$ have curvature $K>-1$ on $S\setminus x$ and $\kappa_i>-1$ for all $i$. There is exactly one pair $(g,N)$, up to isotopies that preserve every line, of a metric $g\in\QF$ and a strictly convex regular domain $N$ in $(M,g)$ whose boundary metrics are isometric to $h_-$ and $h_+$, compatibly with the markings.
\end{theorem}

\begin{theorem}\label{thm:B}
Let $h^*_-,h^*_+\in\Met$ have curvature $K^*<1$ on $S\setminus x$ and $\kappa^*_i<1$ for all $i$, and suppose that both satisfy the following two conditions.
\begin{enumerate}[label=\textup{(G\arabic*)},start=0]
\item\label{G0} Every closed geodesic in $S\setminus x$ that is contractible in $S\setminus x$ is longer than $2\pi$.
\item\label{G1} Every closed geodesic in $S\setminus x$ that is freely homotopic in $S\setminus x$ to a simple loop around $x_i$ is longer than $\theta_i$, for all $i$.
\end{enumerate}
There is exactly one pair $(g,N)$, up to isotopies that preserve every line, of a metric $g\in\QF$ and a strictly convex regular domain $N$ in $(M,g)$ whose boundary has the third fundamental forms $h^*_-$ and $h^*_+$, compatibly with the markings. Conversely, the third fundamental forms of every strictly convex regular domain satisfy these conditions.
\end{theorem}

If $\theta_i=2\pi/k_i$ with integers $k_i\ge3$, then \ref{G0} and~\ref{G1} are equivalent to the condition of Schlenker's theorem for the lifted metric on a branched covering of $S$ (Proposition~\ref{prop:orbifold}).

The third result concerns general convex sets. A metric on $S$ of curvature at least $-1$ in the sense of Alexandrov has a total angle at every point, which is $2\pi$ except at countably many points.

\begin{theorem}\label{thm:C}
Let $d_-$ and $d_+$ be metrics on $S$ that induce the topology of $S$, have curvature at least $-1$ in the sense of Alexandrov, and have total angle at most $\theta_i$ at $x_i$ for all $i$. There are $g\in\QF$ and a compact convex set $N$ in $(M,g)$ whose two boundary surfaces, with their path metrics, are isometric to $(S,d_-)$ and $(S,d_+)$, compatibly with the markings. If $N$ has empty interior, then $(M,g)$ is Fuchsian, $N$ is its convex core, a totally geodesic surface, and the boundary surfaces are the two sides of $N$.
\end{theorem}

Conversely, for every non-empty compact convex set $N$ in $(M,g)$ with $g\in\QF$ the two boundary metrics have curvature at least $-1$, and their angle at $x_i$ is at most $\theta_i$, with equality if and only if the boundary is orthogonal to $\Sigma_i$ (Proposition~\ref{prop:converse}). So the condition on the angles cannot be omitted, and it cannot be replaced by equality: the boundary of a convex set may have a tip on a singular line. If $d_-$ and $d_+$ are hyperbolic with the angles $\theta_i$, then $N$ is the convex core (Corollary~\ref{cor:hyperbolic}).

\subsection{Scope}\label{sec:scope}
The uniqueness in Theorems~\ref{thm:A} and~\ref{thm:B} concerns regular domains in manifolds with the given lines and the given angles, whose boundary is orthogonal to the lines. The same metrics may be induced on the boundary of domains of a different kind, for example in manifolds without singular lines, with a vertex at each point $x_i$. In Theorem~\ref{thm:C} we do not prove that $(g,N)$ is unique, and we do not prove that $N$ is regular if the metrics belong to $\Met$. We have no result on the third fundamental form of convex sets that are not smooth. All cone angles are smaller than $\pi$; this is used in most of the proofs. The proofs of all three theorems depend on results of the preprint~\cite{TomU}, which are listed in Section~\ref{sec:facts}: the structure of the space $\QF$, a compactness theorem, an integral identity for infinitesimal deformations, and Theorem~\ref{thm:A} for metrics of constant curvature. The last result uses the theorem of Chen and Schlenker~\cite{CS19} on surfaces of constant curvature.

\subsection{Idea of the proofs}\label{sec:idea}
The map that associates the boundary metric with a domain loses derivatives. We therefore use the shape operator $B$ as the unknown. For a given metric $h$ on $S$ the pairs $(h,B)$ that satisfy the equations of Gauss and Codazzi correspond to equivariant immersions of the universal covering of $S\setminus x$ in $\HH^3$, and these equations form an elliptic system for $B$ without loss of derivatives. For closed surfaces it is known that the solutions $B$ form a manifold whose dimension is that of the Teichm\"uller space; this is due to Labourie~\cite{Lab92} for the metric and to Labourie and Schlenker~\cite{LS00} for the third fundamental form, see~\cite[Thm.~5.1]{Sch26}. We prove the corresponding statement for surfaces with cone points in weighted spaces (Section~\ref{sec:shape}). A domain is then given by a solution on each side such that the two holonomy representations are equal, and for fixed metrics the expected dimension of the set of these pairs is zero.

The next step is infinitesimal rigidity (Section~\ref{sec:rigidity}). For the metric we use the integration by parts of Dular and Schlenker~\cite{DS26}, who proved in this way that a convex domain with smooth boundary in a manifold without singularities is infinitesimally rigid~\cite[Thm.~3.4]{DS26}; for strictly convex boundary this was proved before by Schlenker~\cite[Lemma~6.1]{Sch06} in a different way. The extension of their identity to manifolds with particles in~\cite[Prop.~4.5]{TomU} does not require that the boundary has constant curvature. For the third fundamental form we use that the two rigidity problems are exchanged by the multiplication by $i$ in the Lie algebra $\mathfrak{sl}_2(\C)$. In~\cite[Sec.~6.1]{DS26} Dular and Schlenker use this principle, which goes back to Bonahon~\cite{Bon96}, to pass from the metric on the boundary of the convex core to the bending lamination.

It remains to prove compactness, after which the theorems follow by deformation to metrics of constant curvature. For the metric (Section~\ref{sec:compact}) the convex cores are controlled by the nearest point retraction, and the main point is the regularity of the limit surface at the singular lines, where the Monge--Amp\`ere equation has to be studied on a cone. For the third fundamental form (Section~\ref{sec:third}) there is no direct control of the diameter. If it is not bounded, then the convex domains, seen from suitable points, converge to a complete line, and the boundary contains long thin tubes around this line. Suitable closed curves on these tubes converge to a closed geodesic of the limit of the third fundamental forms, whose length is $2\pi$, or $\theta_i$ if the line is singular, and this is excluded by~\ref{G0} and~\ref{G1}.

For Theorem~\ref{thm:C} we approximate the metrics by elements of $\Met$ and pass to the limit in the domains given by Theorem~\ref{thm:A} (Section~\ref{sec:general}). The approximation has to keep the cone angles $\theta_i$ fixed, also if the angle of the given metric is smaller. We obtain it from the equation for the conformal factor, in which the condition on the angles becomes a condition on the sign of a measure.

\subsection{Related results}\label{sec:related}
Theorems~\ref{thm:A} to~\ref{thm:C} are extended to convex co-compact manifolds whose singular locus consists of disjoint arcs in~\cite[Thms.~1.3 to~1.5]{TomV}, under a mild condition on the boundary.

Without singular lines, Theorem~\ref{thm:C} for $S\times[-1,1]$ and surfaces of genus at least two is a theorem of Slutskiy~\cite[Thm.~1.6]{Slutskiy18}. Our proof has the same outline: approximation by smooth metrics, solution for these metrics, and convergence. New are the approximation with prescribed cone angles, the condition on the angles and the analysis at the lines. Results for general metrics on the boundary of cusps with toric cross-section are due to Fillastre, Izmestiev and Veronelli~\cite{FIV16}, and for convex co-compact and geometrically finite manifolds see~\cite[Thms.~8 and~9]{TomQ}. Without singularities, uniqueness for general metrics is due to Prosanov~\cite{Pro23} for Fuchsian manifolds, and it is proved for all compact hyperbolic manifolds with convex boundary in~\cite[Thm.~1.1]{TomZ}. Hyperbolic metrics with cone points on the boundary of convex co-compact manifolds are studied in~\cite{Pro22}.

Polyhedral surfaces whose vertices lie on singular lines with prescribed angles occur in several papers. In radiant flat Lorentzian manifolds of dimension three with one singular line through each vertex, Brunswic~\cite{Bru25} proved existence and uniqueness; the angles of the surface are there larger than those of the lines. In hyperbolic manifolds such surfaces were studied by Fillastre and Izmestiev~\cite{FI09} for cusps and by Prosanov~\cite{Pro20} for ideal vertices. In these papers there is one boundary surface. The induced metrics on convex Cauchy surfaces, not necessarily smooth, in anti-de Sitter and in flat spacetimes with particles are studied in~\cite{TomP,TomM}; there the angles of the metrics are at least those of the lines.

In a recent preprint Schlenker~\cite{Sch26} considers equivariant isometric immersions of a closed surface in $\HH^3$ with a prescribed conformal structure at infinity on one side, for metrics with curvature in $(-1,0]$, and the analogous problem for the third fundamental form. The infinitesimal rigidity is proved there by an integral formula for deformations that preserve the metric and the conformal structure.
\space
\section{Preliminaries}\label{sec:prelim}

\subsection{Conventions}\label{sec:conventions}
We write $M_r=M\setminus\Sigma$, and $r$ denotes the distance to $\Sigma$, or to $x$ on a surface. We denote by $\T$ the space of hyperbolic metrics on $S$ with cone angles $\theta_i$ at $x_i$, up to isotopies that fix every $x_i$, and we put $D=6\,\mathrm{genus}(S)-6+2n$. The space $\T$ is diffeomorphic to $\R^D$, and $D\ge2$. The assumptions on $S$ and $n$ imply
\begin{equation}\label{eq:anglesum}
\sum_i(2\pi-\theta_i)>2\pi\chi(S).
\end{equation}
The hyperbolic space with a singular line of angle $\vartheta$ has the metric
\begin{equation}\label{eq:fermi}
dr^2+\sinh^2r\,d\phi^2+\cosh^2r\,dz^2,\qquad\phi\in\R/\vartheta\Z .
\end{equation}
We denote by $\mathcal C_\vartheta$ the flat cone of angle $\vartheta$, whose points are written as $y=re^{i\phi}$, and by $e_\phi$ the unit vector in the radial direction. A vector or a tensor on $\mathcal C_\vartheta\setminus0$ is described by its components in a parallel frame on the universal covering, where it satisfies an equivariance condition under $\phi\mapsto\phi+\vartheta$.

For a domain $N$ with boundary, $\nn$ is the exterior unit normal vector, the shape operator is $B\xi=\nabla_\xi\nn$, $H=\tr B$, and $\I$, $\II=\I(B\cdot,\cdot)$, $\III=\I(B\cdot,B\cdot)$ are the fundamental forms. The Gauss equation is $K=\det B-1$ for the curvature $K$ of $\I$. If $B$ is invertible, then the Levi-Civita connection of $\III$ is $\nabla^*=B^{-1}\nabla B$, and the curvature of $\III$ is $K^*=K/\det B=1-1/\det B$. On an oriented surface with a metric $J$ is the rotation by $\pi/2$. For an endomorphism field $A$ of the tangent bundle, $d^\nabla A$ is the $2$-form $(\xi,\eta)\mapsto(\nabla_\xi A)\eta-(\nabla_\eta A)\xi$ with values in the tangent bundle.

\subsection{Weighted spaces}\label{sec:weighted}
We fix a number $\alpha\in(0,1)$ with
\begin{equation}\label{eq:alpha}
\alpha<\tfrac{2\pi}{\theta_i}-2\qquad\text{for all }i,
\end{equation}
which exists because $\theta_i<\pi$. All statements remain true if $\alpha$ is decreased. For a tensor $T$ that is defined and smooth near a cone point or a singular line, but not on it, we write $T=\Ow(r^a)$ if $|\nabla^jT|\le C_jr^{a-j}$ for all $j\ge0$. On a cone disc, or on $\mathcal C_\vartheta\setminus0$, let $C^{l,\delta}_a$ with $0<\delta<1$ be the space of tensors with $|\nabla^jT|\le Cr^{a-j}$ for $j\le l$ for which the $\delta$-H\"older seminorm of $\nabla^lT$ on the ball of radius $r(p)/2$ around $p$ is at most $Cr(p)^{a-l-\delta}$. Let $L^2_a$ be the space with the norm $(\int r^{-2a-2}|T|^2da)^{1/2}$, and let $W^{l,2}_a$ be the space of tensors with $r^j\nabla^jT\in L^2_a$ for $j\le l$. On a disc $C^{0,\delta}_{a'}\subset L^2_a$ for $a'>a$. On $S\setminus x$ these spaces are defined with the usual norms on compact subsets.

\begin{lemma}\label{lem:cone}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $0<a<2\pi/\vartheta$. For functions $u\in C^{2,\delta}_a(\mathcal C_\vartheta\setminus0)$ with bounded support
\begin{equation}\label{eq:weightedlap}
\|u\|_{C^{2,\delta}_a}\le C\|\Delta u\|_{C^{0,\delta}_{a-2}} .
\end{equation}
On a disc around $0$ the operator $\Delta\colon C^{2,\delta}_a\to C^{0,\delta}_{a-2}$ has a bounded right inverse.
\item Let $q$ be a complex function on the universal covering of the punctured disc in $\mathcal C_\vartheta$ with $q(r,\phi+\vartheta)=e^{i\mu\vartheta}q(r,\phi)$, where $\mu\in\{1,-2\}$, and let $m$ run through $\mu+\frac{2\pi}\vartheta\Z$. If $a$ is not one of these numbers, then $\partial_{\bar y}\colon C^{1,\delta}_a\to C^{0,\delta}_{a-1}$ has a bounded right inverse on functions of this kind. If $\partial_{\bar y}q=0$ and $|q|\le Cr^a$, then $q$ is near $0$ the sum of a convergent series of terms $c_my^m$ with $m\ge a$.
\end{enumerate}
\end{lemma}
\begin{proof}
(b) Let $2\partial_{\bar y}q=\omega$, $q=\sum q_m(r)e^{im\phi}$ and $\omega=\sum\omega_m(r)e^{i(m+1)\phi}$. The equation is $q_m'-\frac mrq_m=\omega_m$. On a disc of radius $r_0$ we take
\[
q_m=r^m\int_0^rt^{-m}\omega_m\,dt\ \ (m<a),\qquad q_m=-r^m\int_r^{r_0}t^{-m}\omega_m\,dt\ \ (m>a).
\]
Let $c>0$ be the minimum of $|m-a|$ and $k(z)=\min(z,1/z)^c$. Then
\[
r^{-a}|q_m(r)|\le\int k(r/t)\,t^{1-a}|\omega_m(t)|\frac{dt}t,\qquad
r^{-2a}|q_m(r)|^2\le C\int k(r/t)\,t^{2-2a}|\omega_m(t)|^2\frac{dt}t
\]
by the inequality of Cauchy and Schwarz. We sum over $m$ under the integral and use Parseval's identity on circles. So the mean value of $|q|^2$ over the circle of radius $r$ is at most $Cr^{2a}\|\omega\|^2$ with the norm of $\omega$ in $C^{0,\delta}_{a-1}$. Interior estimates for $\partial_{\bar y}$ on the annuli $\{\rho/2<r<2\rho\}$, rescaled to size one, from $L^2$ to $C^{1,\delta}$, give the bound in $C^{1,\delta}_a$; near the boundary of the disc we first extend $\omega$ to a larger disc by a bounded extension operator. If $\omega=0$, then $q_m=c_mr^m$, and $c_m=0$ for $m<a$.

(a) The same method applies with $m\in\frac{2\pi}\vartheta\Z$ and the equations $u_m''+\frac1ru_m'-\frac{m^2}{r^2}u_m=F_m$. We take $u_0=\int_0^rt^{-1}\int_0^tzF_0(z)\,dz\,dt$ and
\[
u_m=-\frac1{2|m|}\Bigl(r^{-|m|}\int_0^rt^{|m|+1}F_m\,dt+r^{|m|}\int_r^\infty t^{1-|m|}F_m\,dt\Bigr)\qquad(m\ne0).
\]
The integrals converge for $F=O(r^{a-2})$, since $0<a<|m|$, and define a function in $C^{2,\delta}_a$. If $F=\Delta u$ and $u$ has bounded support, then the difference of $u$ and of this function is harmonic and $O(r^a)$ for $r\to0$ and for $r\to\infty$. So its Fourier coefficients, which are combinations of $r^{\pm|m|}$, or of $1$ and $\log r$, vanish. This proves~\eqref{eq:weightedlap}. The right inverse on a disc is obtained by extending $F$ to a function with bounded support.
\end{proof}

We use~(a) for $a\in(2,2\pi/\vartheta)$, in particular for $a=2+\alpha$, and for $a$ slightly smaller than $2$.

\subsection{Metrics with cone points}\label{sec:metrics}
Let $c_{\kappa}$ be the metric of constant curvature $\kappa$ on a disc with one cone point of angle $\theta_i$. Let $\Vs$ be the space of functions $u$ on $S$ that are smooth on $S\setminus x$ and near each $x_i$ of the form
\begin{equation}\label{eq:Vs}
u=u_0+u_2r^2+\Ow(r^{2+\alpha})
\end{equation}
with constants $u_0,u_2$.

\begin{lemma}\label{lem:normalform}
Let $h\in\Met$. Near $x_i$ the metric $h$ is isometric to $e^{2v}c_{\kappa_i}$ with a function $v=\Ow(r^{2+\alpha})$. There is a unique hyperbolic metric $h_0$ on $S$ with cone angles $\theta_i$ at $x_i$ that is conformal to $h$, and $h=e^{2u}h_0$ with $u\in\Vs$. Conversely $e^{2u}h_0\in\Met$ for all $u\in\Vs$.
\end{lemma}
\begin{proof}
The curvature of $e^{-2v}h$ is $e^{2v}(K_h+\Delta_hv)$. So we have to solve $\Delta_hv=\kappa_ie^{-2v}-K_h$ on a small disc around $x_i$. For $v\in C^{2,\delta}_{2+\alpha}$ the right side is in $C^{0,\delta}_\alpha$, because $K_h=\kappa_i+\Ow(r^\alpha)$. The coefficients of $\Delta_h-\Delta$, where $\Delta$ is the Laplace operator of $\mathcal C_{\theta_i}$, are $\Ow(r^\alpha)$ for the second derivatives and $\Ow(r^{\alpha-1})$ for the first ones, and the norm of this operator from $C^{2,\delta}_{2+\alpha}$ to $C^{0,\delta}_\alpha$ tends to zero with the radius of the disc. By Lemma~\ref{lem:cone}(a) and the contraction principle there is a solution $v$ on a small disc, and $v=\Ow(r^{2+\alpha})$ by interior estimates on rescaled annuli. The metric $e^{-2v}h$ has constant curvature $\kappa_i$ and is asymptotic to the cone of angle $\theta_i$. Its holonomy around $x_i$ is therefore the rotation by $\theta_i$, and the metric is $c_{\kappa_i}$.

In particular the conformal structure of $h$ extends over the points $x_i$, and by the theorem of McOwen and Troyanov~\cite{McO88,Tro91} there is a unique hyperbolic metric $h_0$ with the angles $\theta_i$ in this conformal class, because of~\eqref{eq:anglesum}. There is a conformal coordinate $\zeta$ at $x_i$ in which $c_{\kappa_i}$ is a constant multiple of $|\zeta|^{\theta_i/\pi-2}(1+c|\zeta|^{\theta_i/\pi})^{-2}|d\zeta|^2$ with a constant $c$, and $h_0$ has this form in a coordinate $\zeta'=a\zeta(1+O(\zeta))$. Since $|\zeta|$ is comparable to $r^{2\pi/\theta_i}$ and $2\pi/\theta_i>2+\alpha$, the logarithm of the quotient is of the form~\eqref{eq:Vs}. The converse follows from the formula $K=e^{-2u}(-1-\Delta_{h_0}u)$.
\end{proof}

\begin{lemma}\label{lem:induced}
Let $N$ be a strictly convex regular domain. On each component of $\partial N$ the metrics $\I$ and $\III$ belong to $\Met$. If $B=s_i\id+\Ow(r^\alpha)$ at a point of $\Sigma_i$, then $\kappa_i=s_i^2-1>-1$ and $\kappa_i^*=1-s_i^{-2}<1$, and outside $\Sigma$ we have $K>-1$ and $K^*<1$.
\end{lemma}
\begin{proof}
In the coordinates~\eqref{eq:fermi} the surface is a graph $z=-\frac{s_i}2r^2+\Ow(r^{2+\alpha})$, if $z$ increases in the direction of $\nn$. So $\I=dr^2+r^2d\phi^2+\Ow(r^2)$ and $\III=s_i^2\I+\Ow(r^\alpha)$. The statements on the curvature follow from the formulas in Section~\ref{sec:conventions}.
\end{proof}

A metric $h\in\Met$ has a finite diameter, and a small disc around $x_i$ is bilipschitz to a cone disc. A \emph{smooth family} of elements of $\Met$ over a manifold $Q$ is a family
\[
h_t=e^{2u_t}\hat h_{\tau(t)},\qquad t\in Q,
\]
where $\tau\colon Q\to\T$ is smooth, $u_t\in\Vs$ depends smoothly on $t$ together with the constants and all norms in~\eqref{eq:Vs}, and $\hat h_\tau$ is a smooth family of hyperbolic metrics that represent $\tau\in\T$ and do not depend on $\tau$ near $x$. Such families $\hat h_\tau$ exist locally on $\T$, since a neighbourhood of $x_i$ of a fixed size is isometric to the same cone disc for all hyperbolic metrics with angles $\theta_i$~\cite[Sec.~4.5]{TomU}. By Lemma~\ref{lem:normalform} every element of $\Met$ belongs to such a family.

\subsection{Results from the preprint \texorpdfstring{\cite{TomU}}{[TomU]}}\label{sec:facts}
We use the following statements for $g\in\QF$. The numbers in parentheses are those in version~2 of~\cite{TomU}, where also the contributions of~\cite{MS09,LS14,CS19} to them are described.
\begin{enumerate}[label=\textup{(U\arabic*)}]
\item\label{U1} The space $\QF$ is a connected Hausdorff manifold of dimension $2D$. A neighbourhood of $g$ corresponds to the conjugacy classes of representations $\pi_1(M_r)=\pi_1(S\setminus x)\to\PSL_2(\C)$ close to the holonomy of $g$ that map the loops around $\Sigma_i$ to rotations by $\theta_i$; these classes form a complex manifold $\cR$. The holonomy is irreducible. Metrics $g'$ close to $g$ are represented on a given compact subset of $M$ by hyperbolic cone metrics $\mathbf m_{g'}$ that depend smoothly on $g'$ and coincide near $\Sigma$. (Sections~2.2 and~2.3, Lemmas~2.3 and~3.9, Proposition~1.4.)
\item\label{U2} Let $K$ be a non-empty compact convex subset of $(M,g)$. The rays that start at $K$ in the direction of the exterior normal vectors define a homeomorphism from the product of the unit normal bundle of $K$ and $(0,\infty)$ to $M\setminus K$, and those that meet $\Sigma$ at a point different from the starting point are contained in $\Sigma$. The nearest point retraction $M\to K$ does not increase lengths and maps $\Sigma_i$ to $\Sigma_i$. If $K$ is orthogonal to $\Sigma$, then the retraction is homotopic to the identity on $M_r$ through maps to $M_r$. (Lemma~2.1(c).)
\item\label{U3} We call a simple closed curve in $S\setminus x$ \emph{essential} if it is neither contractible in $S\setminus x$ nor homotopic to a loop around one of the points $x_i$. If $h_j$ is a sequence in $\T$ such that the lengths $L_a(h_j)$ of the geodesics in the class of $a$ are bounded for every essential simple closed curve $a$, then $h_j$ stays in a compact subset of $\T$. (Lemma~2.1(b).)
\item\label{U4} There is a finite Galois covering $\bar S\to S$ by a closed surface of genus at least two, branched over $x$, whose branching orders $k_i$ satisfy $k_i\theta_i\ge2\pi$, so that $k_i\ge3$. The universal covering $X$ of $\bar S\times\R$ with the lifted metric is a $\mathrm{CAT}(-1)$ space, and the preimages of compact convex subsets of $M$ in $X$ are convex. (Lemma~2.2 and the proof of Proposition~3.1.)
\item\label{U5} The convex core $C(g)$ is contained in every non-empty compact convex set. Either it is a totally geodesic surface, and $g$ is called \emph{Fuchsian}, or it has interior points. It is orthogonal to $\Sigma$, and its boundary metrics $m(g)=(m_-(g),m_+(g))\in\T\times\T$ and the set $C(g)$ depend continuously on $g$. (Propositions~3.1 and~3.4.)
\item\label{U6} There is $\eps_1>0$, which depends only on $\theta$ and on $(S,x)$, such that for every $g\in\QF$ different lifts of the lines $\Sigma_i$ to $X$ have distance at least $2\eps_1$, and the tubes of radius $\eps_1$ around the $\Sigma_i$ in $M$ are embedded and disjoint. (Lemma~3.5.)
\item\label{U7} If $g_j\in\QF$ and $m(g_j)$ stays in a compact subset of $\T\times\T$, then a subsequence of $(g_j)$ converges in $\QF$. (Proposition~3.10.)
\item\label{U8} If a map $(S,h)\to(S,h')$ between elements of $\T$ has degree one, does not increase distances and fixes the points $x_i$, then it is an isometry. If it is homotopic to the identity in $S\setminus x$ on the complement of small discs around $x$, then $h=h'$ in $\T$. (Lemma~3.2.)
\item\label{U9} For every $k\in(-1,0)$ and every pair in $\T\times\T$ there is exactly one $g\in\QF$ and exactly one convex regular domain in $(M,g)$ whose boundary has constant curvature $k$ and whose boundary metrics are the given ones up to the factor $|k|^{-1}$. Every $(M,g)$ with $g\in\QF$ contains exactly one regular domain $N_k(g)$ whose boundary has constant curvature $k$. (Proposition~5.6 and Section~5.1.)
\end{enumerate}
We also use the identity in~\cite[Prop.~4.5]{TomU}, which is stated in Section~\ref{sec:metricrigidity}.

A strictly convex regular domain is convex, as we have said in the introduction. This is shown in the first part of the proof of~\cite[Lemma~5.2]{TomU}, which uses only that $B>0$ outside $\Sigma$ and that the boundary is orthogonal to $\Sigma$.

\subsection{Markings}\label{sec:markings}
Let $N$ be a regular domain.

\begin{lemma}\label{lem:marking}
The inclusions of $N\setminus\Sigma$ and of the regular parts of the two components of $\partial N$ in $M_r$ are homotopy equivalences.
\end{lemma}
\begin{proof}
We remove small open tubes around $\Sigma$. Let $S^\circ$ be the complement of small discs around $x$ in $S$, and let $N^\circ$ and $F_\pm$ be the remaining parts of $N$ and of the two components of $\partial N$, which are homeomorphic to $S$. As $\partial N$ is orthogonal to $\Sigma$, the projection to $S$ is a homeomorphism on $\partial N$ near $\Sigma$, and the tubes can be chosen such that $F_\pm\to S^\circ$ is a homeomorphism on the boundary circles. Since $n\ge1$, this map has degree $\pm1$ and is therefore onto on fundamental groups. Both groups are free of the same finite rank, and free groups are Hopfian. So it is an isomorphism, and $F_\pm\to S^\circ\times\R$ is a homotopy equivalence.

The surfaces $F_-$ and $F_+$ divide $S^\circ\times\R$ into $N^\circ$ and two other pieces. By the first step $\pi_1(F_\pm)$ injects into the fundamental groups of the adjacent pieces, and by the theorem of van Kampen $\pi_1(N^\circ)$ injects into $\pi_1(S^\circ\times\R)$. Since the composition $\pi_1(F_-)\to\pi_1(N^\circ)\to\pi_1(S^\circ\times\R)$ is an isomorphism, both maps are isomorphisms. A sphere in the interior of $N^\circ$ bounds a ball in $S^\circ\times\R$, and this ball does not contain $F_\pm$, whose fundamental group is not trivial and injects. So $N^\circ$ is irreducible, and it is a product $F_-\times[0,1]$ by~\cite[Thm.~10.2]{Hem76}.
\end{proof}

A map between subsets of $S\setminus x$, of $M_r$ and of the regular part of $\partial N$ is \emph{compatible with the markings} if its composition with the projection to $S\setminus x$ is homotopic in $S\setminus x$ to the projection of its domain. A homeomorphism from $S$ to a component of $\partial N$ is compatible with the markings if it maps $x_i$ to $\Sigma_i$ and its restriction to $S\setminus x$ has this property. We say that a pair $(g,N)$ \emph{realizes} a pair $(h_-,h_+)$ of metrics by $\I$, or by $\III$, if there are isometries from $(S,h_\pm)$ to the components $\partial_\pm N$ of $\partial N$ with the metric $\I$, or $\III$, that are compatible with the markings, where $\partial_\pm N$ is the component that faces the end $S\times\{\pm\infty\}$. We use the same definitions for the two boundary surfaces of an arbitrary compact convex set, which exist by Lemma~\ref{lem:boundary} if the set has interior points, and which are its two sides otherwise. For $h\in\Met$ an isometry of $h$ that is isotopic to the identity relative to $x$ is the identity, because it is a conformal automorphism of the surface $S\setminus x$ of negative Euler characteristic. So these isometries are unique.
\space
\section{The shape operator as the unknown}\label{sec:shape}

\subsection{Immersions with given metric}\label{sec:fundamental}
\begin{lemma}\label{lem:fundamental}
Let $h\in\Met$, and let $B$ be an endomorphism field on $S\setminus x$ that is smooth, self-adjoint and positive for $h$ and satisfies
\begin{equation}\label{eq:gc}
d^\nabla B=0,\qquad\det B=1+K_h,\qquad B=s_i\id+\Ow(r^\alpha)\ \text{ near }x_i
\end{equation}
with constants $s_i>0$. There is an immersion $f$ of the universal covering of $S\setminus x$ in $\HH^3$ with induced metric $h$ and shape operator $B$, equivariant with respect to a representation $\rho$ of $\pi_1(S\setminus x)$, and $f$ is unique up to isometries that preserve the orientation, if we prescribe whether $(df(e_1),df(e_2),\nn)$ is a positive or a negative basis for positive bases $(e_1,e_2)$ of $S$, where $\nn$ is the normal vector. The element $\rho(\gamma_i)$ is a rotation by $\theta_i$ for every loop $\gamma_i$ around $x_i$, and near $x_i$ the surface is orthogonal to the axis of $\rho(\gamma_i)$ and a graph $z=-\frac{s_i}2r^2+\Ow(r^{2+\alpha})$ over the plane orthogonal to the axis.
\end{lemma}
\begin{proof}
The first statement is the fundamental theorem for surfaces in $\HH^3$. The holonomy $\rho$ is that of a flat connection on a bundle of rank four, the sum of the tangent bundle and of a trivial bundle, which differs from the direct sum of the Levi-Civita connection of $h$ and of the trivial connection by bounded terms. The holonomy of this flat connection along the circle of radius $\eps$ around $x_i$ therefore tends for $\eps\to0$ to the rotation by $\theta_i$. Its conjugacy class does not depend on $\eps$. As $\theta_i\notin2\pi\Z$, it is the class of the rotation by $\theta_i$. Points at the distance $\eps$ from $x_i$ are moved by $\rho(\gamma_i)$ by $O(\eps)$, so they tend to a point of the axis, and the normal vector at this point is invariant and hence tangential to the axis, because $0<\theta_i<\pi$. The form of the graph follows by integration of the equation $\Hess z=-B+O(r)$.
\end{proof}

Conversely the boundary of a strictly convex regular domain defines a solution of~\eqref{eq:gc} on each side, by Lemma~\ref{lem:induced}.

\begin{remark}\label{rem:dual}
Let $B$ be a solution of~\eqref{eq:gc} and let $h^*=h(B\cdot,B\cdot)$ and $C=B^{-1}$. Then $C$ is self-adjoint for $h^*$, and by the formulas in Section~\ref{sec:conventions}
\begin{equation}\label{eq:dual}
d^{\nabla^*}C=0,\qquad\det C=1-K_{h^*},\qquad C=s_i^{-1}\id+\Ow(r^\alpha),\qquad h=h^*(C\cdot,C\cdot).
\end{equation}
So the surfaces with a given third fundamental form $h^*\in\Met$ of curvature smaller than $1$ correspond to the solutions of~\eqref{eq:dual}, which is the system~\eqref{eq:gc} with $1-K_{h^*}$ in place of $1+K_h$. The results of this section use only that $h\in\Met$, that $B$ is positive and self-adjoint, and the form of $B$ near $x$. They hold for~\eqref{eq:dual} as well.
\end{remark}

\subsection{Weights}\label{sec:weights}
From now on we fix a number $\beta\in(0,\alpha)$ and look for solutions $B$ with $B-s_i\id\in C^{1,\delta}_\beta$ near $x_i$.

\begin{lemma}\label{lem:weights}
Let $h\in\Met$, and let $B$ satisfy the first two equations in~\eqref{eq:gc} and $B-s_i\id\in C^{1,\delta}_\beta$ near $x_i$. Then $B=s_i\id+\Ow(r^\alpha)$.
\end{lemma}
\begin{proof}
Let $A=B-s_i\id$. Then $d^\nabla A=0$ and $s_i\tr A=K_h-\kappa_i-\det A$. So $\tr A\in C^{1,\delta}_\gamma$ with $\gamma=\min(\alpha,2\beta)$, and the traceless part $A_0$ satisfies $d^\nabla A_0\in C^{0,\delta}_{\gamma-1}$. On traceless self-adjoint endomorphisms of the flat cone, $d^\nabla$ is the operator $\partial_{\bar y}$ on the corresponding quadratic differentials $q\,dy^2$, for which Lemma~\ref{lem:cone}(b) holds with $\mu=-2$. For the metric $h$ the operator differs from this model by terms that map $C^{1,\delta}_\beta$ to $C^{0,\delta}_{\alpha+\beta-1}$. Since $\gamma\le\alpha<2\pi/\theta_i-2$, the number $\gamma$ is not one of the exponents in $-2+\frac{2\pi}{\theta_i}\Z$. By the lemma, $A_0$ is the sum of an element of $C^{1,\delta}_\gamma$ and of a holomorphic part that is $O(r^\beta)$ and therefore $O(r^{2\pi/\theta_i-2})$. So $A\in C^{1,\delta}_\gamma$. After finitely many steps $A\in C^{1,\delta}_\alpha$, and the higher derivatives are estimated on rescaled annuli.
\end{proof}

The number $\beta\in(0,\alpha)$ in this lemma is arbitrary. So a domain that is regular for a smaller exponent and whose boundary metrics belong to $\Met$ for the given one is regular for the given exponent. By Remark~\ref{rem:dual} the same is true for the third fundamental form. Hence the uniqueness in Theorems~\ref{thm:A} and~\ref{thm:B} holds among all regular domains, whatever exponent is used in the definition.

\subsection{The linearized equation}\label{sec:linear}
Let $h$ and $B$ be as in Lemma~\ref{lem:fundamental}. The linearization of the second equation in~\eqref{eq:gc} is $\det B\,\tr(B^{-1}A)=0$. Let $E_B$ be the bundle of the self-adjoint endomorphisms $A$ with $\tr(B^{-1}A)=0$, and let
\[
\Ps A=d^\nabla A,\qquad A\in E_B .
\]

\begin{proposition}\label{prop:fredholm}
For every $a\in(0,\alpha]$ and $l\ge1$ the operator $\Ps\colon C^{l,\delta}_a(E_B)\to C^{l-1,\delta}_{a-1}(\Lambda^2T^*S\otimes TS)$ is onto and has a bounded right inverse. Its kernel has the dimension $D$ and does not depend on $a$ and $l$.
\end{proposition}
\begin{proof}
We first take $a\in(0,\alpha)$ and consider $\Ps\colon W^{1,2}_a\to L^2_{a-1}$.

\emph{The index.} The bundle $E_B$ consists of the endomorphisms $A$ for which $h(A\cdot,\cdot)$ is traceless with respect to $h(B\cdot,\cdot)$, and the symbol of $\Ps$ is that of a Cauchy--Riemann operator. In the coordinate $-\log r$ a neighbourhood of $x_i$ is a half-cylinder on which $\Ps$ is asymptotic, with all derivatives, to the operator for $B=\id$ on the flat cone. The homogeneous solutions of this model are the real parts of $y^\nu dy^2$ with $\nu\in-2+\frac{2\pi}{\theta_i}\Z$, and $a$ lies strictly between the exponents $-2$ and $2\pi/\theta_i-2$. So $\Ps$ is a Fredholm operator~\cite[Thm.~6.2]{LM85}, and its index is constant in families of such operators. Let $B_\tau=(1-\tau)B+\tau\id$ for $\tau\in[0,1]$. The bundles $E_{B_\tau}$ are isomorphic by a continuous family of isomorphisms, and the models at the points $x_i$ do not depend on $\tau$. For $\tau=1$ the operator is $\bar\partial$ on quadratic differentials. An element of the kernel is $O(r^a)$ by interior estimates. In a conformal coordinate $\zeta$ at $x_i$ it is given by $q\,d\zeta^2$ with $|q|\le C|\zeta|^b$ and $b=\theta_i/\pi-2+a\theta_i/2\pi\in(-2,-1)$. So $q$ has at most a simple pole. Conversely a simple pole corresponds to $A=O(r^{2\pi/\theta_i-2})$, which is allowed. The space of quadratic differentials with at most simple poles at $x$ has the real dimension $2(3\,\mathrm{genus}(S)-3+n)=D$. The cokernel for $\tau=1$ corresponds, as we show below for all $\tau$, to vector fields that are holomorphic and vanish at $x$. These are sections of a line bundle of degree $\chi(S)-n<0$, and so they are zero. Hence the index of $\Ps$ is $D$.

\emph{The cokernel.} The dual space of $L^2_{a-1}$ with respect to the pairing $\int\langle\cdot,\cdot\rangle da$ is $L^2_{-1-a}$. Let $Y\in L^2_{-1-a}$ be a vector field that is orthogonal to the range of $\Ps$, where $\Lambda^2T^*S\otimes TS$ is identified with $TS$ by the area form. For $A$ with compact support in $S\setminus x$ we have
\[
\int\langle d^\nabla A,Y\rangle da=\int\tr(A\,\nabla Y\,J)\,da .
\]
So the symmetric part of $\nabla Y\,J$ is a multiple of $B^{-1}$ at each point, and $Y$ is smooth on $S\setminus x$. For a symmetric endomorphism $Q$ we have $J^{-1}QJ=\tr(Q)\id-Q$, and $J^{-1}B^{-1}J=B/\det B$. We conjugate with $J$ and obtain for $X=JY$
\begin{equation}\label{eq:cokernel}
\mathcal L_Xh=f\,h(B\cdot,\cdot)
\end{equation}
with a function $f$. By interior estimates on rescaled annuli $X\in C^{1,\delta}_{-1-a}$. The model of~\eqref{eq:cokernel} at $x_i$ is the equation $\partial_{\bar y}X=0$ with the exponents $1+\frac{2\pi}{\theta_i}\Z$, and the largest exponent below $1$ is $1-\frac{2\pi}{\theta_i}<-1-\alpha$. The difference of~\eqref{eq:cokernel} and of the model maps $C^{1,\delta}_b$ to $C^{0,\delta}_{b+\alpha-1}$. So we can apply Lemma~\ref{lem:cone}(b) with $\mu=1$ finitely many times and obtain $X=\kappa y+O(r^{1+\eps})$ near $x_i$ with $\kappa\in\C$ and $\eps>0$. In particular $X=O(r)$, and $\nabla X$ is bounded.

Let $\zeta$ be a conformal coordinate for $h$, let $h=\varrho|d\zeta|^2$ and $X=\chi\partial_\zeta$, and let $b_1\ge b_2>0$ be the eigenvalues of $B$. The trace of~\eqref{eq:cokernel} is $f\tr B=2\dvg X$, and its traceless part gives
\[
|\partial_{\bar\zeta}\chi|=\frac{b_1-b_2}{b_1+b_2}\,\bigl|\re(\partial_\zeta\chi+\chi\,\partial_\zeta\log\varrho)\bigr| .
\]
The first factor is at most a constant $k<1$. Near $x_i$ it is $O(r^\alpha)=O(|\zeta|^{\alpha\theta_i/2\pi})$, and $|\partial_\zeta\log\varrho|\le C/|\zeta|$. Hence on discs around all points of $S$, including the points $x_i$,
\begin{equation}\label{eq:beltrami}
|\partial_{\bar\zeta}\chi|\le k|\partial_\zeta\chi|+a_0|\chi|,\qquad a_0\in L^p\ \text{ for some }p>2 .
\end{equation}
Near $x_i$ we have $\chi=O(|\zeta|)$ with bounded derivatives, so that the point $x_i$ is removable. The inequality can be written as an equation $\partial_{\bar\zeta}\chi=\mu_1\partial_\zeta\chi+\mu_2\chi$ with measurable coefficients, $|\mu_1|\le k$ and $|\mu_2|\le a_0$. By the similarity principle of Bers and Nirenberg~\cite{BN55}, see~\cite[Thm.~3.1]{Aless10}, $\chi=e^\sigma F(w)$ with a continuous function $\sigma$, a quasiconformal homeomorphism $w$ and a holomorphic function $F$. If $X$ is not identically zero, then its zeros on $S$ are isolated and have a positive index. As $X$ vanishes at every $x_i$, the theorem of Poincar\'e and Hopf gives $n\le\chi(S)$. This is false for a sphere with $n\ge4$, for a torus with $n\ge1$ and for surfaces of higher genus. So $X=0$, and $\Ps\colon W^{1,2}_a\to L^2_{a-1}$ is onto with a kernel of dimension $D$. For $\tau=1$ we have $f=0$ on the traceless part, equation~\eqref{eq:cokernel} says that $X$ is a conformal vector field, and this is the statement used above.

\emph{H\"older spaces.} Let $b\in(0,\alpha]$ and choose $a\in(0,b)$. Then $C^{0,\delta}_{b-1}\subset L^2_{a-1}$. We show that $A\in W^{1,2}_a(E_B)$ and $\Ps A=\omega\in C^{0,\delta}_{b-1}$ imply $A\in C^{1,\delta}_b$ with
\begin{equation}\label{eq:hoelder}
\|A\|_{C^{1,\delta}_b}\le C\bigl(\|\omega\|_{C^{0,\delta}_{b-1}}+\|A\|_{L^2_a}\bigr).
\end{equation}
On compact subsets of $S\setminus x$ this is the interior regularity of elliptic systems of first order, and on annuli around $x_i$, rescaled to size one, the coefficients are bounded with all derivatives. This gives $A\in C^{1,\delta}_a$. Near $x_i$ we project $E_B$ to the traceless endomorphisms. The difference of $\Ps$ and its model has coefficients $\Ow(r^\alpha)$ in the first derivatives and $\Ow(r^{\alpha-1})$ in the terms of order zero. So $\partial_{\bar y}q$ is in $C^{0,\delta}_{b-1}$ for the function $q$ that corresponds to $A$, since $a+\alpha-1\ge b-1$. By Lemma~\ref{lem:cone}(b) $q$ is the sum of an element of $C^{1,\delta}_b$ and of a holomorphic part that is $O(r^a)$, whose exponents are at least $2\pi/\theta_i-2>b$. This proves~\eqref{eq:hoelder}. So $\Ps$ is onto between the H\"older spaces for the weight $b$, and by~\eqref{eq:hoelder} with $\omega=0$ its kernel is the same as in $W^{1,2}_a$. A subspace of finite dimension has a closed complement, and the inverse of $\Ps$ on it is bounded by the open mapping theorem. For $l>1$ one uses interior estimates on rescaled annuli.
\end{proof}

\subsection{The space of solutions}\label{sec:solutions}
\begin{proposition}\label{prop:manifold}
Let $h_t$, $t\in Q$, be a smooth family of elements of $\Met$ with $K_{h_t}>-1$ on $S\setminus x$ and at the cone points. The set $\mathcal G$ of the pairs $(t,B)$, where $B$ is a solution of~\eqref{eq:gc} for $h_t$, is a smooth manifold with the topology of $C^{1,\delta}_\beta$, and $\mathcal G\to Q$ is a submersion with fibres of dimension $D$. The tangent space of the fibre at $(t,B)$ is the kernel of $\Ps$. The map $\mathcal G\to\cR$ that associates with $(t,B)$ the class of $\rho$ is smooth near every pair for which this class belongs to the holonomy of an element of $\QF$.
\end{proposition}
\begin{proof}
Near a given $t_0$ we identify the self-adjoint endomorphisms for $h_t$ and for $h_{t_0}$ by a smooth family of bundle isomorphisms that are the identity near $x$, where the two metrics are conformal. We look for $B=s_i(t)\id+C^{1,\delta}_\beta$ with $s_i(t)=(1+\kappa_i(t))^{1/2}$. If $h_t=e^{2u}h_{t_0}$ near $x$, then the operators $d^\nabla$ for the two metrics differ by terms that are linear in $du=O(r)$ and in $B$ and that vanish for $B=s\id$. So the two equations in~\eqref{eq:gc} define a smooth map to $C^{0,\delta}_{\beta-1}\times C^{1,\delta}_\beta$. Its derivative with respect to $B$ is $A\mapsto(d^\nabla A,\det B\,\tr(B^{-1}A))$. For $(\omega,\varphi)$ in the target the tensor $A_1=\frac{\varphi}{2\det B}B$ solves the second equation, and $d^\nabla A_1\in C^{0,\delta}_{\beta-1}$. By Proposition~\ref{prop:fredholm} there is $A_2\in C^{1,\delta}_\beta(E_B)$ with $d^\nabla A_2=\omega-d^\nabla A_1$. So the derivative is onto, and its kernel is that of $\Ps$. The first statement follows from the implicit function theorem. The solutions are smooth, and by Lemma~\ref{lem:weights} they are of the form required in~\eqref{eq:gc}. The holonomy is obtained by solving an ordinary differential equation along loops in $S\setminus x$ and depends smoothly on $(t,B)$.
\end{proof}

\subsection{Domains}\label{sec:domains}
Let $h_t=(h_{-,t},h_{+,t})$, $t\in Q$, be a pair of smooth families with curvature larger than $-1$, let $\mathcal G_\pm$ be the corresponding manifolds of solutions and $\rho_\pm$ the holonomies. Here $\nn$ corresponds to the exterior normal vector of a domain. So in Lemma~\ref{lem:fundamental} we choose the positive basis for $\mathcal G_+$ and the negative one for $\mathcal G_-$. Let $\Zs$ be the set of all triples $(t,g,N)$, up to isotopies that preserve every line, such that $g\in\QF$ and $N$ is a strictly convex regular domain in $(M,g)$ that realizes $h_t$ by $\I$. A point of $\Zs$ determines shape operators $B_\pm$ on $S$ with $(t,B_\pm)\in\mathcal G_\pm$, and we give $\Zs$ the topology that is induced by the map
\begin{equation}\label{eq:topology}
\Zs\to Q\times\QF\times\mathcal G_-\times\mathcal G_+,\qquad(t,g,N)\mapsto(t,g,(t,B_-),(t,B_+)).
\end{equation}

\begin{proposition}\label{prop:zero}
The map~\eqref{eq:topology} is injective, and $\Zs$ is a Hausdorff space. A neighbourhood of $(t,g,N)$ in $\Zs$ is mapped homeomorphically onto a neighbourhood of the corresponding point in
\[
\{(t,B_-,B_+):(t,B_\pm)\in\mathcal G_\pm,\ \rho_-(t,B_-)=\rho_+(t,B_+)\in\cR\}.
\]
\end{proposition}
For fixed $t$ this set is defined in a manifold of dimension $2D$ by $2D$ equations, since $\cR$ has the real dimension $2D$.
\begin{proof}
For given $(t,g,B_-,B_+)$ the two equivariant immersions are unique up to isometries that preserve the orientation and commute with the holonomy $\rho$ of $g$. We show that only the identity commutes with $\rho$. Let $\psi\ne\id$ be such an isometry. Then $\rho$ preserves the set of fixed points of $\psi$ at infinity, which has one or two elements. As $\rho$ is irreducible, there are two, and $\rho$ preserves a geodesic $l$, but does not fix both of its ends. The image of a conjugate $c$ of a loop $\gamma_i$ is a rotation by $\theta_i\in(0,\pi)$ that preserves $l$. An isometry that preserves the orientation and exchanges the ends of $l$ is a rotation by $\pi$. So $\rho(c)$ fixes both ends of $l$. The subgroup of index two of $\pi_1(S\setminus x)$ whose elements fix both ends contains all these elements $c$ and belongs to a connected covering $S'\to S$ of degree two that is not branched over $x$. If $S$ is a sphere, there is no such covering. Otherwise the lift of $(M,g)$ to $S'\times\R$ has the same cone angles, both sides of~\eqref{eq:anglesum} are multiplied by two, and the holonomy of the lift is reducible. But a hyperbolic cone-manifold of this kind has an irreducible holonomy if the inequality~\eqref{eq:anglesum} holds, by the argument in~\cite[Sec.~2.2]{TomU}: if the holonomy were reducible, the developing map of the projective structure at infinity would define a meromorphic $1$-form with values in a flat line bundle, and a comparison of its degree with the orders of its zeros and poles contradicts~\eqref{eq:anglesum}. So the immersions in $\HH^3$ are determined by $(t,g,B_-,B_+)$.

We show that the domain in $M$ is determined, too. This has to be proved, because the developing map of $M_r$ is not injective on the universal covering $\tilde M_r$. After an isotopy we may assume that the metrics are equal. Let $N$ and $N'$ be domains in $(M,g)$ that realize $h_t$ and define the same operators $B_-$ and $B_+$. We consider the end $S\times\{+\infty\}$. Let $F$ and $F'$ be the isometries from $S\setminus x$ to the regular parts of $\partial_+N$ and $\partial_+N'$. They are compatible with the markings, and so they have lifts $\tilde F$ and $\tilde F'$ from $\tilde S$, the universal covering of $S\setminus x$, to $\tilde M_r$ that are equivariant with respect to the same isomorphism $\pi_1(S\setminus x)\to\pi_1(M_r)$. Let $\mathrm{dev}\colon\tilde M_r\to\HH^3$ be the developing map. The immersions $\mathrm{dev}\circ\tilde F$ and $\mathrm{dev}\circ\tilde F'$ have the same first fundamental form and the same shape operator, and they are equivariant with respect to $\rho$. By the first part of the proof they are equal.

Let $\mathcal E$ and $\mathcal E'$ be the components of $M_r\setminus N$ and $M_r\setminus N'$ at this end. By~\ref{U2} and since the boundaries are orthogonal to $\Sigma$, the exterior normal rays at the points outside $\Sigma$ define diffeomorphisms $G$ and $G'$ from $(S\setminus x)\times(0,\infty)$ to $\mathcal E$ and $\mathcal E'$. The inclusions of $\mathcal E$ and $\mathcal E'$ in $M_r$ are homotopy equivalences by Lemma~\ref{lem:marking} and the product structure. So the universal coverings $\tilde{\mathcal E}$ and $\tilde{\mathcal E}'$ are connected subsets of $\tilde M_r$, and the lifts $\tilde G$ and $\tilde G'$ of $G$ and $G'$ that start at $\tilde F$ and $\tilde F'$ satisfy $\mathrm{dev}\circ\tilde G=\mathrm{dev}\circ\tilde G'$, because the rays have the same initial points and directions in $\HH^3$. The map
\[
\tilde\varphi=\tilde G'\circ\tilde G^{-1}\colon\tilde{\mathcal E}\to\tilde{\mathcal E}'
\]
commutes with $\pi_1(M_r)$, since both $\tilde G$ and $\tilde G'$ are equivariant with respect to the same isomorphism, and $\mathrm{dev}\circ\tilde\varphi=\mathrm{dev}$.

Let $\partial_\infty$ be the boundary at infinity of $M_r$ at this end. It is a surface homeomorphic to $S\setminus x$ with a complex structure of finite type, in which the points $x_i$ are punctures~\cite{MS09}, and $\mathrm{dev}$ extends to a local homeomorphism from $\tilde M_r\cup\tilde\partial_\infty$ to $\HH^3\cup\partial_\infty\HH^3$, where $\tilde\partial_\infty$ is the universal covering of $\partial_\infty$. In the $\mathrm{CAT}(-1)$ space $X$ of~\ref{U4} let $\bar\xi$ be a point at infinity outside the limit set of the preimage of $N$. A Busemann function of $\bar\xi$ is convex and tends to infinity on this closed convex set, so that it attains its minimum there, at exactly one point because horoballs are strictly convex. The exterior normal rays of the preimage that end at $\bar\xi$ are those that start at a minimum. So there is exactly one of them. If $\bar\xi$ is the end of a singular line, then this ray is contained in the line, since $N$ is orthogonal to $\Sigma$. So no ray that starts outside the singular lines ends there. An exterior normal ray does not end in the limit set, because the closed convex set contains the rays from its points to the points of its limit set. The points of $\partial_\infty$ have neighbourhoods that do not meet $N$, and by~\ref{U2} the rays that start outside $\Sigma$ stay in $M_r$ and can be lifted to $\tilde M_r$. Hence the lifted normal rays of $N$ end in $\tilde\partial_\infty$, and every point $\xi\in\tilde\partial_\infty$ is the end of exactly one of them. The same holds for $N'$. Let $\xi'$ be the end of the image of this ray under $\tilde\varphi$. Then $\mathrm{dev}(\xi)=\mathrm{dev}(\xi')$. There are neighbourhoods of $\xi$ and $\xi'$ in $\tilde M_r\cup\tilde\partial_\infty$ that do not meet the preimages of $N$ and $N'$ and are mapped by $\mathrm{dev}$ homeomorphically onto the same half-ball around $\mathrm{dev}(\xi)$. On the first one $\tilde\varphi$ is the composition of $\mathrm{dev}$ and of the inverse of $\mathrm{dev}$ on the second one, because this is true near the end of the ray and the half-ball is connected. So $\tilde\varphi$ extends to a map $\tilde\partial_\infty\to\tilde\partial_\infty$ that is locally conformal and commutes with $\pi_1(M_r)$. The inverse of $\tilde\varphi$ extends in the same way. Hence we obtain a conformal automorphism of $\partial_\infty$ that is homotopic to the identity. As $\partial_\infty$ is of finite type and $\chi(S\setminus x)<0$, it is the identity. So the extension of $\tilde\varphi$ to $\tilde\partial_\infty$ is a covering transformation, and since it commutes with $\pi_1(S\setminus x)$, which has a trivial centre, it is the identity. In particular $\xi'=\xi$, and $\tilde\varphi$ is the identity in a neighbourhood of $\xi$. Therefore $\tilde\varphi$ and the inclusion of $\tilde{\mathcal E}$ are two lifts of $\mathrm{dev}|_{\tilde{\mathcal E}}$ with respect to the local homeomorphism $\mathrm{dev}$ that agree on an open set. They are equal, because $\tilde{\mathcal E}$ is connected. So $\tilde G=\tilde G'$ and $F=F'$.

The same argument applies to the other end. So $\partial N=\partial N'$ and $N=N'$. This proves that~\eqref{eq:topology} is injective, and $\Zs$ is a Hausdorff space because $\QF$ is one by~\ref{U1}.

Let $(t,B_-,B_+)$ be a point of the set in the proposition close to the one that belongs to $(t_0,g_0,N_0)$. The class $\rho_-=\rho_+$ determines a metric $g\in\QF$ close to $g_0$ by~\ref{U1}, and $g$ depends continuously on $(t,B_\pm)$. In the representation of $g$ by $\mathbf m_g$ the developing maps are close to that of $g_0$ on compact sets. The equivariant immersions that belong to $B_\pm$ are close to those of $\partial N_0$ and have unique lifts to $\tilde M_r$ that are close to the lifts of $\partial_\pm N_0$, since the developing maps are local homeomorphisms. They define surfaces that are close to $\partial N_0$, in $C^1$ outside $\Sigma$ and as graphs over the discs orthogonal to $\Sigma$ near $\Sigma$, by Lemma~\ref{lem:fundamental}. So they are embedded and disjoint, and they bound a strictly convex regular domain that realizes $h_t$. This defines a point of $\Zs$ close to $(t_0,g_0,N_0)$. By the injectivity of~\eqref{eq:topology} every point of $\Zs$ close to $(t_0,g_0,N_0)$ is obtained in this way, and the two maps are inverse to each other.
\end{proof}

For the third fundamental form we define $\Zs$ in the same way, with families $h_t$ of curvature smaller than $1$ and with the solutions $C$ of~\eqref{eq:dual} in place of $B$. By Remark~\ref{rem:dual} Propositions~\ref{prop:manifold} and~\ref{prop:zero} hold in this case.
\space
\section{Infinitesimal rigidity}\label{sec:rigidity}

\subsection{Deformations as closed forms}\label{sec:forms}
We regard $\HH^3$ as a subset of the Minkowski space $\R^{3,1}$ and identify $\so(3,1)$ with $\Lambda^2\R^{3,1}$ by
\[
(a\wedge b)(v)=\langle a,v\rangle b-\langle b,v\rangle a .
\]
Let $f$ be an immersion of the universal covering $\tilde S$ of $S\setminus x$ as in Lemma~\ref{lem:fundamental}, with holonomy $\rho$, and let $\nn$ be its normal vector, a map to the de Sitter space in $\R^{3,1}$. For endomorphism fields $A$ and $W$ of the tangent bundle we consider the $1$-forms
\[
\omega_A(X)=\nn\wedge AX,\qquad\omega^*_W(X)=WX\wedge f
\]
with values in $\so(3,1)$. The element $\omega_A(X)$ maps $f$ to $0$ and $\nn$ to $AX$, and $\omega^*_W(X)$ maps $f$ to $WX$ and $\nn$ to $0$. If $A$ and $W$ are defined on $S\setminus x$, these forms are equivariant with respect to $\Ad\rho$.

\begin{lemma}\label{lem:forms}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $A$ be self-adjoint for $\I$. Then $\omega_A$ is closed if and only if $d^\nabla A=0$ and $\tr(B^{-1}A)=0$.
\item Let $W=BA^*$. Then $\omega^*_W$ is closed if and only if $A^*$ is self-adjoint for $\III$, $d^{\nabla^*}A^*=0$ and $\tr(BA^*)=0$.
\item Let $\ast$ be the complex structure of $\so(3,1)\cong\mathfrak{sl}_2(\C)$. There is a sign that depends only on the orientations such that $\ast\,\omega_A=\pm\omega^*_{JA}$. The equation $BA^*=\pm JA$ defines a bijection between the tensors $A^*$ in~\textup{(b)} and the tensors $A$ in~\textup{(a)}.
\end{enumerate}
\end{lemma}
\begin{proof}
For a tangential field $W$ we have, for the flat connection of $\R^{3,1}$,
\[
D_Xf=X,\qquad D_X\nn=BX,\qquad D_XW=\nabla_XW+\langle X,W\rangle f-\langle BX,W\rangle \nn .
\]
This gives
\[
d\omega_A(X,Y)=BX\wedge AY-BY\wedge AX+\nn\wedge(d^\nabla A)(X,Y)+\bigl(\langle X,AY\rangle-\langle Y,AX\rangle\bigr)\nn\wedge f .
\]
The last term vanishes, and the first two add up to $\det B\,\tr(B^{-1}A)$ times $X\wedge Y$. This proves~(a). Similarly
\begin{align*}
d\omega^*_W(X,Y)={}&(d^\nabla W)(X,Y)\wedge f-\bigl(\langle BX,WY\rangle-\langle BY,WX\rangle\bigr)\nn\wedge f\\
&+WY\wedge X-WX\wedge Y,
\end{align*}
and the last two terms are $-\tr W$ times $X\wedge Y$. For $W=BA^*$ we have $\langle BX,WY\rangle=\III(X,A^*Y)$ and $d^\nabla(BA^*)=B\,d^{\nabla^*}A^*$, which proves~(b). The complex structure is the Hodge operator of $\Lambda^2\R^{3,1}$ up to a sign, and it maps $\nn\wedge w$ to $\pm Jw\wedge f$ for tangential vectors $w$. Let $W=JA$. Then $\tr W=0$ if and only if $A$ is self-adjoint, and $BJA$ is symmetric if and only if $\tr(JBJA)=-\det B\,\tr(B^{-1}A)$ vanishes. This proves~(c).
\end{proof}

The geometric meaning is the following. Let $B_\tau$ be a path of solutions of~\eqref{eq:gc} for a fixed metric $h$ with derivative $A$ at $\tau=0$, and let $f_\tau$ be the corresponding immersions. The derivative of $f_\tau$ at $\tau=0$ is $\kappa(p)f(p)$ with a map $\kappa\colon\tilde S\to\so(3,1)$ that satisfies $d\kappa=\omega_A$. To first order the surface is moved near each point $p$ by the Killing field $\kappa(p)$, and the derivative of the holonomy is the cohomology class of the cocycle of $\kappa$, that is, the class $[\omega_A]\in H^1(\pi_1(S\setminus x),\Ad\rho)$. In the same way, if $h^*$ is fixed and $A^*$ is the derivative of $C=B^{-1}$, then the derivative of the holonomy is $[\omega^*_W]$ with $W=BA^*$, because the variation of $df=d\nn\circ C$ is $d\nn\circ A^*$. The tangent space of $\cR$ is the complex subspace of the classes for which the derivatives of the traces of the elements $\rho(\gamma_i)$ vanish.

\subsection{Rigidity for the metric}\label{sec:metricrigidity}
We use the following result~\cite[Prop.~4.5]{TomU}, which extends the integration by parts of Dular and Schlenker~\cite[Sec.~3]{DS26} to manifolds with particles. We state it only for deformations that preserve the boundary metric. Let $N$ be a regular domain in $(M,g)$, let $v\in T_g\QF$, and let $\dot{\mathbf m}(v)$ be the derivative of the metrics $\mathbf m_{g'}$ from~\ref{U1} in the direction $v$. Let $Z$ be a smooth vector field along $\partial N\setminus\Sigma$ with
\begin{equation}\label{eq:Zform}
Z=\mathsf u\nn+\mathsf X,\qquad\mathsf X=\kappa y+\Ow(r^{1+\alpha}),\qquad\mathsf u=\mathsf u_0+\mathsf u_2r^2+\Ow(r^{2+\alpha})
\end{equation}
near $\Sigma$, where $\mathsf X$ is tangential, $\kappa\in\C$ and $\mathsf u_0,\mathsf u_2\in\R$ are constants for each point of $\Sigma\cap\partial N$, and $y$ is the position vector on the cone. We extend $Z$ to $N$ such that $Z$ and $\nabla Z$ are bounded and $|\nabla^jZ|\le C_jr^{1+\alpha-j}$ near $\Sigma$ for $j\ge2$, which is possible by~\eqref{eq:Zform}, and suppose that the deformation $\dot{\mathbf m}(v)+\mathcal L_Zg$ of $N$ satisfies $\dot{\I}=0$. Then there is a vector field $V$ on $N\setminus\Sigma$ that is bounded together with $\nabla V$ and satisfies $V-Z=\mathsf f\nn$ on $\partial N$ with a function $\mathsf f$, such that $\dot g=\dot{\mathbf m}(v)+\mathcal L_Vg$ satisfies
\begin{equation}\label{eq:identity}
\int_N\bigl(|d^\nabla\dot g|^2+|\dot g|^2\bigr)dv+\int_{\partial N}\bigl(4H\mathsf f^2+\langle Pw,w\rangle\bigr)da=0,
\end{equation}
where $P=H\id-B$ and $w=(\dot g(\nn))^\top-2\nabla\mathsf f$. If $\dot g=0$, then $v=0$~\cite[Cor.~4.6]{TomU}.

In~\cite{TomU} this is applied to surfaces of constant curvature, but the proposition is stated and proved for all regular domains. On the boundary the proof uses only the Codazzi equation $\dvg B=\nabla H$ and that $P\ge0$. The lines do not contribute to~\eqref{eq:identity} because $V$ and $\nabla V$ are bounded, and for this it is important that $2\pi/\theta_i-1>1$.

\begin{theorem}\label{thm:rigid}
Let $N$ be a strictly convex regular domain in $(M,g)$, and let $A_\pm$ be elements of the kernel of $\Ps$ on $\partial_\pm N$ with $[\omega_{A_-}]=[\omega_{A_+}]$ in $H^1(\pi_1(M_r),\Ad\rho)$. Then $A_-=0$ and $A_+=0$.
\end{theorem}
\begin{proof}
There are maps $\kappa_\pm$ on the universal coverings with $d\kappa_\pm=\omega_{A_\pm}$ that have the same cocycle $c$. Let $p$ be a lift of $x_i$ in the completion, fixed by $\gamma_i$. Since $A_\pm=\Ow(r^\alpha)$, we have $\kappa_\pm=\kappa^0+\Ow(r^{1+\alpha})$ near $p$ with a constant $\kappa^0$, which depends on the side. So $c(\gamma_i)=\kappa^0-\Ad\rho(\gamma_i)\kappa^0$, and $c$ is tangential to $\cR$. By~\ref{U1} there is $v\in T_g\QF$ whose cocycle is $c$. We represent the metrics close to $g$ by $\mathbf m_{g'}$ with developing maps that depend smoothly on $g'$. The difference $Z$ of the field $\kappa_\pm(p)f(p)$ and of the derivative of the developing maps in the direction $v$ is invariant, and it defines a vector field along $\partial N\setminus\Sigma$.

We show that $Z$ has the form~\eqref{eq:Zform}. Near $\Sigma_i$ the derivative of the developing maps is a Killing field $\kappa'$ with the same value of the cocycle on $\gamma_i$, because $\mathbf m_{g'}$ does not depend on $g'$ there. So $\kappa^0-\kappa'$ commutes with the rotation $\rho(\gamma_i)$, and it is the sum of an infinitesimal rotation about the axis and of an infinitesimal translation along it. Along a graph $z=-\frac{s_i}2r^2+\Ow(r^{2+\alpha})$ such a field has the form~\eqref{eq:Zform}. The remaining part is $(\kappa_\pm(p)-\kappa^0)f(p)$. The form $\omega_{A_\pm}$ at a point $q$ vanishes on $f(q)$. So the integral of $\omega_{A_\pm}$ along the ray to $p$, evaluated at $f(p)$, is $\Ow(r^{2+\alpha})$.

Since $(D_X\kappa_\pm)f=\omega_{A_\pm}(X)f=0$, the deformation defined by $v$ and $Z$ satisfies $\dot{\I}=0$. All terms in~\eqref{eq:identity} are non-negative, and $H>0$. So $\dot g=0$ and $\mathsf f=0$, and $v=0$. We may take $c=0$ and the constant path in $\QF$. Then $V$ is a Killing field on $N\setminus\Sigma$. It is zero because the holonomy is irreducible. So $Z=V-\mathsf f\nn=0$, that is, $\kappa_\pm(p)f(p)=0$ for all $p$. We differentiate and use $\omega_{A_\pm}(X)f=0$ again, and obtain $\kappa_\pm(p)X=0$ for all tangential vectors $X$. So $\kappa_\pm=0$ and $A_\pm=0$.
\end{proof}

\subsection{Rigidity for the third fundamental form}\label{sec:thirdrigidity}
Let $\Ps^*$ be the operator $\Ps$ for the system~\eqref{eq:dual}, that is, $\Ps^*A^*=d^{\nabla^*}A^*$ on tensors $A^*$ that are self-adjoint for $\III$ and satisfy $\tr(C^{-1}A^*)=\tr(BA^*)=0$.

\begin{theorem}\label{thm:rigidthree}
Let $N$ be a strictly convex regular domain in $(M,g)$, and let $A^*_\pm$ be elements of the kernel of $\Ps^*$ on $\partial_\pm N$ such that the forms $\omega^*_W$ with $W=BA^*_\pm$ on the two components have the same class in $H^1(\pi_1(M_r),\Ad\rho)$. Then $A^*_-=0$ and $A^*_+=0$.
\end{theorem}
\begin{proof}
Let $A_\pm$ be defined by $BA^*_\pm=\pm JA_\pm$ as in Lemma~\ref{lem:forms}(c), where the sign is the same on both components, if both are oriented as the boundary of $N$ and $\nn$ is the exterior normal vector. Then $A_\pm$ is in the kernel of $\Ps$. The weights do not change, since $B$ and $B^{-1}$ are of the form $s\id+\Ow(r^\alpha)$ with $s>0$. By Lemma~\ref{lem:forms}(c) the classes of $\omega_{A_-}$ and $\omega_{A_+}$ are obtained from those of the forms $\omega^*_W$ by the multiplication by $i$ or $-i$, the same on both sides. So they are equal, and $A_\pm=0$ by Theorem~\ref{thm:rigid}.
\end{proof}

\begin{corollary}\label{cor:local}
For a pair of smooth families of metrics in $\Met$ with curvature larger than $-1$, the projection $\Zs\to Q$ is a local homeomorphism. For the third fundamental form and families with curvature smaller than $1$ the same holds.
\end{corollary}
\begin{proof}
Consider a point of $\Zs$ and its parameter $t$. By Theorem~\ref{thm:rigid} the derivatives of $\rho_-$ and $\rho_+$ on the fibres of $\mathcal G_\pm$ over $t$ are injective, and their images, of dimension $D$ each, intersect only in $0$. As $\dim\cR=2D$, the condition $\rho_-=\rho_+$ is transversal on the fibres. By the implicit function theorem the set in Proposition~\ref{prop:zero} is near this point the graph of a map defined on a neighbourhood of $t$ in $Q$. For the third fundamental form we use Theorem~\ref{thm:rigidthree}.
\end{proof}
\space
\section{The conditions on closed geodesics}\label{sec:conditions}

\subsection{Necessity}\label{sec:necessity}
\begin{proposition}\label{prop:necessary}
The third fundamental forms of the boundary of a strictly convex regular domain satisfy~\ref{G0} and~\ref{G1}.
\end{proposition}
\begin{proof}
Let $\gamma$ be a closed geodesic of $\III$ in $S\setminus x$ of length $\ell$, and let $f(s)$ and $\nn(s)$ be the position and the normal vector along a lift, where $s$ is the arc length for $\III$. With $C=B^{-1}$ and $b=\III(C\nn',\nn')$ the equation of a geodesic is
\[
\nn''=-\nn+bf .
\]
We have $b\ge b_0>0$, since $\gamma$ is compact. Let $\tau$ be a unit vector orthogonal to $f$, $\nn$ and $\nn'$. Then $f'=b\nn'+a\tau$ with a function $a$, and $\tau'=af$. We consider
\[
p(t,s)=\cosh t\,f(s)+\sinh t\,\tau(s),\qquad(t,s)\in\R^2 .
\]
The derivatives are $p_t=\sinh t\,f+\cosh t\,\tau$ and $p_s=b\cosh t\,\nn'+ap_t$. So $p$ is an immersion in $\HH^3$ with the normal vector $\nn(s)$, the induced metric
\[
(dt+a\,ds)^2+b^2\cosh^2t\,ds^2
\]
and the second fundamental form $b\cosh t\,ds^2$. By the Gauss equation the metric is hyperbolic. The quotient by $s\mapsto s+\ell$ is a complete annulus $\mathcal E$, because $b\ge b_0$ and the lines $s=\mathrm{const}$ are complete geodesics. The length of a curve that generates $\pi_1(\mathcal E)$ tends to infinity if the curve leaves every compact set. So there is a closed geodesic $c$ of $\mathcal E$ in this class. The lines $s=\mathrm{const}$ lift to disjoint geodesics of the hyperbolic plane, and $c$ crosses each of them once. So $s$ is monotone along $c$. Let $\sigma$ be the arc length of $c$. As a curve in $\HH^3$, $c$ has the curvature
\[
b\cosh t\Bigl(\frac{ds}{d\sigma}\Bigr)^2=\Bigl|\Bigl\langle\frac{dc}{d\sigma},\nn'\Bigr\rangle\Bigr|\,\Bigl|\frac{ds}{d\sigma}\Bigr|\le\Bigl|\frac{ds}{d\sigma}\Bigr| .
\]
Hence the total curvature of $c$ over one period is at most $\ell$.

If $\gamma$ is contractible in $S\setminus x$, then $f$, $\nn$ and $c$ are closed curves. The total curvature of a closed curve in $\HH^3$ is larger than $2\pi$ by a theorem of Tsukamoto~\cite[Thm.~1]{Tsu74}, and so $\ell>2\pi$.

If $\gamma$ is freely homotopic to a simple loop around $x_i$, then $c$ is equivariant with respect to a rotation $R$ by the angle $\theta_i$ about a line $\tilde\Sigma$. The curve $c$ is not contained in $\tilde\Sigma$, because $R$ fixes the points of $\tilde\Sigma$. Let $P$ be a point of $c$ outside $\tilde\Sigma$. If an arc of a curve in $\HH^3$ is replaced by a geodesic segment, the total curvature does not increase; this follows from the formula of Gauss and Bonnet for triangles. So the total curvature of $c$ over one period is at least the exterior angle at $P$ of the polygonal line with the vertices $R^mP$, $m\in\Z$. This line lies in the plane through $P$ orthogonal to $\tilde\Sigma$ and consists of the bases of isosceles triangles with the angle $\theta_i$ at the axis. Their angles $\eta$ at the base satisfy $\theta_i+2\eta<\pi$. The exterior angle is $\pi-2\eta>\theta_i$, and $\ell>\theta_i$.
\end{proof}

\subsection{Angles of the form \texorpdfstring{$2\pi/k$}{2pi/k}}\label{sec:orbifold}
Let $\theta_i=2\pi/k_i$ with integers $k_i\ge3$, and let $\bar S\to S$ be a finite Galois covering by a closed surface that is branched of order $k_i$ over $x_i$. An element of $\Met$ lifts to a metric on $\bar S$ of class $C^{2,\alpha}$ with continuous curvature, by Lemma~\ref{lem:normalform}. Under this lift the conditions of Theorem~\ref{thm:B} become those of~\cite[Thm.~0.2]{Sch06}.

\begin{proposition}\label{prop:orbifold}
Let $h^*\in\Met$ have curvature $K^*<1$, also at the cone points. Then~\ref{G0} and~\ref{G1} hold if and only if all closed geodesics of the lifted metric that are contractible in $\bar S$ are longer than $2\pi$.
\end{proposition}
\begin{proof}
Let $\Sc$ be the universal covering of $\bar S$ with the lifted metric. It is homeomorphic to a plane and has a cocompact group $\Gamma$ of isometries with quotient $S$. For every point $\tilde x$ over $x_i$ the group $\Gamma$ contains the rotation $R$ by the angle $\theta_i$ about $\tilde x$. The closed geodesics that are contractible in $\bar S$ are the images of the closed geodesics of $\Sc$.

Suppose that all closed geodesics of $\Sc$ are longer than $2\pi$. A closed geodesic of $S\setminus x$ that is contractible in $S\setminus x$ lifts to a closed geodesic of $\Sc$. One of length $\ell$ in the class of a simple loop around $x_i$ lifts to a geodesic $c$ with $c(s+\ell)=R^{\pm1}c(s)$ for one of the rotations $R$, and $c$ is closed with the length $k_i\ell>2\pi$. This gives~\ref{G0} and~\ref{G1}.

For the converse let~\ref{G0} and~\ref{G1} hold. As $\bar S$ is compact, there is $\kappa_0\in(0,1)$ with $K^*\le\kappa_0$. Suppose that $\Sc$ has a closed geodesic of length at most $2\pi$. Since $\Gamma$ acts cocompactly, there is a shortest closed geodesic, whose length we denote by $\ell\le2\pi$. There are no conjugate points at a distance smaller than $\pi/\sqrt{\kappa_0}>\pi\ge\ell/2$. By a lemma of Klingenberg~\cite[Lemma~5.6]{CE75}, whose proof applies because $\Gamma$ acts cocompactly, the injectivity radius of $\Sc$ is $\ell/2$. So points at a distance smaller than $\ell/2$ are joined by a unique shortest geodesic, and every closed geodesic of length $\ell$ is simple, with arcs of length at most $\ell/2$ that are shortest.

\emph{Step 1. Two different closed geodesics $\sigma,\sigma'$ of length $\ell$ are disjoint.} They cross each other at every common point. Since $\Sc$ is a plane, the number of common points is even. Suppose that there are two common points $p\ne q$. If $d(p,q)<\ell/2$, then the shortest geodesic from $p$ to $q$ is an arc of both, and $\sigma=\sigma'$. So $d(p,q)=\ell/2$, and there are arcs $a$ of $\sigma$ and $c$ of $\sigma'$ from $p$ to $q$ of length $\ell/2$ that make angles $\psi,\psi'\in(0,\pi)$ at $p$ and at $q$. For small $\eps>0$ let $q_a$ and $q_c$ be the points of $a$ and $c$ at the distance $\eps$ from $q$. By the formula for the first variation $d(q_a,q_c)<2\eps$. So all points of the shortest geodesic $e$ from $q_a$ to $q_c$ have a distance from $p$ smaller than $\ell/2$, and $e$ lies in the open disc of radius $\ell/2$ around $p$. In polar coordinates on this disc the metric is $dr^2+j^2d\phi^2$ with $j\ge\sin(\sqrt{\kappa_0}r)/\sqrt{\kappa_0}$, because $K^*\le\kappa_0$ and $\ell/2<\pi/\sqrt{\kappa_0}$. So $e$ is at least as long as the shortest geodesic on the sphere of curvature $\kappa_0$ between two points at the distance $\ell/2-\eps$ from a pole in directions that make the angle $\psi$. For $\eps\to0$ this distance tends to a positive number. But $e$ is shorter than $2\eps$, a contradiction.

\emph{Step 2.} Let $\sigma$ be a closed geodesic of length $\ell$, let $\mathcal D$ be the closed disc bounded by $\sigma$, and let $\tilde x\in\mathcal D$ be a point over $x_i$ with the rotation $R$. If $\tilde x\in\sigma$, then $\sigma$ and $R\sigma$ would cross at $\tilde x$ with the angle $\theta_i\in(0,\pi)$, against Step~1. Suppose that $R\sigma\ne\sigma$. Then these curves are disjoint, and $\mathcal D$ and $R\mathcal D$ have the point $\tilde x$ in common. So one of these discs is contained in the interior of the other one. But they have the same area, a contradiction. Hence $R\sigma=\sigma$ and $\tilde x$ is an interior point of $\mathcal D$.

\emph{Step 3. The disc $\mathcal D$ contains at most one point over $x$.} The stabilizer of $\mathcal D$ in $\Gamma$ is finite, preserves the orientation and acts faithfully on $\sigma$ by rotations. So it is commutative. Every non-trivial element has exactly one fixed point in $\mathcal D$, because its fixed points are isolated with index one and the Lefschetz number of a disc is one. Let $\tilde x,\tilde x'\in\mathcal D$ be points over $x$ with rotations $R,R'$, which belong to the stabilizer by Step~2. Since $R$ and $R'$ commute, $R'\tilde x$ is a fixed point of $R$. So $R'\tilde x=\tilde x$, and $\tilde x=\tilde x'$.

If $\mathcal D$ contains no point over $x$, then $\sigma$ is mapped to a closed geodesic that is contractible in $S\setminus x$ and has the length $\ell\le2\pi$, against~\ref{G0}. If $\mathcal D$ contains a point $\tilde x$ over $x_i$, then the quotient of $\mathcal D$ by the group generated by $R$ is a disc with one cone point, and its boundary is mapped to a closed geodesic of length $\ell/k_i\le\theta_i$ that is freely homotopic in $S\setminus x$ to a simple loop around $x_i$. This contradicts~\ref{G1}.
\end{proof}
\space
\section{Compactness for the metric}\label{sec:compact}

\subsection{Convex sets near a singular line}\label{sec:klein}
Near a singular line of angle $\vartheta$ we use the projective model: the coordinates are $(y,z)$ with $y\in\mathcal C_\vartheta$, the line is $\{y=0\}$, a chosen point of it is the origin, and in every sector of angle smaller than $\pi$ around the line geodesics are straight segments. At the origin the metric agrees with the flat metric up to terms of second order. We call this a Klein model. If the boundary of a convex set is given near the origin by $z=-w(y)$, then $w$ is convex on every segment of $\mathcal C_\vartheta$ that does not contain the apex, and if the surface is smooth, then
\begin{equation}\label{eq:ma}
\det D^2w=(\det B)\,\Psi(y,w,Dw)
\end{equation}
outside the apex, where $\Psi$ is a smooth positive function that is invariant under rotations and equal to $1$ at $(0,0,0)$. The boundary is orthogonal to the line at the origin with $B=s\id+\Ow(r^\alpha)$ if and only if $w=\frac s2r^2+\Ow(r^{2+\alpha})$.

Let $\vartheta<\pi$. We shall often use the following fact from the proof of~\cite[Lemma~3.6]{TomU}. If a convex set contains a point $q$ of the disc orthogonal to the line at $p$, at a small distance $t>0$ from $p$, then it contains the disc of radius $t'$ around $p$ in this orthogonal disc, where $\tanh t'=\tanh t\cos\frac\vartheta2$. Indeed, it contains the geodesic loop based at $q$ around the line and the disc bounded by this loop.

In this section and in the next one we consider the following situation. Let $(Y_j,o_j)$ be pointed hyperbolic cone-manifolds that converge to $(Y_\infty,o)$. By this we mean that for every $R$ and large $j$ there are embeddings of the ball of radius $R$ around $o$ in $Y_j$ that map $o$ to $o_j$ and the singular lines to singular lines, are bilipschitz with constants that tend to $1$, and for which the pull-backs of the metrics converge smoothly outside the singular lines and have the form~\eqref{eq:fermi} near them. Let $K_j\subset Y_j$ be closed convex sets whose boundary is smooth and strictly convex outside the singular lines and has the properties of a regular domain at these lines. We suppose that $o_j\in\partial K_j$, that the $K_j$ converge to a set $K_\infty$ in the Hausdorff topology on compact sets, and that
\begin{equation}\label{eq:detbounds}
\lambda\le\det B_j\le\Lambda
\end{equation}
on $\partial K_j$ with constants $0<\lambda\le\Lambda$. The constants in the following lemmas depend on these data and not on $j$. We also use a H\"older condition for the function $\det B_j$ on $\partial K_j$: there are constants $\Lambda_1$ and $\alpha$ with
\begin{equation}\label{eq:holderdet}
|\det B_j(p)-\det B_j(q)|\le\Lambda_1d(p,q)^\alpha,
\end{equation}
where $d$ is the path metric of $\partial K_j$ for $\I_j$, or the path metric for $\III_j$. If one of the angles of the singular lines is larger than $\pi$, as in the coverings used in Section~\ref{sec:third}, we suppose that near each singular line $K_j$ is invariant under a rotation by an angle $\vartheta<\pi$, and pass to the quotient near the line. So we assume that all angles are smaller than $\pi$ in the local arguments.

\begin{lemma}\label{lem:notflat}
No point $p\in K_\infty$ outside the singular lines has a neighbourhood in which $K_\infty$ is a disc in a totally geodesic surface with $p$ in its interior.
\end{lemma}
\begin{proof}
Otherwise $\partial K_j$ consists near $p$, in projective coordinates, of the graphs of a convex and a concave function over a disc, and both converge uniformly to an affine function. So their Monge--Amp\`ere measures converge weakly to zero. But by~\eqref{eq:ma} and~\eqref{eq:detbounds} they are at least $c\lambda$ times the Lebesgue measure.
\end{proof}

\begin{lemma}\label{lem:offlines}
Suppose that $K_\infty$ has interior points, that $o$ does not lie on a singular line, and that~\eqref{eq:holderdet} holds for $\I_j$ or for $\III_j$. Then $B_j$ is bounded near $o_j$. In projective coordinates $\partial K_j$ is near $o_j$ the graph of a function that is bounded in $C^{2,\delta}$ for some $\delta>0$.
\end{lemma}
\begin{proof}
Near $o$ the surfaces are graphs of convex functions $u_j$ over a fixed disc with a common Lipschitz constant that converge uniformly to a function $u$. The densities $\det D^2u_j$ lie between two positive constants. In dimension two a convex function with $\det D^2u\ge c>0$ in the sense of Alexandrov is strictly convex~\cite{Ale42}, see~\cite[Remark~2.4]{Moo15}. So $u$ is strictly convex, the sections of the $u_j$ of a small fixed height are contained in a compact part of the disc, and their moduli of strict convexity are controlled. The theorem of Caffarelli~\cite{Caf91}, in the form of~\cite[Thm.~2.14]{DF13}, gives a bound in $C^{1,\beta'}$ for some $\beta'>0$ near $o$. Moreover, $Du_j(B_t(p))$ contains the ball of radius $c(t)>0$ around $Du_j(p)$ for small $t$.

We show that the densities satisfy a H\"older condition with uniform constants. For the path metric of $\I_j$ this is clear from~\eqref{eq:ma} and~\eqref{eq:holderdet}. The dual surface, given by the normal vectors, is in projective coordinates the graph of the Legendre transform $u_j^*$ over the domain $Du_j$. The functions $u_j^*$ have a common Lipschitz constant, and the metric $\III_j$ is at most $C|d\xi|^2$ in the coordinate $\xi=Du_j$. If $p$ and $q$ are close to each other, the segment from $Du_j(p)$ to $Du_j(q)$ is contained in the domain of $u_j^*$ by the last statement of the previous paragraph. So the distance of $p$ and $q$ for $\III_j$ is at most $C|Du_j(p)-Du_j(q)|\le C'|p-q|^{\beta'}$, and~\eqref{eq:holderdet} for $\III_j$ gives a H\"older condition, too. Now Caffarelli's interior estimate in $C^{2,\delta}$~\cite{Caf90b}, see~\cite[Thm.~2.19]{DF13}, applies to the sections of $u_j$.
\end{proof}

\subsection{Points on a singular line}\label{sec:apex}
\begin{lemma}\label{lem:atlines}
Suppose that $K_\infty$ has interior points, that $o$ lies on a singular line $\tilde\Sigma$ and that the points $P_j\in\tilde\Sigma\cap\partial K_j$ converge to $o$. Suppose that~\eqref{eq:holderdet} holds for $\I_j$ or for $\III_j$, and let $s_j^2$ be the value of $\det B_j$ at $P_j$. For every $b\in(0,\alpha)$ and small $\delta>0$ there is $\rho>0$ such that on the part of $\partial K_j$ in $\{r\le\rho\}$ near $P_j$ the operators $B_j$ and $B_j^{-1}$ are bounded and $B_j-s_j\id$ is bounded in $C^{0,\delta}_b$, uniformly in $j$.
\end{lemma}
\begin{proof}
Let $\vartheta\in(0,\pi)$ be the angle at $\tilde\Sigma$. We use the Klein model with the origin $P_j$ and with $z$ increasing towards the exterior of $K_j$.

\emph{Graphs.} The set $K_\infty$ contains points of the line, for example $o$, and interior points. The convex hull of $o$ and of a small ball in $K_\infty$ contains small balls close to $o$ outside $\tilde\Sigma$. By the fact in Section~\ref{sec:klein}, applied to the points of such a ball, $K_\infty$ contains a neighbourhood of a point $m\in\tilde\Sigma$. Hence $K_\infty$ contains a disc orthogonal to $\tilde\Sigma$ at a point below $o$. It follows that near $P_j$ the surface $\partial K_j$ is the graph of $-w_j$ over a disc $\mathcal D_{\rho_1}$ of a radius $\rho_1$ that does not depend on $j$, with $0\le w_j\le C$. Here $w_j\ge0$, because $w_j(0)=0$ and $Dw_j(0)=0$ and $w_j$ is convex along rays; in particular it is non-decreasing along rays.

\emph{Slopes.} If $0\le w_j\le m_0$ on $\mathcal D_{2t}$, then $|Dw_j|\le Cm_0/t$ on $\mathcal D_t\setminus0$ with a constant that depends only on $\vartheta$. To see this, let $p\in\mathcal D_t\setminus0$. The derivative of $w_j$ at $p$ in the outward radial direction $e_r$ is non-negative. So the angle between the gradient and $e_r$ is at most $\pi/2$, and there is a direction $e'$ whose angle with $e_r$ is smaller than $\vartheta/2$ and whose angle with the gradient is at most $\pi/2-\vartheta/4$. One can go from $p$ in the direction $e'$ up to the distance $t$ without leaving a plane sector. By convexity $|Dw_j(p)|\,t\sin(\vartheta/4)\le m_0$.

\emph{Growth.} We omit the index $j$. For $0<\rho\le\rho_1/2$ let $m(\rho)$ be the maximum of $w$ on $\{|y|=\rho\}$, attained at a point $q$. Then $w\le m(\rho)$ on $\mathcal D_\rho$, and $m(\rho)>0$.

We first show $m(\rho)\ge c\rho^2$. We have $|Dw|\le Cm(\rho)/\rho$ on $\mathcal D_{\rho/2}\setminus0$. On a sector of this disc of angle $\vartheta/2$, which is a convex domain in the plane, $Dw$ is injective. Its image has at least the area $c\lambda\rho^2$ and at most the area $C(m(\rho)/\rho)^2$.

Secondly, $w\ge m(\rho)$ for $\rho/\cos(\vartheta/2)\le|y|\le\rho_1$. At $q$ the derivative of $w$ along the circle is zero and the radial derivative is positive. So $Dw(q)$ is a positive multiple of the radial unit vector $e_q$. In the sector around the ray through $q$ the point $y$ makes with $e_q$ an angle of at most $\vartheta/2$, and $\langle y,e_q\rangle\ge|y|\cos(\vartheta/2)\ge\rho$. The segment from $q$ to $y$ lies in this sector and in the domain of $w$. By convexity $w(y)\ge w(q)+\langle Dw(q),y-q\rangle\ge m(\rho)$.

Thirdly, $m(\rho)\le C\rho^2$ if $\rho$ is small. By the estimate of the slopes $m(\rho)\le C\rho$, so that $w$ is small on $U=\{w<m(\rho)\}$, which is contained in $\mathcal D_{C_0\rho}$ with $C_0=1/\cos(\vartheta/2)$ by the second step. Let $\Lambda'$ be an upper bound of $\det D^2w$ at points where $|Dw|\le1$ and $|y|$ and $w$ are small, let $\Lambda''>\Lambda'$ and
\[
v(y)=\tfrac12\sqrt{\Lambda''}\bigl(|y|^2-(C_0\rho)^2\bigr)+m(\rho).
\]
On $\partial U$ we have $v\le m(\rho)=w$. Suppose that $v-w$ has a positive maximum on $U$ at a point $y_0$. If $y_0\ne0$, then $Dw(y_0)=Dv(y_0)$ is small and $D^2v\le D^2w$ at $y_0$. So $\Lambda''\le\Lambda'$, a contradiction. At $0$ we have $w=\frac s2r^2+\Ow(r^{2+\alpha})$ with $s^2\le\Lambda'<\Lambda''$, and $v-w$ has a strict local minimum. Hence $v\le w$ and $0=w(0)\ge v(0)=m(\rho)-C\rho^2$.

The three steps give constants $c,C,\rho_2>0$ with
\begin{equation}\label{eq:quadratic}
cr^2\le w_j\le Cr^2\qquad(r\le\rho_2).
\end{equation}

\emph{Second derivatives.} For small $t$ let $w^t(y)=t^{-2}w_j(ty)$ on $\{\frac14\le|y|\le4\}$. By~\eqref{eq:quadratic} and the estimate of the slopes these functions are bounded with their first derivatives, and their densities lie between positive constants. So the argument in the proof of Lemma~\ref{lem:offlines} applies on sectors. The H\"older condition is not worse after rescaling: the path metric of $\I_j$ is multiplied by $t$, and for $\III_j$ we have $|Dw_j(ty)-Dw_j(ty')|=t|Dw^t(y)-Dw^t(y')|$. We obtain
\begin{equation}\label{eq:hessianbounds}
C^{-1}\le D^2w_j\le C\qquad(0<r\le\rho_3),
\end{equation}
and $D^2w_j$ is bounded in $C^{0,\delta}_0$ for some $\delta>0$. In particular the distance from $P_j$ is comparable to $r$ for both path metrics, and by~\eqref{eq:holderdet}
\begin{equation}\label{eq:densityapex}
\|\det D^2w_j-s_j^2\|_{C^{0,\delta}_b}\le C
\end{equation}
for $b<\alpha$ and small $\delta$, because $\Psi=1+O(r^2)$ along the graph.

\emph{A Liouville property.} Let $W$ be a function on $\mathcal C_\vartheta\setminus0$ of class $C^{2,\delta}$ that is convex on segments, with $\det D^2W=s^2$ for a constant $s>0$, $cr^2\le W\le Cr^2$, $|DW|\le Cr$ and $C^{-1}\le D^2W\le C$. We claim that $W=\frac s2r^2$. In a parallel frame let
\[
\eta=sy+DW,\qquad\eta'=sy-DW .
\]
By the theorem of Cayley and Hamilton
\[
(s\id+D^2W)^2=(\tr D^2W+2s)D^2W,\qquad(s\id-D^2W)^2=(\tr D^2W-2s)D^2W,
\]
and $\det(s\id-D^2W)=s(2s-\tr D^2W)\le0$. So $\eta$ is conformal and $\eta'$ is anticonformal with respect to the metric $D^2W(\cdot,\cdot)$. Since $W$ is non-decreasing along rays, $\langle y,DW\rangle\ge0$. Therefore $|\eta|\ge s|y|$ and $|\eta'|\le|\eta|$, and the angle between $y$ and $\eta$ is smaller than $\pi/2$. So $\eta\colon\mathcal C_\vartheta\setminus0\to\mathcal C_\vartheta\setminus0$ is a proper local diffeomorphism of degree one, hence a diffeomorphism, and the complex conjugate of $\eta'$ is a holomorphic function $G$ of $\eta$ with $G(e^{i\vartheta}\eta)=e^{-i\vartheta}G(\eta)$. Its Laurent series contains only the powers $\eta^{-1+2\pi m/\vartheta}$ with $m\in\Z$. Since $|G(\eta)|\le|\eta|$ for all $\eta$, only the exponent $1$ can occur, and it does not occur because $0<\vartheta<\pi$. So $G=0$ and $DW=sy$, which proves the claim.

\emph{Smallness.} For every $\eps>0$ there is $\rho_\eps>0$, independent of $j$, such that the norm of $D^2w_j-s_j\id$ in $C^{0,\delta}_0$ on $\{r\le\rho_\eps\}$ is at most $\eps$, for a slightly smaller $\delta$. Otherwise there are $t_j\to0$, after passing to a subsequence, for which this fails on the annuli $\{t_j/2\le r\le2t_j\}$. The functions $t_j^{-2}w_j(t_jy)$ converge in $C^2$ on compact subsets of $\mathcal C_\vartheta\setminus0$ to a function $W$ for a subsequence, and $s_j\to s$. By~\eqref{eq:densityapex} and the bounds above $W$ satisfies the assumptions of the Liouville property. So $D^2W=s\id$, a contradiction.

\emph{Decay.} Let $\varphi=w_j-\frac{s_j}2r^2$. Then
\begin{equation}\label{eq:linearized}
\sum a^{ik}\partial_i\partial_k\varphi=F,\qquad a=\tfrac12(\operatorname{cof}D^2w_j+s_j\id),\qquad F=\det D^2w_j-s_j^2 .
\end{equation}
Since $\partial K_j$ is regular, $\varphi\in C^{2,\delta}_{2+b}$ for each $j$, with a norm that is finite but not yet controlled. Let $\chi$ be a cut-off function that is $1$ for $r\le\rho_\eps/2$ and $0$ for $r\ge\rho_\eps$. By~\eqref{eq:weightedlap} with $a=2+b\in(2,2\pi/\vartheta)$, by~\eqref{eq:densityapex} and by the previous step
\begin{align*}
\|\chi\varphi\|_{C^{2,\delta}_{2+b}}&\le C\|s_j\Delta(\chi\varphi)\|_{C^{0,\delta}_b}\\
&\le C_\eps+C\|a-s_j\id\|_{C^{0,\delta}_0}\|\chi\varphi\|_{C^{2,\delta}_{2+b}}\le C_\eps+C\eps\|\chi\varphi\|_{C^{2,\delta}_{2+b}} ,
\end{align*}
where $C$ does not depend on $\eps$ and $j$, and the terms with derivatives of $\chi$ are contained in $C_\eps$, since they are supported in $\{\rho_\eps/2\le r\le\rho_\eps\}$. We fix $\eps$ with $C\eps<\frac12$. Then the norm of $\chi\varphi$ is bounded uniformly in $j$. The shape operator is given by $D^2w_j$ up to terms of order $r^2$, and the lemma follows.
\end{proof}

\subsection{Isometries}\label{sec:isometries}
The bounds in the previous lemmas concern the surfaces in space. To transport them to $S$ we need bounds for isometries that are uniform.

\begin{lemma}\label{lem:isometries}
Let $\mathsf g$ be a smooth metric on the disc $B_1\subset\R^2$ with $C^{-1}\le\mathsf g\le C$ and $\|\mathsf g\|_{C^{l,\delta}}\le C$, where $l\ge0$ and $0<\delta<1$. Let $h$ be a smooth metric on a disc $V$ with isothermal coordinates $(a,b)\colon V\to\R^2$ that are bounded, with their inverse, together with all derivatives. If $\Phi\colon(B_1,\mathsf g)\to(V,h)$ is a smooth isometry onto its image, then $\Phi$ is bounded in $C^{l+1,\delta}(B_{1/2})$, and so is $\Phi^{-1}$ on $\Phi(B_{1/2})$, by constants that depend only on $C$, $l$, $\delta$ and on the bounds for the isothermal coordinates.
\end{lemma}
\begin{proof}
The functions $a$ and $b$ are harmonic for $h$. So $u=a\circ\Phi$ is harmonic for $\mathsf g$, that is, a bounded solution of the elliptic equation
\[
\partial_i\bigl(\sqrt{\det\mathsf g}\,\mathsf g^{ik}\partial_ku\bigr)=0
\]
with coefficients that are bounded in $C^{l,\delta}$. For $l=0$ the interior estimates for the first derivatives of solutions of equations in divergence form~\cite[Thm.~8.32]{GT01} bound $u$ in $C^{1,\delta}$. For $l\ge1$ one uses the Schauder estimates~\cite[Ch.~6]{GT01}. The same holds for $b\circ\Phi$. Since $\Phi$ is an isometry and both metrics are comparable to the Euclidean ones, the derivatives of $\Phi$ and $\Phi^{-1}$ are bounded, and the statement on $\Phi^{-1}$ follows.
\end{proof}

\subsection{Compactness}\label{sec:compactmetric}
\begin{theorem}\label{thm:compactmetric}
Let $h_t=(h_{-,t},h_{+,t})$, $t\in Q$, be a pair of smooth families in $\Met$ with curvature larger than $-1$, also at the cone points, and let $(t_j,g_j,N_j)$ be a sequence in $\Zs$ with $t_j\to t_\infty\in Q$. Then a subsequence converges in $\Zs$.
\end{theorem}
\begin{proof}
For $t$ in a compact neighbourhood of $t_\infty$ the function $1+K$ lies between positive constants $\lambda$ and $\Lambda$, the diameters of the metrics are at most a constant $C_1$, and the metrics satisfy uniform estimates near $x$. We write $h_j$ for $h_{t_j}$.

\emph{Step 1. The metrics $g_j$.} By~\ref{U5} $C(g_j)\subset N_j$. By~\ref{U2} the nearest point retraction $\partial N_j\to\partial C(g_j)$ does not increase lengths and preserves the homotopy classes of curves in the regular parts. So $L_a(m_\pm(g_j))$ is bounded for every essential simple closed curve $a$ in $S\setminus x$. By~\ref{U3} and~\ref{U7} a subsequence of $(g_j)$ converges to some $g_\infty\in\QF$.

\emph{Step 2. The domains stay in a compact set.} Let $d_j$ be the maximal distance of a point of $\partial_+N_j$ from $C(g_j)$, and suppose that $d_j\to\infty$. All points of $\partial_+N_j$ have at least the distance $t=d_j-C_1$ from $C(g_j)$. Since the rays that are orthogonal to $C(g_j)$ diverge, the retraction to $C(g_j)$ shortens curves at this distance at least by the factor $\cosh t$. So $\cosh(t)L_a(m_+(g_j))$ is bounded for every essential simple closed curve $a$; such curves exist since $D\ge2$. But $L_a(m_+(g_j))$ converges to $L_a(m_+(g_\infty))>0$ by~\ref{U5}, a contradiction. The same holds for $\partial_-N_j$. We represent the metrics $g_j$ by $\mathbf m_{g_j}$ on a fixed compact set. For a subsequence $N_j$ converges to a compact convex set $N_\infty$, which contains $C(g_\infty)$ by~\ref{U5}.

\emph{Step 3. Bounds for $B_j$.} The set $C(g_\infty)$ contains a disc in a totally geodesic surface. So $N_\infty$ has interior points by Lemma~\ref{lem:notflat}: otherwise it would be such a disc near a point outside $\Sigma$. The functions $\det B_j=1+K_{h_j}$ satisfy~\eqref{eq:holderdet} for $\I_j$. By the fact in Section~\ref{sec:klein} the set $N_\infty\cap\Sigma_i$ is a segment whose points between the ends are interior points of $N_\infty$, as in the first step of the proof of Lemma~\ref{lem:atlines}. So every point of $\Sigma\cap\partial N_\infty$ is a limit of points of $\Sigma\cap\partial N_j$. By Lemmas~\ref{lem:offlines} and~\ref{lem:atlines} and since $\partial N_\infty$ is compact, $B_j$ and $B_j^{-1}$ are bounded, and near $\Sigma$ the tensors $B_j-s_{i,j}\id$ are bounded in $C^{0,\delta}_b$ for every $b<\alpha$.

\emph{Step 4. Higher derivatives.} We consider the surface near a point outside $\Sigma$ as the graph of a function $w_j$ of $y$ in projective coordinates, and denote by $\Phi_j$ the inverse of the isometry $(S,h_j)\to\partial N_j$ in the coordinate $y$. On discs of a small fixed radius the image of $\Phi_j$ lies in the domain of isothermal coordinates of $h_j$ that are bounded with all derivatives. We show by induction that $w_j$ is bounded in $C^{l+1,\delta}$ and $\Phi_j$ in $C^{l,\delta}$ for all $l\ge1$, on discs that are slightly smaller in each step. For $l=1$ this follows from Lemma~\ref{lem:offlines} and Lemma~\ref{lem:isometries}. Suppose that it is true for some $l$. By~\eqref{eq:ma} the density
\[
\det D^2w_j=\bigl((1+K_{h_j})\circ\Phi_j\bigr)\Psi(y,w_j,Dw_j)
\]
is bounded in $C^{l,\delta}$. The first derivatives of $w_j$ satisfy the linear equation that is obtained by differentiating this equation; its coefficients are bounded in $C^{l-1,\delta}$, and it is uniformly elliptic. So $w_j$ is bounded in $C^{l+2,\delta}$ by the Schauder estimates. Then the metric $\I_j$ in the coordinate $y$ is bounded in $C^{l,\delta}$, and $\Phi_j$ is bounded in $C^{l+1,\delta}$ by Lemma~\ref{lem:isometries}. This completes the induction. So $B_j$, regarded as a tensor on $S$, is bounded with all derivatives on compact subsets of $S\setminus x$.

Near $x_i$ we argue in the same way on annuli. For small $t$ we consider $w^t(y)=t^{-2}w_j(ty)$ on $\{\frac12<|y|<2\}$ and multiply the metrics by $t^{-2}$. By~\eqref{eq:hessianbounds} the distance from $x_i$ in $(S,h_j)$ is comparable to $|y|$. The metrics $t^{-2}\I_j$ are bounded in $C^{1,\delta}$ in the coordinate $y/t$, and in the coordinates of~\eqref{eq:met}, divided by $t$, the metrics $t^{-2}h_j$ are bounded with all derivatives and comparable to the flat metric of the cone. So there are isothermal coordinates with uniform bounds on discs of a fixed size, and the induction gives bounds for all derivatives of $w^t$ and $\Phi_j$ that do not depend on $t$ and $j$. Here we use that $K_{h_j}-\kappa_i=\Ow(r^\alpha)$ uniformly. The function $\varphi_j=w_j-\frac{s_{i,j}}2r^2$ satisfies~\eqref{eq:linearized}, where $F=\Ow(r^\alpha)$ uniformly, and it is bounded in $C^{2,\delta}_{2+b}$ by the proof of Lemma~\ref{lem:atlines}. By the Schauder estimates on the annuli $\varphi_j=\Ow(r^{2+b})$ uniformly, and $B_j-s_{i,j}\id=\Ow(r^b)$ uniformly, also as a tensor on $S$.

\emph{Step 5. The limit.} We choose $b\in(\beta,\alpha)$. The inclusion of $C^{2,\delta}_b$ in $C^{1,\delta}_\beta$ on a disc is compact. So for a subsequence the $B_j$ converge in the topology of $\mathcal G_\pm$ to solutions $B_\infty$ of~\eqref{eq:gc} for $h_{t_\infty}$, with $B_\infty>0$, and Lemma~\ref{lem:weights} applies to them. The surfaces converge smoothly outside $\Sigma$ and as graphs near $\Sigma$. Near each point of $\partial N_\infty$ the surface $\partial N_j$ is a single graph, by the proofs of Lemmas~\ref{lem:offlines} and~\ref{lem:atlines}. So the limits of $\partial_-N_j$ and $\partial_+N_j$ are disjoint, and $N_\infty$ is homeomorphic to $N_j$ for large $j$. Hence $N_\infty$ is a strictly convex regular domain. The isometries $(S,h_{\pm,j})\to\partial_\pm N_j$ converge uniformly to isometries from $(S,h_{\pm,t_\infty})$ to the components of $\partial N_\infty$, smoothly outside $x$. Near $x_i$ they map a small disc into the graph over a small disc around $\Sigma_i$. So they are homotopic to their limits in $M_r$ outside small discs around $x$, and the limits are compatible with the markings. Hence $(t_\infty,g_\infty,N_\infty)\in\Zs$ is the limit of the subsequence.
\end{proof}
\space
\section{Compactness for the third fundamental form}\label{sec:third}

In this section $\Zs$ is the space of solutions for the third fundamental form.

\begin{theorem}\label{thm:compactthree}
Let $h^*_t=(h^*_{-,t},h^*_{+,t})$, $t\in Q$, be a pair of smooth families in $\Met$ with curvature smaller than $1$, also at the cone points. Let $(t_j,g_j,N_j)$ be a sequence in $\Zs$ with $t_j\to t_\infty\in Q$, and suppose that both metrics $h^*_{\pm,t_\infty}$ satisfy~\ref{G0} and~\ref{G1}. Then a subsequence converges in $\Zs$.
\end{theorem}

Let $h^*_j=h^*_{t_j}$, let $B_j$ be the shape operators on $S$ and $C_j=B_j^{-1}$. We have $\det B_j=(1-K_{h^*_j})^{-1}$, and there are constants with $0<\lambda\le\det B_j\le\Lambda$. The main step in the proof is the following proposition.

\begin{proposition}\label{prop:cbound}
The tensors $C_j$ are bounded on $(S,h^*_{\pm,j})$, uniformly in $j$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:compactthree}]
We have $\I_j=\III_j(C_j\cdot,C_j\cdot)\le C\,\III_j$ by Proposition~\ref{prop:cbound}. So the diameters of the metrics $\I_j$ are bounded, and so are the lengths of the shortest curves for $\I_j$ in the classes of essential simple closed curves in $S\setminus x$. The first two steps of the proof of Theorem~\ref{thm:compactmetric} use only these bounds. In the third step the function $\det B_j=(1-K_{h^*_j})^{-1}$ satisfies~\eqref{eq:holderdet} for $\III_j$, and Lemmas~\ref{lem:offlines} and~\ref{lem:atlines} apply.

In the fourth step let $\Phi_j$ be the inverse of the isometry from $(S,h^*_j)$ to $\partial N_j$ with the metric $\III_j$, in the coordinate $y$. The metric $\III_j=\I_j(B_j\cdot,B_j\cdot)$ contains the second derivatives of $w_j$. If $w_j$ is bounded in $C^{l+1,\delta}$ for some $l\ge1$, then $\III_j$ is bounded in $C^{l-1,\delta}$, and it is comparable to the Euclidean metric since $B_j$ and $B_j^{-1}$ are bounded. By Lemma~\ref{lem:isometries} $\Phi_j$ is bounded in $C^{l,\delta}$; for $l=1$ this is the case of H\"older continuous coefficients. So the density
\[
\det D^2w_j=\bigl((1-K_{h^*_j})^{-1}\circ\Phi_j\bigr)\Psi(y,w_j,Dw_j)
\]
is bounded in $C^{l,\delta}$ and $w_j$ in $C^{l+2,\delta}$, as before, and the induction can be continued. Near $x_i$ the same holds on rescaled annuli, because $D^2w_j$ is bounded in $C^{0,\delta}_0$. The rest of the proof is unchanged, with $C_j$ in place of $B_j$.
\end{proof}

\subsection{Limits seen from a point}\label{sec:pointed}
We begin the proof of Proposition~\ref{prop:cbound}. Suppose that it is false. After passing to a subsequence there are points $q_j\in S$ on one of the two sides with $|C_j(q_j)|\to\infty$. Since $\tr C_j=\tr B_j/\det B_j$, this means that the mean curvature of $\partial N_j$ at the point that corresponds to $q_j$ tends to infinity.

Let $X_j$ be the $\mathrm{CAT}(-1)$ space in~\ref{U4} for the metric $g_j$, and let $\Gamma$ be the group of the covering $X_j\to M$. The line $\Sigma_i$ has infinitely many lifts to $X_j$, with the angle $k_i\theta_i\ge2\pi$. In this section a \emph{singular line} is a lift of one of the lines $\Sigma_i$, also if $k_i\theta_i=2\pi$ and the metric is smooth there. For every singular line $\tilde\Sigma$ over $\Sigma_i$ the group $\Gamma$ contains the rotation $R$ by the angle $\theta_i$ about $\tilde\Sigma$, which has order $k_i\ge3$ and fixes the points of $\tilde\Sigma$. Let $\tilde N_j$ be the preimage of $N_j$ in $X_j$. It is closed and convex and not bounded. Its boundary has two components, and each of them is homeomorphic to the plane $\Sc$, the universal covering of $\bar S$. On $\Sc$ we have the lifts of $h^*_{\pm,j}$, for which the points over $x_i$ have the cone angle $k_i\theta_i$. Let $o_j\in\partial\tilde N_j$ be a point over the point of $\partial N_j$ that corresponds to $q_j$.

By~\ref{U6} different singular lines of $X_j$ have at least the distance $2\eps_1$, and $\eps_1$ does not depend on $j$. A ball in $X_j$ that does not meet the singular lines is isometric to a ball in $\HH^3$, because $X_j$ is a $\mathrm{CAT}(-1)$ space. So every point of $X_j$ is contained in a ball of a fixed radius that is isometric to a ball in $\HH^3$ or to a ball around a point of the line in~\eqref{eq:fermi}, together with a neighbourhood of a definite size. The number of balls of this kind that are needed to cover the ball of radius $R$ around $o_j$ is bounded for every $R$. It follows that a subsequence of $(X_j,o_j)$ converges, in the sense of Section~\ref{sec:klein}, to a hyperbolic cone-manifold $(X_\infty,o)$ that is a $\mathrm{CAT}(-1)$ space. The singular lines of $X_\infty$ are the limits of those of $X_j$. The rotations about them converge, too. After passing to a subsequence the sets $\tilde N_j$ converge to a closed convex set $\tilde N_\infty$ that contains $o$ and is invariant under the rotations about the singular lines of $X_\infty$. As $\tilde N_j$ is connected and not bounded, $\tilde N_\infty$ is not bounded.

\begin{lemma}\label{lem:alternatives}
Either $\tilde N_\infty$ has interior points, or $\tilde N_\infty$ is a complete geodesic line $l$. In the second case either $X_\infty=\HH^3$ and there are no singular lines, or $l$ is the only singular line of $X_\infty$.
\end{lemma}
\begin{proof}
Suppose that $\tilde N_\infty$ has no interior points. If it contains a non-degenerate geodesic triangle in a ball that does not meet the singular lines, then it contains a two-dimensional disc as in Lemma~\ref{lem:notflat}, a contradiction. So it does not contain such a triangle.

Let $\tilde\Sigma$ be a singular line of $X_\infty$ with the rotation $R$ of order $k\ge3$. The set of fixed points of $R$ is convex, and near $\tilde\Sigma$ it is equal to $\tilde\Sigma$. So it is $\tilde\Sigma$. Suppose that $\tilde N_\infty$ contains a point $p\notin\tilde\Sigma$. Then it contains the finite orbit of $p$ under $R$. The centre $c$ of the smallest ball that contains this orbit belongs to the closed convex set $\tilde N_\infty$ and is fixed by $R$, and hence $c\in\tilde\Sigma$. A geodesic that starts at $c$ with a segment of $\tilde\Sigma$ stays in $\tilde\Sigma$, because at a point where it leaves $\tilde\Sigma$ its two directions would make an angle smaller than $\pi$. As $p\notin\tilde\Sigma$, the points of the geodesic from $c$ to $p$ that are close to $c$ and different from $c$ lie in $\tilde N_\infty\setminus\tilde\Sigma$. We replace $p$ by such a point, so that $p$, $Rp$ and $R^2p$ lie in a small ball around $c$ that is isometric to a ball in the model~\eqref{eq:fermi}. The geodesic triangles with the vertices $c,p,Rp$ and $c,Rp,R^2p$ have an angle of at most $\theta_i<\pi$ at $c$, where $\tilde\Sigma$ is a lift of $\Sigma_i$. So their sides opposite to $c$ do not meet $\tilde\Sigma$, and their angles at $Rp$ are equal to a number $\eta\in(0,\pi/2)$. The geodesics from $Rp$ to $p$ and to $R^2p$ are exchanged by the reflection in the half-plane that is bounded by $\tilde\Sigma$ and contains $Rp$, and they are not contained in it. So the angle between them is in $(0,2\eta]$, and there is a non-degenerate triangle near $Rp$, a contradiction. Hence $\tilde N_\infty\subset\tilde\Sigma$ for every singular line $\tilde\Sigma$. Since different singular lines are disjoint, there is at most one. If there is none, then $X_\infty=\HH^3$, and $\tilde N_\infty$ is contained in a geodesic, because it does not contain a non-degenerate triangle.

So $\tilde N_\infty$ is a closed, connected and unbounded subset of a geodesic line, and we have to exclude that it is a ray. Suppose that it is a ray with the endpoint $e$. The area of the boundary of a convex set does not exceed that of a convex set that contains it. So the area of $\partial\tilde N_j$ in the unit ball around $e$ tends to zero.

If $X_\infty=\HH^3$, we use projective coordinates in $\R^3$ in which $e$ is the origin and the ray is a straight segment. Let $\mathcal B$ be a small closed Euclidean ball around $e$, and let $w$ be a unit vector whose angle with the direction opposite to the ray is at most $\pi/4$. On the part of the ray in $\mathcal B$ the linear function $\langle w,\cdot\rangle$ has its maximum only at $e$, and outside a neighbourhood of $e$ it is smaller than the value at $e$ by an amount that does not depend on $w$. So for large $j$ and all these $w$ the maximum of $\langle w,\cdot\rangle$ over $\tilde N_j\cap\mathcal B$ is attained at a point of $\partial\tilde N_j$ in the interior of $\mathcal B$, and the tangent plane at this point is orthogonal to $w$. Hence all vectors $w$ of this kind occur as normal directions of $\partial\tilde N_j$ in $\mathcal B$, and the set of the corresponding slopes, for graphs over the plane orthogonal to the ray, contains a fixed open set. These slopes are at most $1$. In particular its measure is bounded from below. By~\eqref{eq:ma} this measure is at most $C\Lambda$ times the area of $\partial\tilde N_j$ in the unit ball, a contradiction.

If the ray is contained in a singular line $\tilde\Sigma$ over $\Sigma_i$, let $P_j$ be the point of $\tilde\Sigma\cap\partial\tilde N_j$ close to $e$. We pass to the quotient by the group generated by $R$ near $\tilde\Sigma$ and use the Klein model with the origin $P_j$ and $y\in\mathcal C_{\theta_i}$. Let $\delta_1>0$ be a small number that does not depend on $j$, let $\mathcal Q$ be the part of $\tilde N_j$ with $z>-\delta_1$, and let $U$ be its projection to $\mathcal C_{\theta_i}$, which is contained in a disc of a radius $\varrho_j\to0$. The upper boundary of $\mathcal Q$ over $U$ is the graph of $-w$ with $0\le w\le \delta_1$ and $w(0)=0$. As $\partial\tilde N_j$ is smooth and strictly convex outside $\tilde\Sigma$, at a point of $\partial U$ either $w=\delta_1$, or the tangent plane is vertical and $w$ decreases with infinite slope when one enters $U$. With $\Lambda'<\Lambda''$ as in the proof of Lemma~\ref{lem:atlines} let
\[
v(y)=\tfrac12\sqrt{\Lambda''}(|y|^2-\varrho_j^2)+\delta_1\le \delta_1 .
\]
Suppose that the maximum of $v-w$ over the closure of $U$ is positive. It is not attained at points with $w=\delta_1$, and it is not attained at the other points of $\partial U$, because $v-w$ increases there when one enters $U$. At a point $y_0\ne0$ of $U$ where it is attained we have $Dw=Dv$, which is small, so that the density of $w$ is at most $\Lambda'$ at this point, and $D^2v\le D^2w$. This gives $\Lambda''\le\Lambda'$, a contradiction. The point $0$ is excluded as in the proof of Lemma~\ref{lem:atlines}. So $0=w(0)\ge v(0)=\delta_1-C\varrho_j^2$, which is false for large $j$.
\end{proof}

\begin{lemma}\label{lem:thin}
For the points $o_j$ chosen above, $\tilde N_\infty$ is a complete line. If $x'\in\Sc$ is a point over a point $x_i$, then there is a disc around $x'$ whose radius for $\I_j$ does not depend on $j$ and on $x'$ and in which $B_j$ and $B_j^{-1}$ are bounded, uniformly in $j$ and $x'$.
\end{lemma}
\begin{proof}
The functions $\det B_j=(1-K_{h^*_j})^{-1}$ satisfy~\eqref{eq:holderdet} for the metrics $\III_j$. Suppose that $\tilde N_\infty$ has interior points. If $o$ does not lie on a singular line, then $B_j$ is bounded near $o_j$ by Lemma~\ref{lem:offlines}. If $o$ lies on a singular line $\tilde\Sigma$, then $\tilde N_\infty\cap\tilde\Sigma$ is a segment, a ray or a line whose points in the interior are interior points of $\tilde N_\infty$, as in the proof of Lemma~\ref{lem:atlines}. So $o$ is an end of it, it is the limit of points $P_j\in\tilde\Sigma\cap\partial\tilde N_j$, and $B_j$ is bounded near $o_j$ by Lemma~\ref{lem:atlines}. In both cases the mean curvature at $o_j$ is bounded, which contradicts the choice of $q_j$. By Lemma~\ref{lem:alternatives} $\tilde N_\infty$ is a complete line.

For the second statement we replace $o_j$ by the point $P_j\in\partial\tilde N_j$ on a singular line $\tilde\Sigma$ that corresponds to $x'$. The construction of the limit does not use the choice of $q_j$. The set $\tilde N_\infty$ is not a complete line. Indeed, there is a singular line through $o$, so that it would be this line, but $P_j$ is an end of $\tilde\Sigma\cap\tilde N_j$, and near $P_j$ the set $\tilde N_j$ lies on one side of the disc orthogonal to $\tilde\Sigma$ at $P_j$. So $\tilde N_\infty$ has interior points, and the statement follows from Lemma~\ref{lem:atlines}. Since every sequence of points $x'$ can be treated in this way, the bounds are uniform.
\end{proof}

\subsection{Thin tubes}\label{sec:tube}
We know that $\tilde N_\infty=l$ is a complete line through $o$. We call it case~I if $X_\infty=\HH^3$ has no singular lines, and case~II if $l$ is a singular line over $\Sigma_i$. Let $\varpi=2\pi$ in case~I and $\varpi=k_i\theta_i$ in case~II, and let $R$ be the rotation about $l$ in case~II.

We fix $\tau_0\in(0,1)$ and use projective coordinates $(\tau,y)$ near the segment $|\tau|\le\tau_0$ of the axis, where a point of $\HH^3$ is represented by the vector $\mathbf F=(1,\tau,y)\in\R^{3,1}$, $\tau\in(-1,1)$, $y\in\R^2$, in case~II with $y$ in the cone of angle $\varpi$. In case~II we choose the embeddings such that the axis is the singular line of $X_j$, and in case~I we use lines close to $l$ that lie in the interior of $\tilde N_j$ for $|\tau|\le\tau_0$. For large $j$ and $|\tau|\le\tau_0$ the slices $K_\tau=\tilde N_j\cap\{\tau=\mathrm{const}\}$ are convex discs with smooth boundary that contain the axis in their interior, and they converge to the axis uniformly. Let $\mathsf H_j(\phi,\tau)$ be the support function of $K_\tau$, where $\phi\in\R/\varpi\Z$ is the direction of the exterior normal vector in the slice. Then $(\phi,\tau)$ are coordinates on the part $\mathcal A_j$ of $\partial\tilde N_j$ over $|\tau|\le\tau_0$. We omit the index $j$ and write $e_\phi$, $e'_\phi=e_{\phi+\pi/2}$ for the unit vectors, and indices for partial derivatives. The point with the coordinates $(\phi,\tau)$ is
\[
f=\nu\mathbf F,\qquad\mathbf F=(1,\tau,y),\qquad y=\mathsf He_\phi+\mathsf H_\phi e'_\phi,\qquad\nu=(1-\tau^2-|y|^2)^{-1/2},
\]
and the exterior normal vector is
\[
\nn=\mu\mathbf N,\qquad\mathbf N=(\mathsf H-\tau\mathsf H_\tau,\,-\mathsf H_\tau,\,e_\phi),\qquad\mu=\langle\mathbf N,\mathbf N\rangle^{-1/2},
\]
since the support plane in the slice at $\tau'$ is given by $\langle y,e_\phi\rangle=\mathsf H+\mathsf H_\tau(\tau'-\tau)$.

\begin{lemma}\label{lem:tube}
We have
\begin{equation}\label{eq:secondform}
\II=\mu\nu\bigl((\mathsf H+\mathsf H_{\phi\phi})d\phi^2-\mathsf H_{\tau\tau}d\tau^2\bigr),\qquad
\det B=(1-\tau^2)^2(1+o(1))\frac{-\mathsf H_{\tau\tau}}{\mathsf H+\mathsf H_{\phi\phi}}
\end{equation}
with $o(1)\to0$ for $j\to\infty$, uniformly on $\mathcal A_j$. For $j\to\infty$ the functions $\mathsf H$, $\mathsf H_\phi$ and $\mathsf H_\tau$ converge uniformly to $0$, and $\int_{|\tau|\le\tau_0}|D^2\mathsf H|^2d\phi\,d\tau\to0$.
\end{lemma}
\begin{proof}
We have $\langle\mathbf N,\mathbf F\rangle=0$ and $\langle\mathbf N,d\mathbf F\rangle=0$, so that $\langle d\mathbf N,\mathbf F\rangle=0$ and $\II=\langle d\nn,df\rangle=\mu\nu\langle d\mathbf N,d\mathbf F\rangle$. From
\begin{align*}
y_\phi&=(\mathsf H+\mathsf H_{\phi\phi})e'_\phi,&y_\tau&=\mathsf H_\tau e_\phi+\mathsf H_{\phi\tau}e'_\phi,\\
\mathbf N_\phi&=(\mathsf H_\phi-\tau\mathsf H_{\phi\tau},-\mathsf H_{\phi\tau},e'_\phi),&\mathbf N_\tau&=-\mathsf H_{\tau\tau}(\tau,1,0)
\end{align*}
we obtain the formula for $\II$; the two contributions of $\mathsf H_{\phi\tau}$ to the coefficient of $d\phi\,d\tau$ cancel. Since $\II$ is positive, $\mathsf H+\mathsf H_{\phi\phi}>0$, and $\mathsf H$ is concave in $\tau$. The slices converge to the axis, also for a slightly larger $\tau_0$. So $\mathsf H$ and $|\mathsf H_\phi|\le|y|$ converge uniformly to $0$, and $\mathsf H_\tau$ converges uniformly to $0$ by concavity.

For the first fundamental form we have
\begin{align*}
f_\phi&=\nu(\mathsf H+\mathsf H_{\phi\phi})(e'_\phi+\nu^2\mathsf H_\phi\mathbf F),\\
f_\tau&=\nu(e_1+\mathsf H_\tau e_\phi+\mathsf H_{\phi\tau}e'_\phi)+\nu^3(\tau+\mathsf H\mathsf H_\tau+\mathsf H_\phi\mathsf H_{\phi\tau})\mathbf F
\end{align*}
with $e_1=(0,1,0)$. The vector
\[
f_\tau-\frac{\mathsf H_{\phi\tau}}{\mathsf H+\mathsf H_{\phi\phi}}f_\phi=\nu(e_1+\mathsf H_\tau e_\phi)+\nu^3(\tau+\mathsf H\mathsf H_\tau)\mathbf F
\]
does not contain $\mathsf H_{\phi\tau}$. The determinant of $\I$ is the Gram determinant of this vector and of $f_\phi$, and with $\nu^{-2}=1-\tau^2+o(1)$ it is equal to
\[
\nu^2(\mathsf H+\mathsf H_{\phi\phi})^2(1-\tau^2)^{-2}(1+o(1)),
\]
where $o(1)$ depends only on $\mathsf H$, $\mathsf H_\phi$ and $\mathsf H_\tau$ and tends to zero with them. Since $\mu\to1$, the formula for $\det B$ follows.

By~\eqref{eq:secondform} and since $\lambda\le\det B\le\Lambda$, the function $\mathsf H$ satisfies
\[
\mathsf H_{\tau\tau}+\mathsf q(\mathsf H_{\phi\phi}+\mathsf H)=0
\]
with a function $\mathsf q$ that lies between two positive constants. Let $\chi(\tau)$ be a cut-off function that is $1$ for $|\tau|\le\tau_0$, with support in a slightly larger interval. We multiply the equation by $\chi^2\mathsf H_{\phi\phi}$ and integrate. Since
\[
\int\chi^2\mathsf H_{\tau\tau}\mathsf H_{\phi\phi}=\int\chi^2\mathsf H_{\phi\tau}^2+2\int\chi\chi'\mathsf H_\phi\mathsf H_{\phi\tau},
\]
we get $\int\chi^2(\mathsf H_{\phi\tau}^2+\mathsf q\mathsf H_{\phi\phi}^2)\le C\int(\mathsf H_\phi^2+\mathsf H^2)$, where the integral on the right is over the support of $\chi$. It tends to zero, and by the equation the same holds for the integral of $\mathsf H_{\tau\tau}^2$.
\end{proof}

By Lemma~\ref{lem:tube} there are $\tau_j\in[-\tau_0,\tau_0]$ with $\int|D^2\mathsf H_j(\phi,\tau_j)|^2d\phi\to0$. Let $c_j(\phi)$, $\phi\in\R/\varpi\Z$, be the point of $\partial\tilde N_j$ with the coordinates $(\phi,\tau_j)$. The curve $c_j$ is simple and closed, and it is contained in one component of $\partial\tilde N_j$, which we identify with $\Sc$. On $\Sc$ we use the metric $\III_j$, which is the lift of $h^*_j$ for the corresponding side.

\begin{lemma}\label{lem:closed}
After composition with elements of $\Gamma$ and passage to a subsequence the curves $c_j$ converge uniformly to a curve $c_\infty\colon\R/\varpi\Z\to\Sc$ that is a closed geodesic of unit speed for the lift of $h^*_{t_\infty}$. The distance of $c_j$ and $c_\infty$ from the points over $x$ is bounded from below by a positive constant.
\end{lemma}
\begin{proof}
The vector $\mathbf E=(\tau_j,1,0)$ does not depend on $\phi$. By the formula for $\mathbf N_\tau$ the derivative $\nn_\tau$ is a combination of $\mathbf E$ and $\mathbf N$. So $\mathbf e=\mathbf E-\langle\mathbf E,\nn\rangle \nn$ is a multiple of $\nn_\tau$ and tangential to the surface $\nn$ in the de Sitter space, whose metric is $\III$. We have
\[
\langle\mathbf E,\nn\rangle=-\mu\bigl(\tau_j\mathsf H+(1-\tau_j^2)\mathsf H_\tau\bigr).
\]
This function converges uniformly to zero, and its derivative with respect to $\phi$ converges to zero in $L^2(d\phi)$ by the choice of $\tau_j$. Hence $|\mathbf e|^2\to1-\tau_j^2$ uniformly. In the same way the derivative of $\nn$ along $c_j$ is $\nn'=e'_\phi+o(1)$ with a term that converges to zero in $L^2(d\phi)$. The derivative of $\mathbf e$ along $c_j$ is $-\langle\mathbf E,\nn\rangle'\nn-\langle\mathbf E,\nn\rangle \nn'$, and its tangential part tends to zero in $L^2$. So for the unit vector field $\mathsf t_j=\mathbf e/|\mathbf e|$ along $c_j$ we have, with the Levi-Civita connection $\nabla^*$ of $\III_j$,
\[
\nabla^*_{c_j'}\mathsf t_j\to0,\qquad\langle \nn',\mathsf t_j\rangle=\frac{\langle\mathbf E,\nn\rangle'}{|\mathbf e|}\to0,\qquad|\nn'|\to1\qquad\text{in }L^2(d\phi).
\]
Consequently $c_j'=J^*\mathsf t_j+o(1)$ in $L^2$, where $J^*$ is the rotation by $\pi/2$ for $\III_j$ and one of the two orientations, which does not depend on $\phi$ because $(\nn_\phi,\nn_\tau)$ is a basis at every point.

The lengths of the curves $c_j$ are bounded. Since $\Gamma$ acts cocompactly on $\Sc$, we may assume that they lie in a fixed compact subset. The lifted metrics converge there, and by the theorem of Arzel\`a and Ascoli $c_j\to c_\infty$ uniformly for a subsequence.

We show that $c_j$ stays away from the points over $x$. By Lemma~\ref{lem:thin} there are constants $\rho',\rho''>0$ such that the disc of radius $\rho''$ for $\III_j$ around a point $x'$ over $x$ is contained in the disc of radius $\rho'$ for $\I_j$. Suppose that $c_j$ contains a point of the first disc. Then this point has at most the distance $\rho'$ in $X_j$ from the point $x'$, regarded as a point of $\partial\tilde N_j$, which is an end of $\tilde\Sigma'\cap\tilde N_j$ for a singular line $\tilde\Sigma'$. The points of $c_j$ stay at a bounded distance from $o_j$. In case~I there is no singular line at a bounded distance from $o_j$ for large $j$. In case~II the only one is the axis, and since $\tilde N_\infty=l$, the ends of its intersection with $\tilde N_j$ have distances from $o_j$ that tend to infinity. So this does not occur for large $j$.

Therefore the metrics converge smoothly near $c_\infty$. The fields $\mathsf t_j$ are bounded in $H^1(d\phi)$ and converge uniformly for a subsequence, and in the limit $c_\infty'=J^*\mathsf t_\infty$ with a parallel unit vector field $\mathsf t_\infty$ along $c_\infty$. So $c_\infty$ is a closed geodesic of unit speed, and its length is $\varpi$.
\end{proof}

\begin{proof}[End of the proof of Proposition~\ref{prop:cbound}]
The curve $c_j$ bounds a disc $\mathcal D_j$ in the plane $\Sc$. The slice $\Pi_j=K_{\tau_j}$ is a properly embedded disc in $\tilde N_j$ with the boundary $c_j$. It divides $\tilde N_j$, which is homeomorphic to $\R^2\times[0,1]$, into two parts, and one of them is compact and bounded by $\mathcal D_j\cup\Pi_j$. Suppose that $\mathcal D_j$ contains a point $x'$ over $x$, and let $\tilde\Sigma'$ be the singular line through this point of $\partial\tilde N_j$. The other end of the segment $\tilde\Sigma'\cap\tilde N_j$ lies on the other component of $\partial\tilde N_j$ and not in the compact part. So $\tilde\Sigma'$ meets $\Pi_j$.

In case~I no singular line meets $\Pi_j$ for large $j$. So $\mathcal D_j$ contains no point over $x$, and $c_j$ is contractible in the complement of these points. By Lemma~\ref{lem:closed} the same is true for $c_\infty$. The image of $c_\infty$ in $S\setminus x$ is a closed geodesic of $h^*_{t_\infty}$, on one of the two sides, that is contractible in $S\setminus x$ and has the length $2\pi$. This contradicts~\ref{G0}.

In case~II only the axis meets $\Pi_j$, in one point. The construction is invariant under $R$. So $c_j(\phi+\theta_i)=Rc_j(\phi)$ and $R\mathcal D_j=\mathcal D_j$, and $\mathcal D_j$ contains a fixed point of $R$, an end of the intersection of the axis with $\tilde N_j$. By the first paragraph it is the only point over $x$ in $\mathcal D_j$. The quotient of $\mathcal D_j$ by the group generated by $R$ is a disc with one cone point, and the image of $c_j|_{[0,\theta_i]}$ in $S\setminus x$ is a closed curve that is freely homotopic in $S\setminus x$ to a simple loop around $x_i$. By Lemma~\ref{lem:closed} the same holds for the image of $c_\infty|_{[0,\theta_i]}$, a closed geodesic of $h^*_{t_\infty}$ of length $\theta_i$. This contradicts~\ref{G1}.
\end{proof}
\space
\section{Proofs of Theorems~\ref{thm:A} and~\ref{thm:B}}\label{sec:proofs}

Let $Q$ be a connected manifold, for example an interval, which may contain its endpoints if the families are defined and satisfy the bound for the curvature on a larger open interval, and let $h_t$, $t\in Q$, be a pair of families as in Section~\ref{sec:domains}. By Corollary~\ref{cor:local} the projection $\Zs\to Q$ is a local homeomorphism. If it is also proper, then it is a covering with finite fibres, since $\Zs$ is a Hausdorff space, and all fibres have the same number of elements.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Let $h_\pm=e^{2u_\pm}h_{0,\pm}$ with hyperbolic metrics $h_{0,\pm}$ and $u_\pm\in\Vs$ as in Lemma~\ref{lem:normalform}, and let $T>0$. On each side we consider the two families
\begin{equation}\label{eq:path}
e^{2t}h_\pm,\quad 0\le t\le T,\qquad\text{and}\qquad e^{2T}e^{2su_\pm}h_{0,\pm},\quad 0\le s\le1 .
\end{equation}
The end of the first family is the metric with $s=1$ in the second one. Both families are defined for parameters in slightly larger open intervals, with the same bound for the curvature if $T$ is large. The curvature in the first family is $e^{-2t}K_{h_\pm}>-1$. In the second family it is $e^{-2T}e^{-2su_\pm}(-1-s\Delta u_\pm)$, where $\Delta$ is the Laplace operator of $h_{0,\pm}$. Since $\Delta u_\pm$ is bounded, this is larger than $-1$ for all $s$ if $T$ is large, and the same holds for the values at the cone points. For $s=0$ the metrics have the constant curvature $-e^{-2T}\in(-1,0)$.

By Theorem~\ref{thm:compactmetric} the projection $\Zs\to[0,T]$ for the first family and the projection $\Zs\to[0,1]$ for the second one are proper. So the number of the pairs $(g,N)$ that realize $(h_-,h_+)$ is equal to the number of those that realize the metrics for $s=0$. For metrics of constant curvature $k=-e^{-2T}$ on both sides this number is one by~\ref{U9}.
\end{proof}

\begin{lemma}\label{lem:thirdconstant}
Let $k^*<0$, and let $\tau=(\tau_-,\tau_+)\in\T\times\T$ be represented by hyperbolic metrics $h_{\tau_\pm}$. There is exactly one pair $(g,N)$ of $g\in\QF$ and a strictly convex regular domain in $(M,g)$ that realizes $|k^*|^{-1}h_{\tau_\pm}$ by $\III$.
\end{lemma}
\begin{proof}
The third fundamental form of a regular domain $N$ has the constant curvature $k^*$ if and only if its first fundamental form has the constant curvature $k=k^*/(1-k^*)\in(-1,0)$, and then $N=N_k(g)$ by~\ref{U9}.

The number of pairs $(g,N)$ does not depend on the choice of the metrics $h_{\tau_\pm}$ in their isotopy classes, because two choices are related by a unique isometry that is isotopic to the identity relative to $x$. Let $\Zs$ be the set of all triples $(\tau,g,N)$ such that $(g,N)$ realizes $|k^*|^{-1}h_{\tau_\pm}$. Over a small open subset of $\T\times\T$ we use a smooth family $\hat h_\tau$ as in Section~\ref{sec:metrics}, and obtain a topology on this part of $\Zs$ as in Section~\ref{sec:domains}. The topologies for two families over the same set agree. Indeed, the families are related by isometries $\psi_\tau$ that depend continuously on $\tau$, smoothly outside $x$, and are rotations near $x$. If $\tau_j\to\tau_0$ and $B_j\to B_0$ in $C^{1,\delta}_\beta$, then
\[
\psi_{\tau_j}^*B_j-\psi_{\tau_0}^*B_0=\psi_{\tau_j}^*(B_j-B_0)+(\psi_{\tau_j}^*B_0-\psi_{\tau_0}^*B_0).
\]
The first term tends to zero because the operators $\psi_{\tau_j}^*$ are uniformly bounded. In the second term $B_0$ is a solution, so that it is smooth outside $x$ and of the form $s\id+\Ow(r^\alpha)$ with $\alpha>\beta$ by Lemma~\ref{lem:weights}. So the norm of this term on $\{r<\rho\}$ is at most $C\rho^{\alpha-\beta}$, and for fixed $\rho$ it tends to zero on $\{r\ge\rho\}$. We obtain a topology on $\Zs$, and $\Zs$ is a Hausdorff space, because $(\tau,g,N)\mapsto(\tau,g)$ is continuous and injective.

By Corollary~\ref{cor:local} the projection $\Zs\to\T\times\T$ is a local homeomorphism. So $\Zs$ is a manifold of dimension $2D$. The map $\Zs\to\QF$, $(\tau,g,N)\mapsto g$, is continuous and bijective, since $N=N_k(g)$ is determined by $g$ and then $\tau$ is the class of $|k^*|\III$. By invariance of domain it is a homeomorphism. In particular $\Zs$ is connected and not empty.

The conditions~\ref{G0} and~\ref{G1} hold for all metrics of constant curvature $k^*<0$ in $\Met$, because there are no closed geodesics of these kinds. Indeed, let $\Sc$ be the universal covering of the surface $\bar S$ in~\ref{U4} with the lifted metric. Its cone angles are at least $2\pi$, and it is a $\mathrm{CAT}(0)$ space. A geodesic as in~\ref{G0} lifts to a closed geodesic of $\Sc$, and one as in~\ref{G1} to a geodesic that is invariant under a rotation $R$ with a fixed point, which acts on it as a translation. Both are impossible. So $\Zs\to\T\times\T$ is proper by Theorem~\ref{thm:compactthree}, and it is a covering. As $\T\times\T$ is simply connected and $\Zs$ is connected, it is a homeomorphism.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
The converse is Lemma~\ref{lem:induced} together with Proposition~\ref{prop:necessary}. Let $h^*_\pm=e^{2u_\pm}h_{0,\pm}$ satisfy the conditions. We consider the families~\eqref{eq:path} for $h^*_\pm$. In the first one the curvature is $e^{-2t}K^*<1$, and the lengths are multiplied by $e^t\ge1$, so that~\ref{G0} and~\ref{G1} hold. In the second one the curvature is smaller than $1$ if $T$ is large. These bounds for the curvature also hold on slightly larger open intervals of parameters.

There is a number $\ell_0>0$ such that for $0\le s\le1$ every closed geodesic of $e^{2su_\pm}h_{0,\pm}$ in $S\setminus x$ has at least the length $\ell_0$. Indeed, a shorter one is contained in a small disc, whose radius is proportional to $\ell_0$, and which is either a disc in $S\setminus x$ on which the square of the distance from the centre is strictly convex, or a disc around a point $x_i$ on which $r^2$ is strictly convex outside $x_i$, where $r$ is the distance from $x_i$. But there is no strictly convex function on a closed geodesic. The size of these discs can be chosen uniformly in $s$. So all closed geodesics in the second family have at least the length $e^T\ell_0$, and~\ref{G0} and~\ref{G1} hold if $T$ is large.

By Theorem~\ref{thm:compactthree} the projections $\Zs\to[0,T]$ and $\Zs\to[0,1]$ for these families are proper. So the number of the pairs $(g,N)$ that realize $(h^*_-,h^*_+)$ is the same as for the metrics with $s=0$, which have the constant curvature $-e^{-2T}$. This number is one by Lemma~\ref{lem:thirdconstant}.
\end{proof}

The proofs show that the solution $(g,N)$ depends continuously on the metrics in smooth families. In Theorem~\ref{thm:A} the continuity follows from Theorem~\ref{thm:compactmetric} and the uniqueness, and in Theorem~\ref{thm:B} from Theorem~\ref{thm:compactthree} and the uniqueness.
\space
\section{General convex sets}\label{sec:general}

\subsection{Metrics of bounded curvature}\label{sec:bounded}
We use the following facts from the theory of Alexandrov and Reshetnyak.

Let $d$ be a metric on $S$ that induces the topology of $S$ and has curvature at least $-1$ in the sense of Alexandrov. Then $d$ is a metric of bounded curvature. It has a curvature measure $\omega_d$, a signed measure with $\omega_d(\{p\})=2\pi-\Theta(p)<2\pi$, where $\Theta(p)>0$ is the total angle at $p$, and an area measure $\area_d$, and
\begin{equation}\label{eq:curvbound}
\omega_d\ge-\area_d ;
\end{equation}
see~\cite[Thm.~2.0]{Mac98} for~\eqref{eq:curvbound} and~\cite[Remark~A.5]{Ric18} for the masses of points. There are a conformal structure on $S$ and a function $U$ in every conformal coordinate $\zeta$, a difference of two subharmonic functions, such that $d$ is the path metric of $e^{2U}|d\zeta|^2$ and $-\Delta U=\omega_d$ as measures~\cite[Thm.~7.3 and Prop.~7.5]{Tro22}. Here and below $\Delta$ is the Laplace operator for $|d\zeta|^2$ if a coordinate is used, and $\Delta U$ is regarded as a measure.

The local theorem of Reshetnyak on the convergence of such metrics~\cite[Thm.~7.3.1]{Res93} says the following. Let $\Omega\subset\C$ be a disc, and let $\mu_j^1,\mu_j^2$ be non-negative measures with supports in a fixed compact subset of $\Omega$ that converge weakly to $\mu^1,\mu^2$. Let $P_j$ and $P$ be the logarithmic potentials with $-\Delta P_j=\mu_j^1-\mu_j^2$ and $-\Delta P=\mu^1-\mu^2$. If $\mu^1(\{z\})<2\pi$ for all $z$, then the path metrics of $e^{2P_j}|dz|^2$ on $\Omega$ converge to that of $e^{2P}|dz|^2$, uniformly on compact subsets. For closed surfaces a theorem of this kind is due to Chen and Li~\cite[Thm.~1.2]{CL25}. We only need the following case, in which the convergence of the conformal factors is known.

\begin{lemma}\label{lem:uniform}
Let $S$ carry a fixed conformal structure, and let $d_j$ and $d$ be path metrics on $S$ that induce the topology of $S$ and are given in conformal coordinates by $e^{2U_j}|d\zeta|^2$ and $e^{2U}|d\zeta|^2$ with $-\Delta U_j=\nu_j^1-\nu_j^2$ and $-\Delta U=\nu^1-\nu^2$ for finite non-negative measures on $S$. Suppose that $\nu_j^1\to\nu^1$ and $\nu_j^2\to\nu^2$ weakly, that $\nu^1(\{p\})<2\pi$ for all $p$, and that $U_j-U\to0$ in $L^1(S)$. Then $d_j\to d$ uniformly on $S\times S$.
\end{lemma}
\begin{proof}
\emph{Local comparison.} Let $z_0\in S$ and $0<\eps<\frac12$. Let $\Omega$ be a coordinate disc around $z_0$ and $\mathcal D\Subset\Omega$ a concentric disc with $\nu^1(\partial\mathcal D)=\nu^2(\partial\mathcal D)=0$. The restrictions of $\nu_j^1$ and $\nu_j^2$ to $\mathcal D$ converge weakly to those of $\nu^1$ and $\nu^2$. Let $P_j$ and $P$ be the potentials of the restricted measures, and let $\varrho_j$ and $\varrho$ be the path metrics on $\Omega$ of $e^{2P_j}|dz|^2$ and $e^{2P}|dz|^2$. By Reshetnyak's theorem $\varrho_j\to\varrho$ uniformly on compact sets. Since the logarithm is locally integrable, $P_j\to P$ in $L^1(\mathcal D)$. So the harmonic functions $U_j-P_j$ on $\mathcal D$ converge to $U-P$ in $L^1(\mathcal D)$, and hence locally uniformly. There are a disc $\mathcal B\Subset\mathcal D$ around $z_0$ and a constant $b_0$ such that $|U_j-P_j-b_0|\le\eps$ and $|U-P-b_0|\le\eps$ on $\mathcal B$ for large $j$. The length elements of $d$ and $\varrho$ differ on $\mathcal B$ by a factor between $e^{b_0-\eps}$ and $e^{b_0+\eps}$. As $d$ induces the topology of $S$, the distance $m'$ of $z_0$ from $\partial\mathcal B$ for $d$ is positive, and so is $m=\varrho(z_0,\partial\mathcal B)\ge e^{-b_0-\eps}m'$. A point $q$ with $d(z_0,q)<\eta'\le m'$ is joined to $z_0$ by a curve in $\mathcal B$ of length smaller than $\eta'$ for $d$, and hence $\varrho(z_0,q)\le e^{-b_0+\eps}\eta'$. So a small ball $\mathcal V\subset\mathcal B$ around $z_0$ for the metric $d$ has a diameter smaller than $m/16$ for $\varrho$. For large $j$ its diameter for $\varrho_j$ is smaller than $m/8$, and its distance from $\partial\mathcal B$ for $\varrho_j$ is larger than $m/2$. We claim that
\begin{equation}\label{eq:localcompare}
e^{b_0-\eps}\varrho_j(p,q)\le d_j(p,q)\le e^{b_0+\eps}\varrho_j(p,q)\qquad(p,q\in\mathcal V)
\end{equation}
for large $j$, and the same for $d$ and $\varrho$. A curve from $p$ to $q$ whose length for $\varrho_j$ is close to $\varrho_j(p,q)$ stays in $\mathcal B$, where the length elements of $d_j$ and $\varrho_j$ differ by the factor $e^{U_j-P_j}$. This is the second inequality. A curve in $S$ from $p$ to $q$ that stays in $\mathcal B$ has at least the length $e^{b_0-\eps}\varrho_j(p,q)$ for $d_j$. If a curve leaves $\mathcal B$, then the part before the first point on $\partial\mathcal B$ has at least the length $e^{b_0-\eps}m/2$, which is larger than $e^{b_0-\eps}\varrho_j(p,q)$. This is the first inequality. Consequently
\begin{equation}\label{eq:localdist}
e^{-2\eps}d(p,q)-t_j\le d_j(p,q)\le e^{2\eps}d(p,q)+t_j\qquad(p,q\in\mathcal V)
\end{equation}
with numbers $t_j\to0$ that do not depend on $p$ and $q$.

\emph{Globalization.} Finitely many of the sets $\mathcal V$ cover $S$. We take for $t_j$ the maximum of the corresponding numbers. Let $\eta>0$ be so small that two points $p,q$ with $d(p,q)<\eta$ lie in a common set $\mathcal V$. The diameters of $d_j$ and $d$ are bounded by a constant. If $d(p,q)\ge\eta$, then every curve from $p$ to $q$ contains a point $q'$ with $d(p,q')=\eta/2$, and its length for $d_j$ is at least $d_j(p,q')\ge e^{-2\eps}\eta/2-t_j$ by~\eqref{eq:localdist}. So $d_j(p,q)\ge\eta/8$ for large $j$. In other words, points with $d_j(p,q)<\eta/8$ lie in a common set $\mathcal V$. For arbitrary $p$ and $q$ we divide a curve from $p$ to $q$ of length at most $d(p,q)+\eps$ for $d$ into pieces of length less than $\eta$, and a curve of length at most $d_j(p,q)+\eps$ for $d_j$ into pieces of length less than $\eta/8$. The number of pieces is at most a constant $M_0$ that depends on $\eps$ and not on $j$. We add the inequalities~\eqref{eq:localdist} for the pieces and get
\[
d_j(p,q)\le e^{2\eps}(d(p,q)+\eps)+M_0t_j,\qquad d(p,q)\le e^{2\eps}(d_j(p,q)+\eps+M_0t_j).
\]
We let $j\to\infty$ and then $\eps\to0$.
\end{proof}

\begin{lemma}\label{lem:integrability}
Let $\mathcal D\subset\C$ be a disc around $0$ of radius smaller than $\frac12$, let $0<\gamma\le2$, and let $\varrho_0$ be a function on $\mathcal D$ with $0\le\varrho_0\le C|z|^{\gamma-2}$. Let $u_j$ be functions that are bounded in $L^1(\mathcal D)$, with $-\Delta u_j=\nu_j-\nu_j'$ for non-negative measures $\nu_j,\nu_j'$. Suppose that $\nu_j(\mathcal D)\le m$ for some $m<\pi\gamma$ and that $\nu_j'(\mathcal D)$ is bounded. Then $\varrho_0e^{2u_j}$ is bounded in $L^p$ on a smaller disc for some $p>1$.
\end{lemma}
\begin{proof}
The function $u_j$ is the logarithmic potential of $\nu_j-\nu_j'$ plus a harmonic function that is bounded in $L^1$ and hence bounded on a smaller disc. The potential of $-\nu_j'$ is negative. So
\[
u_j(z)\le\frac1{2\pi}\int\log\frac1{|z-w|}\,d\nu_j(w)+C .
\]
Let $m_j=\nu_j(\mathcal D)$. By Jensen's inequality $e^{2pu_j(z)}\le C\int|z-w|^{-pm_j/\pi}\,d\nu_j(w)/m_j$. The integral of $|z|^{p(\gamma-2)}|z-w|^{-pm/\pi}$ over $z\in\mathcal D$ is bounded uniformly in $w$, if $p(2-\gamma)+pm/\pi<2$ and both exponents are smaller than $2$. This is true for $p$ close to $1$, because $m<\pi\gamma$.
\end{proof}

\begin{lemma}\label{lem:area}
Let $d$ be a metric on $S$ that induces the topology of $S$ and has curvature at least $-1$ in the sense of Alexandrov, given by $e^{2U}|d\zeta|^2$ in conformal coordinates. Then $\area_d=e^{2U}|d\zeta|^2$ as a measure.
\end{lemma}
\begin{proof}
Let $\mathsf b$ be a smooth metric in the conformal class. We write $\omega_d=\omega^1-\omega^2$ with non-negative measures and approximate $\omega^1$ and $\omega^2$ weakly by measures $\omega_j^1,\omega_j^2$ with smooth non-negative densities of the same total masses. Let $U_j$ be the corresponding conformal factors, normalized such that the integral of $U_j-U$ with respect to $\mathsf b$ is zero. Then $U_j\to U$ in $L^1$. By Lemma~\ref{lem:uniform} the smooth metrics $d_j$ given by $U_j$ converge to $d$ uniformly. By Lemma~\ref{lem:integrability} with $\gamma=2$ the functions $e^{2U_j}$ are bounded in $L^p$ locally for some $p>1$, since the point masses of $\omega^1$ are smaller than $2\pi$. For a subsequence $U_j\to U$ almost everywhere, and so $e^{2U_j}\to e^{2U}$ in $L^1$. On the other hand the area measures converge weakly to $\area_d$ if the metrics converge uniformly~\cite[Thm.~9, p.~269]{AZ67}, see~\cite[Thm.~A.2]{Ric18}.
\end{proof}

\subsection{Approximation}\label{sec:approximation}
Let $d$ be a metric on $S$ as in Theorem~\ref{thm:C}, and denote by $\Theta_i\in(0,\theta_i]$ its total angle at $x_i$. The conformal structure of $d$ defines a smooth structure on $S$, which may be different from the given one. The metrics of $\Met$ have to be smooth on $S\setminus x$ for the given structure. We show that this is no restriction. Let $h'$ be the hyperbolic metric with the cone angles $\theta_i$ in the conformal class of $d$~\cite{McO88,Tro91}, which is smooth outside $x$ for the structure defined by $d$. The Fenchel--Nielsen coordinates of $h'$ are defined by the lengths and the twists for a pants decomposition of $S\setminus x$, and all their values occur for hyperbolic metrics that are smooth on $S\setminus x$ for the given structure. So there are a metric $h_0$ of this kind and an isometry $\psi\colon(S,h_0)\to(S,h')$ that is isotopic to the identity relative to $x$. Outside $x$ it is a diffeomorphism between the two smooth structures, and it is conformal. If Theorem~\ref{thm:C} holds for $\psi^*d$ in place of $d$, then it holds for $d$, because $\psi$ is an isometry from $(S,\psi^*d)$ to $(S,d)$ that is compatible with the markings. We replace $d$ by $\psi^*d$, for $d_-$ and $d_+$ separately. Then the hyperbolic metric with the cone angles $\theta_i$ in the conformal class of $d$ is $h_0$, and it is smooth on $S\setminus x$ for the given structure. We write $d=e^{2u}h_0$. Let $dA_0$ be the area measure of $h_0$ and $\Delta_0$ its Laplace operator. In a conformal coordinate $\zeta$ at $x_i$ we have $h_0=\varrho_0|d\zeta|^2$, where $\varrho_0$ is comparable to $|\zeta|^{\theta_i/\pi-2}$. The curvature measure of $h_0$ is $-dA_0+\sum_i(2\pi-\theta_i)\delta_{x_i}$, where $\delta_{x_i}$ is the unit mass at $x_i$. So by Lemma~\ref{lem:area}
\begin{equation}\label{eq:mu}
\mu:=\omega_d+\area_d-\sum_i(2\pi-\theta_i)\delta_{x_i}=-\Delta_0u\,dA_0+(e^{2u}-1)dA_0 .
\end{equation}
Outside $x$ this measure is non-negative by~\eqref{eq:curvbound}, and at $x_i$
\[
\mu(\{x_i\})=(2\pi-\Theta_i)-(2\pi-\theta_i)=\theta_i-\Theta_i\ge0 .
\]
So $\mu$ is a finite non-negative measure on $S$. This is the point where the condition on the angles is used. Moreover $\mu(\{x_i\})<\theta_i$, and $\mu(\{p\})<2\pi$ for $p\notin x$.

There are functions $\mu_j>0$ on $S$ that are smooth outside $x$ and constant near each $x_i$ and for which $\mu_j\,dA_0\to\mu$ weakly. Since $\mu\ge0$, we can obtain them as follows: we replace the restriction of $\mu$ to the disc of radius $1/j$ around $x_i$ by a constant density with respect to $dA_0$ with the same mass on this disc, regularize the remaining part of $\mu$ by a partition of unity and convolution at a scale smaller than $1/j$, multiply it by a cut-off function that vanishes near $x$, smooth the constant densities near the boundaries of the discs, and add the constant $1/j$.

\begin{lemma}\label{lem:approx}
Let $\mu_j$ be functions of this kind. The equation
\begin{equation}\label{eq:pde}
-\Delta_0u_j+e^{2u_j}=1+\mu_j
\end{equation}
has a bounded solution $u_j\ge0$, and $u_j\in\Vs$. The metric $h_j=e^{2u_j}h_0$ belongs to $\Met$ and has curvature larger than $-1$, also at the cone points. For a subsequence the path metrics of $h_j$ converge to $d$ uniformly on $S\times S$.
\end{lemma}
\begin{proof}
\emph{Solution.} The constant $0$ is a subsolution, and a constant $c$ with $e^{2c}\ge1+\max\mu_j$ is a supersolution. With respect to a smooth metric in the conformal class the equation has coefficients in $L^p$ for some $p>1$. So there is a solution $u_j\in W^{2,p}\subset H^1$ with $0\le u_j\le c$, and it is smooth outside $x$. Near $x_i$ the function $\Delta_0u_j$ is bounded. Let $\eps>0$ be small. By Lemma~\ref{lem:cone}(a) with $a=2-\eps$, applied to $h_0$ on a small disc as in the proof of Lemma~\ref{lem:normalform}, there is a solution of $\Delta_0u'=\Delta_0u_j$ with $u'=O(r^{2-\eps})$. The bounded harmonic function $u_j-u'$ is a constant plus $O(r^{2\pi/\theta_i})$. So $u_j=u_j(x_i)+O(r^{2-\eps})$, and since $\mu_j$ is constant near $x_i$, $\Delta_0u_j=c_j+O(r^{2-\eps})$ with a constant $c_j$. A radial function with $\Delta_0u''=c_j$ is $\frac{c_j}4r^2+O(r^4)$. As $2-\eps>\alpha$, a second application of the lemma with $a=2+\alpha$ shows that $u_j$ is of the form~\eqref{eq:Vs}. So $u_j\in\Vs$ and $h_j\in\Met$ by Lemma~\ref{lem:normalform}. The curvature of $h_j$ is
\[
e^{-2u_j}(-1-\Delta_0u_j)=-1+e^{-2u_j}\mu_j>-1 .
\]

\emph{Convergence of the functions.} We integrate~\eqref{eq:pde}. The integral of $\Delta_0u_j$ is zero, so that $\int e^{2u_j}dA_0$ is bounded. As $u_j\ge0$, the $u_j$ are bounded in $L^1$, and since the measures $\Delta_0u_j\,dA_0$ are bounded, the $u_j$ are bounded in $W^{1,q}$ for every $q<2$, with respect to a smooth metric. For a subsequence $u_j\to v$ in $L^1$ and almost everywhere. Every point of $S$ has a neighbourhood on which Lemma~\ref{lem:integrability} applies to $u_j$ with $\nu_j=(1+\mu_j)dA_0$ and $\nu_j'=e^{2u_j}dA_0$: near $x_i$ we take $\gamma=\theta_i/\pi$ and use that the mass of $\nu_j$ on a small disc is for large $j$ smaller than a number $m<\theta_i$, since $\mu(\{x_i\})<\theta_i$; near other points we take $\gamma=2$ and use $\mu(\{p\})<2\pi$. So $\varrho_0e^{2u_j}$ is bounded in $L^p$ for some $p>1$, the functions $e^{2u_j}$ converge to $e^{2v}$ in $L^1(dA_0)$, and $-\Delta_0v\,dA_0+(e^{2v}-1)dA_0=\mu$. By~\eqref{eq:mu} $u$ solves the same equation, and $\varrho_0e^{2u}$ is locally in $L^p$, too. Hence $u-v$ has a Laplacian in $L^p$ with respect to a smooth metric, belongs to $W^{2,p}\subset H^1$ and is bounded, and
\[
\int|d(u-v)|^2=-\int(e^{2u}-e^{2v})(u-v)\,dA_0\le0 .
\]
So $u-v$ is constant, and then $u=v$ by the equation.

\emph{Convergence of the metrics.} The conformal factors in the coordinates $\zeta$ are $U_j=u_j+\frac12\log\varrho_0$ and $U=u+\frac12\log\varrho_0$, and $-\Delta U_j=\nu_j^1-\nu_j^2$ with
\[
\nu_j^1=\mu_j\,dA_0+\sum_i(2\pi-\theta_i)\delta_{x_i},\qquad\nu_j^2=e^{2u_j}dA_0 .
\]
The measures $\nu_j^1$ converge weakly to $\mu+\sum_i(2\pi-\theta_i)\delta_{x_i}$, whose mass is $2\pi-\Theta_i<2\pi$ at $x_i$ and less than $2\pi$ at all other points. The measures $\nu_j^2$ converge to $e^{2u}dA_0$. The assertion follows from Lemma~\ref{lem:uniform}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:C}}\label{sec:proofC}
Let $h_{\pm,j}$ be the metrics of Lemma~\ref{lem:approx} for $d_\pm$, and let $d_{\pm,j}$ be their path metrics. By Theorem~\ref{thm:A} there are $g_j\in\QF$ and strictly convex regular domains $N_j$ in $(M,g_j)$ with isometries $F_{\pm,j}\colon(S,h_{\pm,j})\to\partial_\pm N_j$ that are compatible with the markings.

\emph{Step 1. Convergence of $g_j$ and $N_j$.} The diameters of $d_{\pm,j}$ are bounded. Let $a$ be an essential simple closed curve in $S\setminus x$. We divide $a$ into arcs $a_1,\dots,a_m$ with the endpoints $p_l,p_{l+1}$ that are so short that $a_l$ and the ball of radius $3d_\pm(p_l,p_{l+1})$ for $d_\pm$ around $p_l$ are contained in a simply connected open subset of $S\setminus x$. By uniform convergence shortest curves for $d_{\pm,j}$ from $p_l$ to $p_{l+1}$ stay in these balls for large $j$. So the closed curve that they form is homotopic to $a$ in $S\setminus x$, and its length is bounded. The first two steps in the proof of Theorem~\ref{thm:compactmetric} use only bounds of this kind and of the diameters, and no positive lower bound for $1+K$. So for a subsequence $g_j\to g$ in $\QF$, and in a representation of the metrics $g_j$ by $\mathbf m_{g_j}$ on a fixed compact set $N_j\to N$ in the Hausdorff topology, where $N$ is compact and convex with $C(g)\subset N$ and is contained in the interior of the compact set.

\emph{Step 2. The shape of $N$.} Suppose that $N$ has no interior points. Then $C(g)$ is a totally geodesic surface by~\ref{U5}, and $N=C(g)$, because the convex hull of a point outside $C(g)$ and of a small disc in $C(g)$ has interior points. In the other case we use the following lemma.

\begin{lemma}\label{lem:lipschitz}
Let $N$ be a compact convex set in $(M,g)$, $g\in\QF$, with interior points. For every $i$ the set $N\cap\Sigma_i$ is a segment with two different endpoints, and the points between them are interior points of $N$. The boundary $\partial N$ is a compact surface that is locally the graph of a Lipschitz function, near a point $P\in\Sigma_i\cap\partial N$ over a disc orthogonal to $\Sigma_i$. There is a Lipschitz vector field $V$ on a neighbourhood of $\partial N$ that is tangential to $\Sigma$ on $\Sigma$ and for which $-V(p)$ is an interior point of the tangent cone of $N$ at $p$ for all $p\in\partial N$.
\end{lemma}
\begin{proof}
The set $N\cap\Sigma_i$ is not empty, since $C(g)\subset N$ meets $\Sigma_i$ by~\ref{U2}. As in the first step of the proof of Lemma~\ref{lem:atlines}, $N$ contains a neighbourhood of a point of $\Sigma_i$, and by convexity the points between the ends of the segment $N\cap\Sigma_i$ are interior points of $N$. Outside $\Sigma$ the statement on $\partial N$ is well known. Let $P$ be an end of $N\cap\Sigma_i$. We use a Klein model with the origin $P$ in which $z$ increases towards the exterior of $N$ along $\Sigma_i$, and write $\theta=\theta_i$. The set $N$ contains a disc $\mathcal D$ orthogonal to $\Sigma_i$ at a point below $P$.

Let $p\in\partial N\setminus\Sigma_i$ be close to $P$, and let $e(\psi)$ be the horizontal unit vector at $p$ that makes the angle $\psi$ with the outward radial direction. The horizontal rays from $p$ in the directions $e(\pm\theta/4)$ move away from $\Sigma_i$, and along them the angle around $\Sigma_i$ changes by less than $\theta/4<\theta/2$. So the segments from $p$ to the points of $\mathcal D$ below these rays at a fixed horizontal distance are contained in a sector in which geodesics are straight, and they lie in $N$. So up to an error that tends to zero for $p\to P$ the tangent cone $T_pN$ contains the vectors $v_{1,2}=(e(\pm\theta/4),-t_0)$ with a number $t_0>0$ that does not depend on $p$. The set $N$ also contains the geodesic loop based at $p$ around $\Sigma_i$ in the disc orthogonal to $\Sigma_i$ through $p$, which is the base of an isosceles triangle with the angle $\theta$ at $\Sigma_i$. So up to an error of the same kind $T_pN$ contains the vectors $v_{3,4}=(e(\pm\frac{\pi+\theta}2),0)$. With $c=\cos(\theta/4)/\sin(\theta/2)>0$ we have
\[
v_1+v_2+c(v_3+v_4)=(0,-2t_0),
\]
since the radial components are $2\cos(\theta/4)$ and $-2c\sin(\theta/2)$ and the other horizontal components cancel. The four vectors span $\R^3$. So $(0,-1)$ is an interior point of the convex cone $T_pN$, and its distance from the boundary of this cone is bounded from below for all $p$ close to $P$. At $P$ the convex hull of $P$ and $\mathcal D$ has the same property. So $\partial N$ is near $P$ the graph of a Lipschitz function, and $-\partial_z$ is an interior point of the tangent cones.

To define $V$ we take the field $\partial_z$ near the points of $\Sigma\cap\partial N$, and on small balls around the other points of $\partial N$ the unit vector field that points away from an interior point of $N$ close to them. We combine these fields by a partition of unity such that only the fields $\partial_z$ are present near $\Sigma$ and the functions of the partition depend there only on $r$ and $z$. The interior of the tangent cone $T_pN$ is convex, and so the property is preserved.
\end{proof}

\emph{Step 3. Limits of the isometries.} Since $d_{\pm,j}\to d_\pm$ uniformly, the maps $F_{\pm,j}$ are equicontinuous for $d_\pm$, and for a subsequence they converge uniformly to continuous maps $F_\pm\colon S\to N$. A compact subset of the interior of $N$ is contained in $N_j$ and does not meet $\partial N_j$ for large $j$. So $F_\pm(S)\subset\partial N$, where $\partial N=N$ if $N$ has no interior points. We have $F_\pm(x_i)\in\Sigma_i$. The image $F_\pm(S)$ is connected. If $N$ has interior points, let $\partial_\pm N$ be the component of $\partial N$ that contains it. Otherwise let $\partial_\pm N=N$. Let $\Xi$ be the path metric of $\partial_\pm N$. We show that
\begin{equation}\label{eq:isometry}
\Xi(F_\pm(p),F_\pm(q))=d_\pm(p,q)\qquad(p,q\in S).
\end{equation}

For small $\lambda>0$ we define surfaces outside $N$. If $N$ has interior points, let $\Psi_\lambda$ be the flow of the field $V$ of Lemma~\ref{lem:lipschitz} at the time $\lambda$. It is bilipschitz with the constant $e^{C\lambda}$, moves points at most by $C\lambda$, and $N$ is contained in the interior of the domain bounded by $\Psi_\lambda(\partial N)$. If $N=C(g)$ is a surface, let $\Psi_\lambda$ be one of the two maps from $N$ to the surfaces at the distance $\lambda$ from $N$ on the two sides that are given by the normal rays. They are bilipschitz with the constant $\cosh\lambda$. In both cases let $\partial_\lambda=\Psi_\lambda(\partial_\pm N)$, in the second case for the surface on the side $\pm$.

Fix $\lambda$. For large $j$ the set $N_j$ is contained in the interior of the domain bounded by the surfaces $\Psi_\lambda(\partial N)$. Let $r_j$ be the nearest point retraction to $N_j$ for the metric $\mathbf m_{g_j}$. By~\ref{U2} it does not increase lengths for this metric, and the metrics $\mathbf m_{g_j}$ and $\mathbf m_g$ are bilipschitz with constants $1+o(1)$. For $p\in S$ the normal ray of $N_j$ that starts at $F_{\pm,j}(p)$ goes to the end $\pm$ of $M$; for $p=x_i$ it is contained in $\Sigma_i$. Let $z_j(p)$ be the first point at which it meets the surfaces $\Psi_\lambda(\partial N)$. Then $r_j(z_j(p))=F_{\pm,j}(p)$. The distance of $z_j(p)$ from $N$ is at most $C\lambda$, and so its distance from $N_j$, which is the length of the ray up to $z_j(p)$, is at most $C\lambda+o(1)$.

We claim that $z_j(p)\in\partial_\lambda$. If $N$ has interior points and $\lambda$ is small, this follows because $z_j(p)$ is close to $F_{\pm,j}(p)$ and hence to $\partial_\pm N$, and the other components of $\partial N$ have a positive distance from $\partial_\pm N$. If $N=C(g)$, then $M\setminus N_j$ has two components, one for each end. The surface at the distance $\lambda$ from $N$ on the other side $\mp$ is connected, does not meet $N_j$ and can be joined to the end $\mp$ outside the domain between the two surfaces. So it lies in the component of the end $\mp$, whereas the ray lies in the component of the end $\pm$. As $\partial_\lambda$ is connected, $r_j$ maps it to $\partial_\pm N_j$.

It follows that $\Psi_\lambda^{-1}(z_j(p))$ and $F_\pm(p)$ are points of $\partial_\pm N$ at the distance at most $C\lambda+o(1)$ in $M$. Let $\eta(t)$ be the maximum of $\Xi(q,q')$ for points $q,q'\in\partial_\pm N$ whose distance in $M$ is at most $t$. Since $\partial_\pm N$ is a compact Lipschitz surface, $\eta(t)\to0$ for $t\to0$. For $p,q\in S$ we obtain
\begin{align*}
d_{\pm,j}(p,q)&\le(1+o(1))\,\Xi_\lambda(z_j(p),z_j(q))\\
&\le(1+o(1))\,e^{C\lambda}\bigl(\Xi(F_\pm(p),F_\pm(q))+2\eta(C\lambda+o(1))\bigr),
\end{align*}
where $\Xi_\lambda$ is the path metric of $\partial_\lambda$. We let $j\to\infty$ and then $\lambda\to0$ and get $d_\pm(p,q)\le\Xi(F_\pm(p),F_\pm(q))$. Conversely, shortest curves from $F_{\pm,j}(p)$ to $F_{\pm,j}(q)$ in $\partial_\pm N_j$ have the length $d_{\pm,j}(p,q)$, and a subsequence converges to a curve in $F_\pm(S)$ whose length is at most $\lim d_{\pm,j}(p,q)=d_\pm(p,q)$. This proves~\eqref{eq:isometry}.

\emph{Step 4. Sides and markings.} By~\eqref{eq:isometry} the maps $F_\pm$ are injective. If $N=C(g)$ is a surface, then $F_\pm$ are homeomorphisms from $S$ to $N$ by invariance of domain. Let $N$ have interior points. Then $F_\pm(S)$ is open and closed in $\partial N$, and it is equal to $\partial_\pm N$. Every point of $\partial N$ is a limit of points of $\partial N_j$, so that $\partial N=F_-(S)\cup F_+(S)$. Suppose that $F_-(S)=F_+(S)$. Then $\partial N$ is one connected surface that is homotopic to the surfaces $S\times\{t\}$ in $M$. Its complement has two components, and each of them contains an end of $M$. But the interior of $N$ is a union of components of $M\setminus\partial N$ and bounded, a contradiction. So $\partial N$ has the two components $\partial_\pm N=F_\pm(S)$. The normal rays of $N_j$ at the points $F_{+,j}(p)$ go to the end $S\times\{+\infty\}$ and do not meet $N_j$ again, and their limits are rays from $F_+(p)$ to this end that do not meet the interior of $N$. So $\partial_+N$ faces this end, and the same holds for the other side.

Each component of $\partial N$ meets $\Sigma_i$ only in $F_\pm(x_i)$, because $\partial N\cap\Sigma_i$ consists of two points, or of one point if $N$ is a surface. As $F_\pm$ is injective, $F_\pm(p)\in\Sigma$ only for $p\in x$. Let $S^\circ\subset S\setminus x$ be the complement of small discs around $x$. The compact set $F_\pm(S^\circ)$ does not meet $\Sigma$. So for large $j$ and $p\in S^\circ$ the points $F_{\pm,j}(p)$ and $F_\pm(p)$ are joined by a unique short segment that does not meet $\Sigma$. Hence the restrictions of $F_{\pm,j}$ and $F_\pm$ to $S^\circ$ are homotopic in $M_r$, and $F_\pm$ is compatible with the markings. This completes the proof of Theorem~\ref{thm:C}.\qed

\subsection{The angle at a singular line}\label{sec:angle}
A Lipschitz function $a$ on $\R/\vartheta\Z$ defines a function $w_0=ra(\phi)$ on the cone $\mathcal C_\vartheta$ that is homogeneous of degree one. It is convex on the segments that do not contain the apex if and only if $a+a''\ge0$ in the sense of measures. The graph of $-w_0$ is a cone over the curve
\[
\phi\mapsto\frac{(e_\phi,-a(\phi))}{\sqrt{1+a(\phi)^2}}
\]
in the space of directions of $\mathcal C_\vartheta\times\R$ at the apex, and its total angle at the apex is the length of this curve.

\begin{lemma}\label{lem:link}
Let $0<\vartheta<\pi$, let $a\ge0$ satisfy $a+a''\ge0$, and let $\ell$ be the length of the curve above. Then $\ell\le\vartheta$, with equality if and only if $a=0$.
\end{lemma}
\begin{proof}
Let first $a$ be smooth, and let $A=(1+a^2+a'^2)^{1/2}$. The length element of the curve is $\frac{A}{1+a^2}d\phi$, and we claim that
\begin{equation}\label{eq:link}
\frac A{1+a^2}=1-\frac{a(a+a'')}{A(A+1)}+\frac d{d\phi}\arctan\frac{aa'}{1+a^2+A}.
\end{equation}
Consider points with $(a,a')\ne(0,0)$. The vector $\nn=(ae_\phi+a'e'_\phi,1)/A$ is the unit normal vector of the cone over the curve $v=(e_\phi,-a)/\sqrt{1+a^2}$. The derivatives of $v$ and $\nn$ have the same direction, that of the projection of $e'_\phi$ to $\nn^\perp$, and the length element of $v$ is the geodesic curvature form of the curve $\nn$ in the unit sphere. In polar coordinates around the pole $(0,1)$ the curve $\nn$ has the angle $\psi=\phi+\arctan(a'/a)$ and the distance $\sigma$ from the pole with $\cos\sigma=1/A$. So its geodesic curvature form is $\cos\sigma\,d\psi+d\chi$, where $\chi$ is the angle between the meridian and the curve, and $\tan\chi=aA/a'$. We have
\[
d\psi=\frac{a(a+a'')}{a^2+a'^2}\,d\phi,\qquad1-\frac1A=\frac{a^2+a'^2}{A(A+1)},
\]
and therefore
\[
\frac A{1+a^2}=\psi'-\frac{a(a+a'')}{A(A+1)}+\chi'=1-\frac{a(a+a'')}{A(A+1)}+\frac d{d\phi}\Bigl(\arctan\frac{a'}a-\arctan\frac{a'}{aA}\Bigr).
\]
Since $a^2A+a'^2=(A-1)(1+a^2+A)$, the difference of the two functions in the bracket is the function in~\eqref{eq:link}. Both sides of~\eqref{eq:link} are smooth functions of $(a,a',a'')$, and so the equation holds in general.

We integrate over $\R/\vartheta\Z$ and obtain
\[
\vartheta-\ell=\int\frac{a(a+a'')}{A(A+1)}\,d\phi .
\]
For general $a$ we consider mollifications $a_\eps$. They satisfy $a_\eps\ge0$ and $a_\eps+a_\eps''\ge0$, converge to $a$ uniformly, and $a_\eps'\to a'$ almost everywhere with a common bound. So the lengths converge. Since the functions $A$ are bounded for $a_\eps$, we get $\vartheta-\ell\ge c\int a\,dm$ with $c>0$ and the measure $m=a+a''\ge0$. In particular $\ell\le\vartheta$. If $\ell=\vartheta$, then $a=0$ almost everywhere with respect to $m$. So $a''=-a$ on the open set $\{a>0\}$. If this set is the whole circle, then integration gives $\int a=0$, a contradiction. If it has a component with endpoints, then $a$ is on this component a multiple of a sine function between two consecutive zeros, and the length of the component is $\pi>\vartheta$, a contradiction. So $a=0$.
\end{proof}

\begin{lemma}\label{lem:boundary}
Let $N$ be a compact convex set in $(M,g)$, $g\in\QF$, with interior points. The boundary $\partial N$ has two components. Each of them is homeomorphic to $S$, meets every line $\Sigma_i$ in one point, and the inclusion of its regular part in $M_r$ is a homotopy equivalence. Let $P\in\Sigma_i\cap\partial N$, and let $\Xi$ be the path metric of the component that contains $P$. If $\Xi$ has curvature at least $-1$ in the sense of Alexandrov, then its total angle $\Theta_i$ at $P$ satisfies $\Theta_i\le\theta_i$, with equality if and only if $\partial N$ is orthogonal to $\Sigma_i$ at $P$, that is, if the tangent cone of $N$ at $P$ is a half-space. No shortest curve for $\Xi$ contains $P$ in its interior.
\end{lemma}
\begin{proof}
\emph{The components.} For $\eps>0$ let $N(\eps)$ be the set of points at a distance at most $\eps$ from $N$. This set is convex and orthogonal to $\Sigma$, also if $N$ has a tip on $\Sigma$~\cite[proof of Lemma~A.10]{MS09}. So its only exterior normal vector at a point of $\Sigma$ is tangential to $\Sigma$. At every other point of $\partial N(\eps)$ there is only one exterior normal vector, too, because $N(\eps)$ contains a small ball that has this point on its boundary. By~\ref{U2} $M\setminus N(\eps)$ is homeomorphic to $\partial N(\eps)\times(0,\infty)$, where the rays that meet $\Sigma$ are contained in $\Sigma$. Each component $F\times(0,\infty)$ contains exactly one end of $M$. So there are two components. Such a component contains a set $S\times[t,\infty)$ or $S\times(-\infty,-t]$, this set contains $F\times[t',\infty)$, and so on. Hence $F$ and $S$ are homotopy equivalent and therefore homeomorphic. The set $\Sigma_i\setminus N(\eps)$ consists of rays that start at $\partial N(\eps)$ and go to an end of $M$. As $\Sigma_i$ is a line, there are two of them, one for each end, and each component of $\partial N(\eps)$ meets $\Sigma_i$ once. The inclusion of the regular part of $\partial N(\eps)$ in $M_r$ is a homotopy equivalence by the product structure. For small $\eps$ the integral curves of the vector field $V$ of Lemma~\ref{lem:lipschitz} meet $\partial N$ and $\partial N(\eps)$ once and define a homeomorphism between them that preserves $\Sigma$ and is homotopic to the inclusion in $M_r$ on the regular part. This proves the first two statements.

\emph{The tangent cone.} We use the Klein model with the origin $P$ in which $N$ is near $P$ the set $\{z\le-w(y)\}$. Suppose that $N$ contains a point with $z>0$ near $P$. By the fact in Section~\ref{sec:klein} it contains a disc orthogonal to $\Sigma_i$ around a point of $\Sigma_i$ above $P$. This is impossible, because $P$ is an end of $N\cap\Sigma_i$. So $w\ge0$ and $w(0)=0$. The function $w$ is Lipschitz by Lemma~\ref{lem:lipschitz} and convex on segments. For $t\to0$ the functions $w^t(y)=w(ty)/t$ decrease to a function $w_0=ra(\phi)$ with $a\ge0$, locally uniformly, and $Dw^t\to Dw_0$ almost everywhere with a common bound. The tangent cone of $N$ at $P$ is $\{z\le-w_0\}$, and it is a half-space if and only if $a=0$. Let $\ell$ be the length in Lemma~\ref{lem:link} for $a$ and $\vartheta=\theta_i$. It is sufficient to show $\Theta_i=\ell$ under the assumption on the curvature.

\emph{The angle.} Let $p\in\partial N$ be the point over $y=re_\phi$. The distance of $p$ and $P$ in $M$ and the length of the curve in $\partial N$ over the radial segment from $0$ to $y$ are both equal to $(1+o(1))r\sqrt{1+a(\phi)^2}$, where $o(1)\to0$ for $r\to0$ uniformly in $\phi$. For the second one we use that the radial derivative of $w$ at $y$ lies between $a(\phi)$ and $(w(2y)-w(y))/r$, which tends to $a(\phi)$. So $\Xi(P,p)=(1+o(1))r\sqrt{1+a(\phi)^2}$. The ball of radius $t$ around $P$ for $\Xi$ is therefore the part of $\partial N$ over $\{r\sqrt{1+a^2}<t\}$, up to a factor $1+o(1)$ in the radius. Since $Dw^t\to Dw_0$ almost everywhere, its area divided by $t^2$ tends to the area of the part of the cone in Lemma~\ref{lem:link} over $\{r\sqrt{1+a^2}<1\}$, which is $\ell/2$.

We show $\ell\le\Theta_i$. The total angle $\Theta_i$ is the length of the circle of directions at $P$. Let $\mathcal K$ be the hyperbolic cone of angle $\Theta_i$, whose points are given by a direction at $P$ and the distance from the apex. For small $t$ we map a point $p$ of the ball of radius $t$ around $P$ to the point of $\mathcal K$ that is given by the distance $\Xi(P,p)$ and by the direction at $P$ of a shortest curve from $P$ to $p$, which we choose for each $p$. Since the curvature is at least $-1$, the comparison of two sides and the angle between them shows that the distance of the images of $p$ and $q$ is at least $\Xi(p,q)$. So the map is injective, and its inverse, defined on the image, does not increase distances. Hence the area of the ball, which is its Hausdorff measure of dimension two, is at most the area $\Theta_i(\cosh t-1)$ of the ball of radius $t$ in $\mathcal K$. We divide by $t^2$, and $t\to0$ gives $\ell\le\Theta_i$.

We show $\Theta_i\le\ell$. For small $s>0$ let $c_s$ be the closed curve on $\partial N$ over $\{r\sqrt{1+a^2}=s\}$. The length of $c_s$ divided by $s$, averaged over $s\in[t,2t]$, tends to $\ell$ for $t\to0$, because $Dw^t\to Dw_0$ almost everywhere with a common bound. So there is a sequence $s_j\to0$ such that the length of $c_{s_j}$ divided by $s_j$ has an upper limit of at most $\ell$. Let $0<\eps<\min(\pi,\Theta_i/2)$. The directions of the shortest curves that start at $P$ are dense in the circle of directions. So there are shortest curves $\gamma_1,\dots,\gamma_m$, parametrized by the distance from $P$, whose directions divide this circle in the cyclic order into arcs of lengths $\eta_k\le\eps$ with $\sum\eta_k=\Theta_i$, $m\ge3$. The angle between $\gamma_k$ and $\gamma_{k+1}$ is $\eta_k>0$, because $\eta_k\le\Theta_i/2$, where $\gamma_{m+1}=\gamma_1$. So these curves meet only in $P$, if they are short enough, and they divide a neighbourhood of $P$ into $m$ sectors. The simple closed curve $c_{s_j}$ separates $P$ from the boundary of this neighbourhood for large $j$. Hence in the sector between $\gamma_k$ and $\gamma_{k+1}$ there is an arc of $c_{s_j}$ from a point of $\gamma_k$ to a point of $\gamma_{k+1}$ whose interior points lie in the interior of the sector. The arcs for different $k$ have no interior points in common, so that the sum of their lengths is at most the length of $c_{s_j}$. The points of $c_{s_j}$ have the distance $(1+o(1))s_j$ from $P$. So the end points of the arc have the distance $o(s_j)$ from $\gamma_k(s_j)$ and $\gamma_{k+1}(s_j)$, and
\[
\sum_{k=1}^m\Xi(\gamma_k(s_j),\gamma_{k+1}(s_j))\le(\ell+o(1))s_j .
\]
By the definition of the angle $\Xi(\gamma_k(s_j),\gamma_{k+1}(s_j))/s_j\to2\sin(\eta_k/2)$. We get $\sum2\sin(\eta_k/2)\le\ell$, and for $\eps\to0$ this gives $\Theta_i\le\ell$. So $\Theta_i=\ell$.

\emph{Shortest curves.} We only use $\ell\le\theta_i<\pi$. Suppose that a shortest curve contains $P$ in its interior. For all small $t>0$ it contains points $p$ and $q$ with $\Xi(P,p)=\Xi(P,q)=t$ and $\Xi(p,q)=2t$. Let $\eta>0$, and for $t\le s\le(1+\eta)t$ let $c_s$ be the closed curve on $\partial N$ over $\{r\sqrt{1+a^2}=s\}$. The length of $c_s$ divided by $s$, averaged over $s$, tends to $\ell$ for $t\to0$, because $Dw^t\to Dw_0$ almost everywhere with a common bound. So for small $t$ there is $s$ such that $c_s$ is not longer than $(1+\eta)(\ell+\eta)t$. We go from $p$ to $c_s$ along the curve over a radial segment, whose length is at most $2\eta t$ for small $t$, then along the shorter arc of $c_s$, and back to $q$ in the same way. This gives
\[
2t\le4\eta t+\tfrac12(1+\eta)(\ell+\eta)t .
\]
For $\eta\to0$ we obtain $2\le\ell/2<\pi/2$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:converse}
Let $g\in\QF$, and let $N$ be a non-empty compact convex subset of $(M,g)$. The path metrics of the two boundary surfaces of $N$ have curvature at least $-1$ in the sense of Alexandrov. Their total angle at the point of $\Sigma_i$ is at most $\theta_i$, with equality if and only if the boundary surface is orthogonal to $\Sigma_i$.
\end{proposition}
\begin{proof}
If $N$ has no interior points, then it is a totally geodesic surface that is orthogonal to $\Sigma$, by Step~2 in Section~\ref{sec:proofC}, and the statement is clear. Let $N$ have interior points, and let $Y$ be a component of $\partial N$ with its path metric $\Xi$. Outside $\Sigma$ it is locally a convex surface in $\HH^3$. By~\cite[Thm.~1]{AKP08}, applied to the boundary of the intersection of $N$ with a small ball, every point of $Y\setminus\Sigma$ has a neighbourhood in which the comparison with the hyperbolic plane holds that defines curvature at least $-1$. By the last statement of Lemma~\ref{lem:boundary}, whose proof does not use the assumption on the curvature, the shortest curves between points of $Y\setminus\Sigma$ do not meet $\Sigma$. So any two points of $Y\setminus\Sigma$ are joined by a shortest curve in $Y\setminus\Sigma$. A theorem of Petrunin~\cite{Pet16} says that under these conditions the completion, which is $Y$, has curvature at least $-1$. The statement on the angles follows from Lemma~\ref{lem:boundary}.
\end{proof}

\subsection{Hyperbolic metrics}\label{sec:hyperbolic}
\begin{corollary}\label{cor:hyperbolic}
Suppose that $d_-$ and $d_+$ in Theorem~\ref{thm:C} are hyperbolic with the cone angles $\theta_i$ at $x_i$. Then $N=C(g)$, and $m(g)$ is the pair of the classes of $d_-$ and $d_+$ in $\T\times\T$.
\end{corollary}
\begin{proof}
If $N$ has no interior points, this is a part of Theorem~\ref{thm:C}. Otherwise consider the nearest point retraction $\partial N\to\partial C(g)$, where $\partial C(g)$ is understood as the union of the two sides of $C(g)$ if $g$ is Fuchsian. By~\ref{U2} and~\ref{U5} it does not increase distances, maps the point of $\partial_\pm N$ on $\Sigma_i$ to that of $\partial_\pm C(g)$, has degree one on each side, and is compatible with the markings. Both metrics are hyperbolic with the same angles. By~\ref{U8} the retraction is an isometry on each side, and $m(g)$ is the class of $(d_-,d_+)$. If a point of $\partial N$ had a distance $t>0$ from $C(g)$, then the retraction would shorten curves near this point at least by the factor $\cosh(t/2)$, a contradiction. So $\partial N\subset C(g)$, and $N=C(g)$.
\end{proof}

So Theorem~\ref{thm:C} contains the theorem of Lecuire and Schlenker on the existence of manifolds with prescribed metrics on the boundary of the convex core~\cite[Thm.~1.14]{LS14}. The uniqueness of $g$ for given metrics on the boundary of the convex core is~\cite[Thm.~1.1]{TomU}.
\space
\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.
\bibliographystyle{amsplain}

\begin{thebibliography}{10}

\bibitem{Ale42}
A.~D. Aleksandrov, \emph{Smoothness of the convex surface of bounded {G}aussian
  curvature}, C. R. (Doklady) Acad. Sci. URSS (N.S.) \textbf{36} (1942),
  195--199.

\bibitem{AZ67}
A.~D. Aleksandrov and V.~A. Zalgaller, \emph{Intrinsic geometry of surfaces},
  Translations of Mathematical Monographs, vol.~15, Amer. Math. Soc.,
  Providence, RI, 1967, \nolinkurl{doi:10.1090/mmono/015}; translated from
  \emph{Trudy Mat. Inst. Steklov.} 63 (1962), 1--262.

\bibitem{Aless10}
G.~Alessandrini, \emph{Strong unique continuation for general elliptic
  equations in 2{D}}, J. Math. Anal. Appl. \textbf{386} (2012), no.~2,
  669--676, \nolinkurl{doi:10.1016/j.jmaa.2011.08.029}; arXiv:1004.4527v1
  (statement numbers refer to this version).

\bibitem{AKP08}
S.~Alexander, V.~Kapovitch, and A.~Petrunin, \emph{An optimal lower curvature
  bound for convex hypersurfaces in {R}iemannian manifolds}, Illinois J. Math.
  \textbf{52} (2008), no.~3, 1031--1033,
  \nolinkurl{doi:10.1215/ijm/1254403729}; arXiv:1303.5884 (statement numbers
  refer to this version).

\bibitem{BN55}
L.~Bers and L.~Nirenberg, \emph{On a representation theorem for linear elliptic
  systems with discontinuous coefficients and its applications}, Convegno
  Internazionale sulle Equazioni Lineari alle Derivate Parziali, Trieste, 1954,
  Edizioni Cremonese, Roma, 1955, pp.~111--140.

\bibitem{Bon96}
F.~Bonahon, \emph{Shearing hyperbolic surfaces, bending pleated surfaces and
  {T}hurston's symplectic form}, Ann. Fac. Sci. Toulouse Math. (6) \textbf{5}
  (1996), no.~2, 233--297.

\bibitem{Bru25}
L.~M. Brunswic, \emph{The {A}lexandrov theorem for {$2+1$} flat radiant
  spacetimes}, Algebr. Geom. Topol. \textbf{25} (2025), no.~3, 1321--1375,
  \nolinkurl{doi:10.2140/agt.2025.25.1321}; arXiv:2012.01275.

\bibitem{Caf90b}
L.~A. Caffarelli, \emph{Interior {$W^{2,p}$} estimates for solutions of the
  {M}onge--{A}mp\`ere equation}, Ann. of Math. (2) \textbf{131} (1990), no.~1,
  135--150.

\bibitem{Caf91}
\bysame, \emph{Some regularity properties of solutions of {M}onge--{A}mp\`ere
  equation}, Comm. Pure Appl. Math. \textbf{44} (1991), 965--969.

\bibitem{CE75}
J.~Cheeger and D.~G. Ebin, \emph{Comparison theorems in {R}iemannian geometry},
  North-Holland Mathematical Library, vol.~9, North-Holland, Amsterdam, 1975.

\bibitem{CL25}
J.~Chen and Y.~Li, \emph{Uniform convergence of metrics on {A}lexandrov
  surfaces with bounded integral curvature}, Adv. Math. \textbf{479} (2025),
  Paper No. 110436, arXiv:2208.05620v3 (statement numbers refer to this
  version).

\bibitem{CS19}
Q.~Chen and J.-M. Schlenker, \emph{Hyperbolic ends with particles and grafting
  on singular surfaces}, Ann. Inst. H. Poincar\'e C Anal. Non Lin\'eaire
  \textbf{36} (2019), 181--216, arXiv:1704.07167v1 (statement numbers refer to
  this version).

\bibitem{DF13}
G.~De~Philippis and A.~Figalli, \emph{The {M}onge--{A}mp\`ere equation and its
  link to optimal transportation}, Bull. Amer. Math. Soc. (N.S.) \textbf{51}
  (2014), no.~4, 527--580, \nolinkurl{doi:10.1090/s0273-0979-2014-01459-4};
  arXiv:1310.6167v1 (statement numbers refer to this version).

\bibitem{DS26}
B.~Dular and J.-M. Schlenker, \emph{Convex co-compact hyperbolic manifolds are
  determined by the induced metric on the boundary of their convex core}, 2026,
  arXiv:2612.00396v1 (statement numbers refer to this version).

\bibitem{FI09}
F.~Fillastre and I.~Izmestiev, \emph{Hyperbolic cusps with convex polyhedral
  boundary}, Geom. Topol. \textbf{13} (2009), no.~1, 457--492,
  \nolinkurl{doi:10.2140/gt.2009.13.457}; arXiv:0708.2666.

\bibitem{FIV16}
F.~Fillastre, I.~Izmestiev, and G.~Veronelli, \emph{Hyperbolization of cusps
  with convex boundary}, Manuscripta Math. \textbf{150} (2016), no.~3--4,
  475--492, \nolinkurl{doi:10.1007/s00229-015-0814-y}; arXiv:1505.04412.

\bibitem{GT01}
D.~Gilbarg and N.~S. Trudinger, \emph{Elliptic partial differential equations
  of second order}, Classics in Mathematics, Springer, Berlin, 2001.

\bibitem{Hem76}
J.~Hempel, \emph{3-manifolds}, Ann. of Math. Studies, vol.~86, Princeton Univ.
  Press, Princeton, 1976.

\bibitem{Lab92}
F.~Labourie, \emph{M\'etriques prescrites sur le bord des vari\'et\'es
  hyperboliques de dimension 3}, J. Differential Geom. \textbf{35} (1992),
  no.~3, 609--626.

\bibitem{LS00}
F.~Labourie and J.-M. Schlenker, \emph{Surfaces convexes fuchsiennes dans les
  espaces lorentziens \`a courbure constante}, Math. Ann. \textbf{316} (2000),
  no.~3, 465--483, \nolinkurl{doi:10.1007/s002080050339}.

\bibitem{LS14}
C.~Lecuire and J.-M. Schlenker, \emph{The convex core of quasifuchsian
  manifolds with particles}, Geom. Topol. \textbf{18} (2014), 2309--2373,
  arXiv:0909.4182v2 (statement numbers refer to this version).

\bibitem{LM85}
R.~B. Lockhart and R.~C. McOwen, \emph{Elliptic differential operators on
  noncompact manifolds}, Ann. Scuola Norm. Sup. Pisa Cl. Sci. (4) \textbf{12}
  (1985), no.~3, 409--447.

\bibitem{Mac98}
Y.~Machigashira, \emph{The {G}aussian curvature of {A}lexandrov surfaces}, J.
  Math. Soc. Japan \textbf{50} (1998), 859--878.

\bibitem{McO88}
R.~C. McOwen, \emph{Point singularities and conformal metrics on {R}iemann
  surfaces}, Proc. Amer. Math. Soc. \textbf{103} (1988), 222--224.

\bibitem{Moo15}
C.~Mooney, \emph{Partial regularity for singular solutions to the
  {M}onge--{A}mp\`ere equation}, Comm. Pure Appl. Math. \textbf{68} (2015),
  1066--1084, arXiv:1304.2706v3 (statement numbers refer to this version).

\bibitem{MS09}
S.~Moroianu and J.-M. Schlenker, \emph{Quasi-{F}uchsian manifolds with
  particles}, J. Differential Geom. \textbf{83} (2009), 75--129,
  arXiv:math/0603441v3 (statement numbers refer to this version).

\bibitem{Pet16}
A.~Petrunin, \emph{A globalization for non-complete but geodesic spaces}, Math.
  Ann. \textbf{366} (2016), 387--393, arXiv:1208.3155.

\bibitem{Pro20}
R.~Prosanov, \emph{Ideal polyhedral surfaces in {F}uchsian manifolds}, Geom.
  Dedicata \textbf{206} (2020), no.~1, 151--179,
  \nolinkurl{doi:10.1007/s10711-019-00480-y}; arXiv:1804.05893.

\bibitem{Pro22}
\bysame, \emph{Hyperbolic 3-manifolds with boundary of polyhedral type}, 2022,
  Preprint, arXiv:2210.17271; version 2, 2024.

\bibitem{Pro23}
\bysame, \emph{Rigidity of compact {F}uchsian manifolds with convex boundary},
  Int. Math. Res. Not. IMRN (2023), no.~3, 1959--2094,
  \nolinkurl{doi:10.1093/imrn/rnab270}; arXiv:2007.14334.

\bibitem{Res93}
Yu.~G. Reshetnyak, \emph{Two-dimensional manifolds of bounded curvature},
  Geometry {IV}: Non-regular {R}iemannian Geometry, Encyclopaedia of
  Mathematical Sciences, vol.~70, Springer-Verlag, Berlin, 1993,
  \nolinkurl{doi:10.1007/978-3-662-02897-1_1}, pp.~3--163.

\bibitem{Ric18}
T.~Richard, \emph{Canonical smoothing of compact {A}leksandrov surfaces via
  {R}icci flow}, Ann. Sci. \'Ec. Norm. Sup\'er. (4) \textbf{51} (2018), no.~2,
  263--279, \nolinkurl{doi:10.24033/asens.2356}; arXiv:1204.5461v1 (statement
  numbers refer to this version).

\bibitem{Sch06}
J.-M. Schlenker, \emph{Hyperbolic manifolds with convex boundary}, Invent.
  Math. \textbf{163} (2006), no.~1, 109--169,
  \nolinkurl{doi:10.1007/s00222-005-0456-x}; arXiv:math/0205305v5 (statement
  numbers refer to this version).

\bibitem{Sch26}
\bysame, \emph{Equivariant isometric immersions of surfaces in hyperbolic
  space}, 2026, arXiv:2609.32300v1 (statement numbers refer to this version).

\bibitem{Slutskiy18}
D.~Slutskiy, \emph{Compact domains with prescribed convex boundary metrics in
  quasi-{F}uchsian manifolds}, Bull. Soc. Math. France \textbf{146} (2018),
  no.~2, 309--353, \nolinkurl{doi:10.24033/bsmf.2759}; arXiv:1405.1650v1
  (statement numbers refer to this version).

\bibitem{TomV}
T.~S. Tomar, \emph{Convex co-compact hyperbolic manifolds with particles},
  2026, Version 2, Zenodo, \nolinkurl{doi:10.5281/zenodo.25615291}.

\bibitem{TomZ}
\bysame, \emph{Hyperbolic 3-manifolds with convex boundary are determined by
  the metric on their boundary}, 2026, Version 1, Zenodo,
  \nolinkurl{doi:10.5281/zenodo.25650859}.

\bibitem{TomM}
\bysame, \emph{Prescribed metrics on convex {C}auchy surfaces in flat
  (2+1)-spacetimes with massive particles}, 2026, Version 1, Zenodo,
  \nolinkurl{doi:10.5281/zenodo.25535958}.

\bibitem{TomU}
\bysame, \emph{Quasi-{F}uchsian manifolds with particles are determined by the
  metric or by the bending of their convex core}, 2026, Version 2, Zenodo,
  \nolinkurl{doi:10.5281/zenodo.25593406} (statement numbers refer to this
  version).

\bibitem{TomP}
\bysame, \emph{Realization and global rigidity of {CAT(-1)} {C}auchy surfaces
  in anti-de {S}itter (2+1)-spacetimes with massive particles}, 2026, Version
  3, Zenodo, \nolinkurl{doi:10.5281/zenodo.25585180}.

\bibitem{TomQ}
\bysame, \emph{The {W}eyl problems for convex co-compact and geometrically
  finite hyperbolic 3-manifolds, and regularity of convex surfaces in de
  {S}itter space}, 2026, Version 4, Zenodo,
  \nolinkurl{doi:10.5281/zenodo.25390158}.

\bibitem{Tro91}
M.~Troyanov, \emph{Prescribing curvature on compact surfaces with conical
  singularities}, Trans. Amer. Math. Soc. \textbf{324} (1991), no.~2, 793--821,
  \nolinkurl{doi:10.1090/S0002-9947-1991-1005085-9}.

\bibitem{Tro22}
\bysame, \emph{On {A}lexandrov's surfaces with bounded integral curvature},
  Reshetnyak's Theory of Subharmonic Metrics, Springer, 2023,
  \nolinkurl{doi:10.1007/978-3-031-24255-7_2}; arXiv:2201.03354 (statement
  numbers refer to this version), pp.~9--34.

\bibitem{Tsu74}
Y.~Tsukamoto, \emph{On the total absolute curvature of closed curves in
  manifolds of negative curvature}, Math. Ann. \textbf{210} (1974), 313--319,
  \nolinkurl{doi:10.1007/BF01434285}.

\end{thebibliography}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}